\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor,booktabs,tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{134965}
\definecolor{wave}{HTML}{A3451F}
\usepackage[bookmarksnumbered,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Finite-time BV blowup from smooth data in a two-component vanishing-viscosity limit},pdfauthor={Xuyang Peng}}
\date{}
\title{\bfseries\LARGE Finite-time BV blowup from smooth data in a\\[3pt] two-component vanishing-viscosity limit}
\author{Xuyang Peng}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\pc}[3]{\href{https://github.com/DTitovAI/physics-commons-research/blob/#1/#2/#3.md}{\texttt{#3.md}}}
\numberwithin{equation}{section}
\begin{document}
\maketitle
\begin{abstract}
We construct a smooth strictly hyperbolic system of two conservation
laws on the line, with two genuinely nonlinear fields and a globally
strictly convex entropy. From fixed smooth compactly supported data,
the solutions with viscosity $\eps I$ remain uniformly bounded and
converge strongly as $\eps\downarrow0$. The limit first develops a
shock and later loses spatial bounded variation at an isolated time $T$.
On either side of $T$ its variation is
$C\log\log(1/|t-T|)+O(1)$. The same law holds for the viscous solutions
with $|t-T|$ replaced by $\max\{|t-T|,\eps\}$, uniformly up to and across
$T$. Two monotone incident waves determine the oscillatory trace emitted
by the shock. The speed of this trace approaches the shock speed while
the two characteristic speeds at every state stay uniformly separated.
For the same data, one strictly convex entropy inequality forces every
bounded weak solution to have unbounded spatial variation in the sense
of essential supremum in time. It gives uniqueness if the first
component has strong traces. A second, scalar entropy inequality gives
uniqueness in the full bounded class.
\end{abstract}
{\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\tableofcontents}
\clearpage
\section{Introduction}\label{sec:intro}

Can a bounded vanishing-viscosity solution of a genuinely nonlinear
$2\times2$ system lose bounded variation in finite time, starting from
smooth data? We give an example with a strictly convex entropy.
The loss of variation occurs in the outgoing wave next to a single large
shock. At the singular time the wave has a limit at the shock and
infinite variation in every right neighborhood of it.

There are two distinct issues in this question. The first is how a
large shock can generate so much variation from data of finite
variation. The second is whether the transmission law causing the
growth persists when both equations are regularized by the same
viscosity. Indeed, a viscous transition can store mass. An error that
is small for convergence of the states can still change the leading
term in their variation. We address both issues for one flux.

\subsection{Results}

Write $U=(u,w)$, $F=(f,g)$, and consider the Cauchy problems
\begin{equation}\label{eq:cauchy}
 U_t+F(U)_x=0,\qquad
 U^\eps_t+F(U^\eps)_x=\eps U^\eps_{xx},\qquad
 U(-h,\cdot)=U^\eps(-h,\cdot)=U_0 .
\end{equation}
We use $h=1/32$. Time zero is the formation of the large shock, and
$T=1$ is the first loss of $BV$, at elapsed time $33/32$.
All spatial norms are on $\R$ unless indicated. We write
$U_0=(u_0,w_0)$ and $I$ for the identity matrix in the viscosity
operator. The variation measure
uses the Euclidean norm. An entropy pair $(\eta,q_\eta)$ satisfies
$Dq_\eta=D\eta\,DF$. Its inequality has the sign
$\partial_t\eta(U)+\partial_x q_\eta(U)\le0$.

\begin{theorem}[Smooth data and viscosity selection]\label{th:example}
There exist $F\in C^\infty(\R^2;\R^2)$ and
$U_0\in C^\infty_c(\R;\R^2)$ with the following properties.
\begin{enumerate}
\item The system is triangular, with $f(u)=u^2/2-u$. The two eigenvalues
of $DF$ have a uniform positive gap on $\R^2$. Both fields are genuinely
nonlinear there. A smooth entropy has positive definite Hessian everywhere.
\item For $-h\le t\le5/4$ and $0<\eps\le1$, the family $U^\eps$ is uniformly
bounded. It converges to $U$ in $C([-h,5/4];L^p)$ for every
$1\le p<\infty$. The limit has uniformly compact support and satisfies
every convex $C^2$ entropy inequality.
\item The solution is classical before zero. Its shocks obey Liu's
intermediate-speed condition and admit traveling profiles for identity
viscosity. Its variation is bounded on compact time intervals avoiding
one. At time one the strong $L^1$ trace has infinite variation in
$(X(1),X(1)+r)$ for every $r>0$, where $X$ is the large shock path.
\end{enumerate}
A second datum for the same flux has all these properties and satisfies
the strict Lax inequalities at every spacetime approximate jump.
\end{theorem}

In particular one compact box contains the ranges of the limit and all
the viscous solutions. On this box the entropy Hessian is uniformly
positive definite and the derivatives of each speed along the
corresponding unit eigenvector are bounded away from zero in absolute
value. For the second datum a compression fills a sector at the
critical point, so the two-state approximate jump condition is absent
there. The large shock approaches equality in one of the Lax
inequalities as $t\uparrow1$.

\begin{theorem}[Variation on both sides of the singularity]\label{th:variation}
For each datum of Theorem~\ref{th:example}, with $B>0$ as in
Section~\ref{sec:system-1},
\begin{equation}\label{eq:asymptotic}
 \TV_x U(t)=\frac{B}{2\pi}\log\log\frac1{|t-1|}+O(1)
 \qquad(t\to1,\quad t\ne1).
\end{equation}
Put $d=\max\{|t-1|,\eps,r\}$. Uniformly for
$3/4\le t\le5/4$ and $0\le r\le1$, as $\eps\downarrow0$,
\begin{equation}\label{eq:space-time}
 |D_x U^\eps(t)|([X(t)+r,\infty))
 =\frac B{2\pi}\log\big(1+\log(1/d)\big)+O(1).
\end{equation}
The full-line variation satisfies the same estimate with $r=0$.
\end{theorem}

In particular $\TV_x U^\eps(1)=(B/(2\pi))\log\log(1/\eps)+O(1)$.
At this time write $L=\log(1/\eps)$. For $0<\alpha<1$, the variation
at distances at least $\exp(-L^\alpha)$ to the right of the shock
accounts for a fraction $\alpha+o(1)$ of the total.

The next result separates the choice of entropy from the regularity of
a competing solution. We take bounded distributional solutions with
the initial terms in both the weak equations and the entropy
inequalities. Equivalently for our results one may prescribe strong
local $L^1$ attainment of the initial data and use the interior
inequalities. Uniqueness means equality almost everywhere in spacetime.
For representatives continuous in time into $L^1_{\rm loc}$ it fixes
each spatial slice.

\begin{theorem}[Forced variation loss and uniqueness]\label{th:selection}
For either datum fix any smooth system entropy $\eta$ with positive
definite Hessian. Every bounded weak solution $\widetilde U$ satisfying
its inequality obeys
\[
 \operatorname*{ess\,sup}_{-h<t<1}\TV_x\widetilde U(t)=\infty .
\]
More precisely, if $\tilde u(t,\cdot)\in BV_{\rm loc}$ for almost every
$t<1$, then $\widetilde U=U$ before time one. On the entire slab either
of the following additional conditions gives uniqueness.
\begin{enumerate}
\item Along each Lipschitz curve $x=\gamma(t)$, the first component has
essential one-sided spatial limits at almost every time.
\item The competitor satisfies also the entropy inequality for $u^2/2$.
\end{enumerate}
\end{theorem}

The second component is subject to no trace assumption in either case.
The unrestricted single-entropy uniqueness question remains open for
this example.

\subsection{Relation to earlier results}

Bressan~\cite[Open Problem~1]{Bressan} asks about finite-time blowup
of variation with strictly convex entropy. The revised formulation
requires every characteristic field to be genuinely nonlinear or
linearly degenerate. Jenssen~\cite{Jenssen} established bounded-state
variation blowup for a three-field system lacking a strictly convex
entropy. In a different direction, Baiti, LeFloch and
Piccoli~\cite[Example~7.2]{BLP} obtained blowup for a scalar nonclassical
solver. For the cubic flux their kinetic rule connects opposite
states across the inflection point. Those jumps can conserve the
quadratic entropy while failing Liu's speed test.

The closest precedent is Titov's three-field construction
\cite{Titov}. A stationary middle shock of a polynomial gradient system
with genuinely nonlinear fields and quadratic entropy emits two
waves. The shock satisfies the strict Liu inequalities. The example
has delayed blowup, double-logarithmic growth, and a continuation
recovering $BV$ immediately. The outgoing directions are parallel
in the first construction. The same Riemann data allow the stationary
solution. In a second construction a curved outgoing wave gives
pointwise invertibility of shock matching up to the critical time,
with determinant tending to zero. There a finite-variation input
already produces infinite outgoing variation. These constructions
establish the general existence result and the use of oscillatory
emission at a large shock.

For our two fields, the large shock belongs to the first family.
The determinant formed by the jump and the outgoing unit eigenvector
stays bounded away from zero. The transmission law degenerates through
a different factor, the speed of the outgoing field relative to the
shock. The two monotone input signals are encoded in
smooth spatial profiles. They determine the emitted wave, and the
parabolic Cauchy problem selects it from the very same initial datum.
Theorems~\ref{th:variation} and~\ref{th:selection} quantify the
viscous singularity and exclude bounded-variation alternatives.

The problem for particular pressure laws is separate.
Bressan, Chen and Zhang~\cite{BCZ} study large-data wave interactions
for the $p$-system, including growth for approximate solutions.
Krupa~\cite{Krupa} constructs exact bounded solutions with instantaneous
loss of $BV$ and no shock connections among the states used. That
construction lacks the strictly convex entropy inequality. Smooth
preparation of infinitely many shocks in the small-variation regime
is studied by Caravenna and Spinolo~\cite{CS}. The number of shocks
and the variation are different quantities. In our example, just
before the critical time the divergent contribution comes from a
smooth wave between two shocks.

Scalar problems with a discontinuous spatial flux already exhibit
loss of variation near an interface~\cite{ADGG,GTV}.
Bressan, Guerra and Shen~\cite{BGS} treat regulated fluxes and discuss
nonlinear resonance. Their triangular application keeps the solution
of the autonomous equation fixed when adding viscosity to the other
equation. Bourdarias, Choudhury, Guelmame and Junca~\cite{BCGJ}
analyze a triangular system with a transported component and a
fractional regularity threshold for amplitude bounds. Here the outgoing
field is genuinely nonlinear and the state remains bounded.

For small initial variation Bianchini and Bressan obtained uniform
viscous $BV$ bounds for triangular systems and then for general
strictly hyperbolic systems~\cite{BBtri,BB}. See also Haspot and
Jana~\cite{HJ} for nonlinear viscosities commuting with the convection matrix. We use the idea of
inserting
viscous profiles in comparisons, as in Bressan and Yang~\cite{BY}.
Our estimates keep the actual first viscous component throughout.
Variation growth as viscosity vanishes also occurs in Titov's
noncommuting diffusion example~\cite{TitovDiff}. Titov~\cite{TitovInterface} also treats a
three-field system
with a stationary interface. For the separate analytic flux of the
two companion results there, the whole-line step has a logarithmically
unbounded component in the identity-viscosity limit.
In related work on extension of the small-variation flow, Titov
\cite{TitovExtension} starts with profiles of infinite variation.
Here the data are smooth and the singular slice is reached at a
positive time. In Theorem~\ref{th:example} both
the viscous family and its limit stay in a fixed compact state set.

The uniqueness results of Bressan and De Lellis~\cite{BDL} and
Bressan and Guerra~\cite{BG} concern trajectories in the domain of
the small-variation semigroup. Chen, Krupa and Vasseur~\cite{CKV}
compare a small-$BV$ reference solution with competitors having
strong traces. The distinction between trace classes and general
bounded solutions is important even for two fields~\cite{KrupaTrace}.
For scalar laws Krupa and Vasseur~\cite{KV} use strong traces in a
single-entropy argument. We use the local potential theorem of
Cao and Chen~\cite{CC} for the scalar steps. To work with just
one system entropy, we extract two states satisfying the jump relations along a curve where only
the first component is known to have traces.

\subsection{The transmission law and the proof}

Let $s=X'$ be the shock speed, $\ell$ the incoming second state, and
$b$ the outgoing trace. At late times the matching equation is
\[
  G(\ell)-s\ell=b^2/2-sb,\qquad
  (b-s)b'=(G'(\ell)-s)\ell'+(b-\ell)s'.
\]
Here $G'(\ell)$ stays near two. A uniform lower bound on $b-s$ would
bound the emitted variation by a multiple of the incident variation.
We arrange $s$ and $\ell$ to be monotone while $b-s$ tends to zero.
With $\sigma=\log(1/(1-t))+O(1)$ the trace is a multiple of
$(1+\frac14\sin\sigma)/(1+\sigma)$. The oscillations have a
nonsummable variation but a summable cost in the relative flux.
Figure~\ref{fig:emission} shows the geometry and the trace.
The arrival time is flat as a function of either incident state.
This allows a smooth initial profile even at the labels that focus
at time one.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[x=1.04cm,y=0.95cm]
\draw[->,gray] (-.15,0)--(6.25,0) node[below,black] {$x$};
\draw[->,gray] (0,-.12)--(0,4.35) node[above,black] {$t$};
\draw[densely dotted,gray] (0,3.85) node[left,black] {$1$}--(6.1,3.85);
\draw[ink,line width=1.15pt,domain=0:3.85,samples=100] plot ({2.75+2.60*(1-\x/3.85)^2},\x);
\foreach \b/\c in {0.82/4.93,1.56/4.10,2.29/3.47,2.99/3.06,3.52/2.83}{
 \pgfmathsetmacro{\a}{2.75+2.60*(1-\b/3.85)^2}
 \draw[gray!85!black,->] (\a-1.58,\b-.73)--(\a,\b);
 \draw[gray!85!black,->] (\a-2.14,\b-.54)--(\a,\b);
 \draw[wave,thick] (\a,\b)--(\c,3.85);
}
\fill[ink] (2.75,3.85) circle(1.8pt) node[above,black] {$(X(1),1)$};
\draw[ink,thin] (4.37,.81)--(5.03,.46) node[anchor=west,inner sep=1pt] {$X(t)$};
\node[align=center,fill=white,inner sep=1.4pt] at (1,.73) {incident\\families};
\node[wave,align=center] at (5.48,2.71) {emitted\\rays};
\end{scope}
\begin{scope}[shift={(7.85cm,0)},x=.235cm,y=15.6cm]
\draw[->,gray] (0,0)--(27.6,0) node[below,black] {$\sigma$};
\draw[->,gray] (0,0)--(0,.263) node[above,black] {$b/B$};
\foreach \s in {5,10,15,20,25}
 \draw[gray] (\s,0)--(\s,-.004) node[below,black,font=\footnotesize]{\s};
\foreach \a in {.05,.1,.15,.2}
 \draw[gray!45,dotted] (0,\a) node[left,black,font=\footnotesize] {$\a$}--(26,\a);
\draw[gray,dashed,domain=4:26,samples=100] plot (\x,{1/(1+\x)});
\draw[wave,line width=1.1pt,domain=4:26,samples=270] plot (\x,{(1+sin(deg(\x))/4)/(1+\x)});
\node[anchor=west,fill=white,inner sep=1pt] at (10,.188) {$\displaystyle\frac{1+\frac14\sin\sigma}{1+\sigma}$};
\end{scope}
\end{tikzpicture}
\caption{Transmission before the loss of variation. Left, the two incident
families reach the moving shock at common times from different initial
positions (schematic). The emitted rays remain ordered. Right, the
outgoing trace as a function of phase for $4\le\sigma\le26$, with
$1/(1+\sigma)$ dashed. Each oscillation costs order $1/\sigma$ in
variation and order $1/\sigma^2$ in relative flux.}
\label{fig:emission}
\end{figure}

Section~\ref{sec:system} constructs the solution and proves the
inviscid assertions through the singular time.
Sections~\ref{sec:two}--\ref{sec:traces} prove
Theorem~\ref{th:selection} independently of the viscous arguments.
Section~\ref{sec:limit} proves strong $L^1$ convergence by contraction
on regular time intervals and a separate argument across the two
exceptional times. Sections~\ref{sec:inputs}--\ref{sec:range}
establish the common compact range in Theorem~\ref{th:example}.

For Theorem~\ref{th:variation} there are two levels of accuracy.
An algebraic $L^1$ rate already detects the alternating samples
needed for the lower bound (Section~\ref{sec:rate}). To control
the upper bound we construct a local comparison with integrated
absolute residual $O(\eps)$ in Sections~\ref{sec:laplace}
and~\ref{sec:matching}. We include the mass derivative inside the
large shock and the first diffusion correction along the emitted
rays. At the focus a half-line heat equation accounts for the
remaining signed flux. On the last time interval of length $\eps$,
parabolic smoothing converts the resulting $L^1$ error into a bounded
error in spatial variation (Section~\ref{sec:approach}).
Sections~\ref{sec:transition}--\ref{sec:recovery} follow the old
waves and bound the positive variation entering through the new
boundary. This gives the same leading coefficient during recovery.

\section{The system and the inviscid solution}\label{sec:system}

We first choose the two scalar laws that act on each side of the
shock. We next prescribe the traces, then recover the initial data by
following the incoming characteristics backwards. A separate
compression near the origin creates the shock. We call its path
$x=X(t)$ the wall, since the scalar problem to its right has a boundary
there. All constants below can depend on the fixed smooth cutoffs. The
small parameters are fixed before introducing viscosity.

\subsection{Flux and entropy}\label{sec:system-1}

Take $\delta>0$ sufficiently small, $B=\delta^3$, and
\[
f(u)=u^2/2-u,\qquad H=B^2/2+\delta B-\delta^2 .
\]
Choose the following smooth functions.

\begin{itemize}
\item $p(z)=z^2/2$ for $|z|\le .15$, $p''>0$, $|p'|\le1/4$, with $p''$ and its derivatives
decaying exponentially at infinity. This follows by choosing a positive even second derivative
equal to one on $[-.15,.15]$ with integral less than $.25$ on the positive half-line.
\item $a(u)=0$ for $u\le .03$, $a(u)=u$ on $[.06,1.8]$ and for $u\ge2.2$, and $a(u)=2$ on
$[1.9,2.1]$. Use smooth convex blends on the gaps. Thus $a\ge0$, $a(u)\ge u-.2$.
\item $q(u)=\delta u$ for $u\le .2$, $q(u)=\delta$ for $u\ge1.7$, with
\[
  k(u)=\int_0^u (v-1)q'(v)\,dv,\qquad k(2)=H.
\]
To arrange this, take $q'/\delta$ on $[0,\infty)$ equal to one through $.2$ and cut it off by
$.21$. Add two nonnegative bumps of fixed small radii centered at $1.1,1.5$ so the total mass is
one and the mean is $1+H/\delta$. The remaining mean tends to a number strictly between $1.1$ and
$1.5$. All derivatives of $q$ on fixed compact intervals are $O(\delta)$.

\end{itemize}
With $z=w-q(u)$ put
\begin{equation}\label{eq:system-1}
F(u,w)=(f(u),g(u,w)),\qquad g=k(u)+a(u)z+p(z).
\end{equation}
For classical solutions the equations in $u,z$ are Burgers with speed $u-1$ and
$z_t+(a(u)z+p(z))_x=0$. Across jumps we use the \emph{conserved} $u,w$. The eigenvalues are $u-1$
and $a+p'(z)$ with gap at least $.55$. A first eigenvector has first component one and the second
field is vertical, so genuine nonlinearity follows from $f''=1$ and $p''>0$.

To construct a global entropy we first solve for $P=\eta_w$.
\[
P_u=c(u,w)P_w,\qquad
c=\frac{g_u}{g_w-f'},\qquad P(0,w)=\tanh w .
\]
On compact $u$ intervals the characteristic velocity $-c$ has at most linear growth in $w$ and its
first two $w$ derivatives are bounded, by the tail condition on $p''$. The flow back to $u=0$ is a
diffeomorphism with first derivative bounded above and away from zero and bounded second
derivative. Thus $P_w>0$, and $P_w,P_{ww}$ decay exponentially in $|w|$ locally uniformly in $u$.
Since $c_u$ has at most linear growth, $P_{uu}=c_uP_w+c(c_wP_w+cP_{ww})$ is integrable in $w$ with
locally uniform bounds, and $P_u^2/P_w=c^2P_w$ is bounded there. Set
\[
\eta(u,w)=K(u)+\int_0^w P(u,y)\,dy .
\]
Choose $K''$ a smooth majorant of $1+\int_{\mathbb R}|P_{uu}|\,dy+\sup_w c^2P_w$. The Schur
complement gives positive definiteness. The equation for $P$ makes $D\eta\,DF$ closed.

\subsection{Prescribing the shock and the two inputs}\label{sec:system-2}

Write $X(0)=0$, $X'=s$, with $s$ continuous and nondecreasing. Take a smooth cutoff $\rho$ equal
to zero through $1/2$, equal to one from $3/4$ on, and $0\le\rho\le1$. For $0\le t<1$ put
\begin{equation}\label{eq:system-2}
\sigma(t)=\int_0^t\frac{\rho(r)}{1-r}\,dr,\qquad
s(t)=\frac{-\delta}{1+\sigma(t)},\qquad
b_*(t)=B\frac{1+\tfrac14\sin\sigma(t)}{1+\sigma(t)}.
\end{equation}
Put $s(1)=0$. On $1<t\le5/4$ put
\begin{equation}\label{eq:system-3}
s(t)=\frac{\delta}{1+\log(1/(t-1))},\qquad b_*(t)=3s(t).
\end{equation}
Continue $s$ smoothly and nondecreasingly to a constant smaller than $\delta$ by $t=3/2$, keeping
$b_*=3s$. The extension supplies initial labels only. Set $b_*(1)=0$.

For $t\ge h$ prescribe shock traces
\[
u_-=v(t)=2+2s(t),\quad u_+=r(t)=0,\quad
w_-=\ell(t),\quad w_+=b_*(t).
\]
Here $\ell$ is defined near $\delta$ by
\begin{equation}\label{eq:system-4}
H+2(\ell-\delta)+\tfrac12(\ell-\delta)^2-s\ell
=\tfrac12 b_*^2-s b_*=:Q_* .
\end{equation}
The relation $v=2+2s$ gives the first Rankine--Hugoniot equation and \eqref{eq:system-4} gives the
second. For $h\le t\le1/2$, $\ell=\delta$. Uniformly $\ell=\delta+O(\delta^2)$, as the derivative
of the left side in $\ell$ is $2+O(\delta)$. We use $\ell(t)$ for the trace in time and $\mathcal
L(r)$ for its
value at a prescribed speed $r$. Thus $\ell(t)=\mathcal L(s(t))$ on
the smooth time intervals. For the next differentiation the subscript
$s$ denotes a speed derivative. When $s$ varies before one,
\[
(2+\ell-\delta-s)\ell_s=\ell-b_*+(b_*-s)(b_*)_s.
\]
With $s=-\delta/(1+\sigma)$ the last product is $O(B)$, since $|b_*-s|\le 2\delta/(1+\sigma)$ and
$|(b_*)_s|\le C B(1+\sigma)/\delta$. After one the right hand side is $\ell+3s$. Thus on either
side $\ell_s$ is bounded above and below by positive multiples of $\delta$. The two definitions
agree at zero speed by \eqref{eq:system-4}. Both incoming amplitudes $v,\ell$ are nondecreasing in
time.

The small relative speed is essential here. On $h\le t<1$ differentiation of \eqref{eq:system-4} gives
\[
(b_*-s)b_*'=(G'(\ell)-s)\ell'+(b_*-\ell)s',\qquad
G(j)=H+2(j-\delta)+(j-\delta)^2/2.
\]
If $b_*-s\ge\kappa>0$, the emitted variation on a nonintersecting family of rays is at most
$C(\operatorname{TV}\ell+\operatorname{TV}s)/\kappa$. Here the two inputs have finite variation
while $b_*-s$ tends to zero. For comparison with the middle shock of~\cite{Titov}, the
one-dimensional Lopatinski determinant for our first shock, using
the outgoing vector $(0,1)$, has absolute value $|v-r|$, where $r$ is the right first state. It stays
bounded away from zero. It is the derivative $b_*-s$ of the relative
flux that vanishes. The two eigenvalues of the flux Jacobian at each
state remain separated.

\subsubsection{Initial labels and flatness}\label{sec:system-2-1}

On the left plateau where $u\in[1.9,2.1]$ the two equations are decoupled. For each $\tau\ge h$
the two incoming characteristics are prescribed to arrive at the shock at time $\tau$.
\begin{equation}\label{eq:system-5}
\begin{array}{lll}
u=v(\tau), & x=X(\tau)+(1+2s(\tau))(t-\tau),\\
w=\ell(\tau), & x=X(\tau)+(2+\ell(\tau)-\delta)(t-\tau).
\end{array}
\end{equation}
Use each line until $t=\tau$. These are \emph{separate} scalar parametrizations, each strictly
decreasing in $\tau$ at fixed $t\le\tau$, since the speed exceeds $s(\tau)$ and is nondecreasing.
Each fills a left half-line, up to the smooth far cutoff in Section~\ref{sec:system-3}.

Although $s'$ becomes unbounded, both \emph{initial spatial profiles are smooth}. Near $\tau=1$ on
either side, $|\tau-1|=C_\pm e^{-\delta/|s|}$. Consequently $\tau-1$ and $X(\tau)-X(1)$ are smooth
and flat in $s$ at zero. They are also smooth and flat in $\ell-\ell(1)$. Indeed all one-sided
derivatives of $\mathcal L(s)$ away from zero grow at most polynomially in $1/|s|$ by
\eqref{eq:system-2}--\eqref{eq:system-4}, and the same holds for the inverse by the lower bound on
$\ell_s$. The exponential absorbs every such power. At fixed $t<1$ the first line of
\eqref{eq:system-5} therefore has derivative $2(t-1)\ne0$ in $s$ at zero, and the second line has
derivative $t-1\ne0$ with respect to $\ell$. The inverse function theorem gives smooth profiles
through these labels. This also proves smoothness off the shock at positive times below one. Away
from $\tau=1$ the ordinary label parametrizations suffice. At $t=1$ the only singular label has
arrived at $X(1)$.

\subsection{Shock formation and compact support}\label{sec:system-3}

For $-h\le t<0$ the first component near zero is the centered compression $u=1+x/t$ between the
end speeds $1-2\delta$ and $-1$, with $w=q(u)$. On the two sides attach smooth tails of common
amplitude $A(\nu)=\gamma\psi(\nu)$, $0\le\nu\le1$, where $\psi(\nu)=\nu$ near zero, positive
inside and flat with value zero at one. Use arrival time $\theta(\nu)=h\exp(1-1/\nu)$ with
$\theta(0)=0$. Until $t=\theta(\nu)$ take
\begin{equation}\label{eq:system-6}
\begin{array}{ll}
u=2-2\delta+A,& x=(1-2\delta+A)t-(1-\delta+A)\theta,\\
u=-A,& x=(-1-A)t+(1-\delta+A)\theta .
\end{array}
\end{equation}
Use $w=q(u)$ there until time zero. On the left, $q=\delta$ throughout the tail. The $u$ line at
label $h$ is exactly the outer edge of \eqref{eq:system-6}. For $t<h$ the $w$ line at label $h$
lies farther left. Fill the gap by $w=\delta$, which agrees smoothly because the $w$ signal is
constant up to label $1/2$. To the right of \eqref{eq:system-6} use zero. All these near-shock
formulas use the same $a,q$ plateaus for small $\gamma$.

The derivatives in $\nu$ of the two positions in \eqref{eq:system-6} are opposites, the first
equal to $A'(t-\theta)-(1-\delta+A)\theta'$. It is negative up to arrival for small $\gamma$,
except at the focus itself. This follows from $A'>0$ near zero and the positive lower bound for
$\theta'$ away from zero. Flatness of $\theta$ at zero makes both joins to $1+x/t$ smooth to all
orders for $t<0$, and flatness of $\psi$ at one gives smooth joins to the outer states. Thus the
three formulas \eqref{eq:system-5}, \eqref{eq:system-6} and the centered compression give genuine
smooth data at $-h$.

For $0<t<h$ discard the absorbed labels of \eqref{eq:system-6}. The two remaining tails meet at
$X(t)=-\delta t$ with
\[
v=2-2\delta+A,\qquad r=-A,\qquad A=A(\theta^{-1}(t)).
\]
On the left $\ell=\delta$. On the right use $w=\delta u+z$ with $z$ the outgoing scalar solution
in Section~\ref{sec:system-4} and trace $b(t)>0$ determined by
\begin{equation}\label{eq:system-7}
\tfrac12 b^2+\delta b=\tfrac12B^2+\delta B-\delta(f(r)+\delta r).
\end{equation}
This is precisely the second jump equation, since $k(r)=\delta f(r)$. Choose $\gamma$ sufficiently
small after $\delta$, including the formation tolerance (Section~\ref{sec:range-4}). Then $B/2\le
b\le B$ and $(b')^+\le B/8$. Indeed $b$ decreases while $\psi$ initially increases, and the
inverse arrival derivative is bounded away from the initial end. At $h$ it matches $B$ to all
orders. For $t\ge h$ use $b=b_*$. In all cases $Q=b^2/2-sb$ is strictly positive except at $1$.
The first shock has $v>r$ and $s=(v+r)/2-1$ throughout.
In particular the two extreme velocities of the centered compression
match the tail velocities at $\nu=0$. To see smooth matching at the
initial time directly, subtract $(u-1)t$ from the position in
\eqref{eq:system-6}. The difference is flat in $\nu$ at zero and
$dx/d\nu=\pm\gamma h$ there at $t=-h$. Hence the inverse profiles
agree to all orders with the linear compression.

Only compact support remains to arrange. By \eqref{eq:system-5} the two far left states are
constant, say $v_\infty,\ell_\infty$. To their left use two widely separated smooth increasing
ramps with flat ends. In the first, $u$ goes from zero to $v_\infty$ with $w=q(u)$. In the second
keep $u=v_\infty$ and increase $w$ from $\delta$ to $\ell_\infty$. They evolve as noninteracting
scalar smooth expansive waves by \eqref{eq:system-1}. For instance place their initial transitions
in $[-60,-59]$ and $[-30,-29]$, well outside the active region of \eqref{eq:system-5}. This
finishes the prescription of $U_0$ and the solution outside the right-hand outgoing region.

\subsection{The emitted wave and the singular time}\label{sec:system-4}

On $x>X(t)$ we have $q(u)=\delta u$, $k(u)=\delta f(u)$, $a(u)=0$. Thus $z=w-\delta u$ solves
ordinary Burgers even in the presence of the smooth outgoing-side $u$ tail. Its initial value at
formation is zero on $x>0$. Put
\[
V(t)=-\int_0^t Q(\tau)\,d\tau .
\]
For $0<t\le1$ set $z=W_x$ a.e., with
\begin{equation}\label{eq:system-8}
W(t,x)=\min\left\{
\inf_{y\ge0}\frac{(x-y)^2}{2t},
\quad\inf_{0\le\tau<t}\left[V(\tau)+\frac{(x-X(\tau))^2}{2(t-\tau)}\right]\right\}.
\end{equation}
For $1<t\le5/4$ restart \eqref{eq:system-8} at time one. The first cost is then
$W(1,y)+(x-y)^2/(2(t-1))$ for $y\ge X(1)$, and $1\le\tau<t$ in the second cost. Use
$W(t,X(t))=V(t)$.

We use the scalar entropy theory of Kruzhkov~\cite[Sections~3--4]{Kru}
for bounded data and smooth fluxes. In particular the local
$L^1$ contraction on cones uses the maximum of the absolute flux
derivative on the range of the states. We will also use global
contraction for integrable data and its consequence for spatial
translates, the $BV$ estimate. For Burgers the local formula for the
potential on the full line is the infimum of the initial potential
plus the quadratic chord cost. One can obtain it directly by taking
the limit in the logarithm of the heat integral, as in
Section~\ref{sec:limit-2}. Indeed the minimum determines the limit of
$-2\varepsilon$ times the logarithm, and the spatial derivatives
converge to the entropy solution by scalar vanishing viscosity.
Minimizing feet are nondecreasing in the final position, by comparing
the costs with the two feet interchanged. This gives the one-sided
bound $1/\Delta t$ on the slope at elapsed time $\Delta t$.

We verify the boundary version \eqref{eq:system-8}. The wall $X$ is convex, so every chord from an
allowed starting point stays on the allowed side. All costs dominate $V(t)$, and the boundary cost
tends to $V(t)$ at the wall. Splitting a minimizing segment a short time before its endpoint gives
the local Hopf--Lax formula in the interior. Indeed on compact interior subsets new emissions in
the last sufficiently short time have prohibitive cost, and straightening any broken segment only
reduces its cost. Thus $W_x$ is locally the scalar entropy solution, by the ordinary scalar
Hopf--Lax theorem. At an interior minimizing label $\tau$ the chord speed $m=(x-X(\tau))/(t-\tau)$
satisfies
\[
0=m^2/2-s(\tau)m-Q(\tau)
=\tfrac12 (m-b(\tau))(m+b(\tau)-2s(\tau)).
\]
Since $m>s(\tau)$, we have $m=b(\tau)$. The limiting endpoint at the start of a slab can always be
counted as an initial point. Away from times zero and one the solution is smooth up to the wall
locally in time on its right. In fact, near the wall all minimizing labels must be close to $t$ by
the strict drop of $V$, and
\begin{equation}\label{eq:system-9}
x=X(\tau)+b(\tau)(t-\tau)
\end{equation}
has derivative $s-b<0$ at $\tau=t$. This proves the boundary trace used in the jump condition. The
neighborhoods can be chosen uniformly on compact time intervals avoiding zero and one.

For $t\le1$ the right side of \eqref{eq:system-9} is strictly decreasing on $0<\tau<t$. On the
early tail use \eqref{eq:system-7} and $B/2\le b$. In \eqref{eq:system-2} we have
$(1-\tau)b'(\tau)\le b(\tau)/3$. The derivative of \eqref{eq:system-9} is then at most
$s(\tau)-2b(\tau)/3<0$. For $X(t)<x<Bt$ the unique critical label minimizes the second cost, by
the sign of its derivative. If $x<0$ this beats the initial cost by comparison at $\tau=0$. If
$x\ge0$ the initial cost is zero, and the minimum emission cost increases strictly from a negative
value at $x=0$ to $B^2t/2$ at $x=Bt$. Thus there is one leading shock. For $x\ge Bt$ we have
$z=0$. During $0<t<h$ the right tail of \eqref{eq:system-6} can still have nonzero $u$ and
$w=\delta u$ there. The labels $\tau\ge1/2$ satisfying $\tau<t$ all occur behind the front since
\[
X(\tau)+b(\tau)(t-\tau)\le -\delta/2+B<0 .
\]
The characteristic description extends down to the wall at $t=1$ with limiting value zero.

In particular the late variation is exactly the variation of \eqref{eq:system-2} in the $\sigma$
coordinate up to $\sigma(t)$. The two monotone inputs, the outer ramps and the early output
together contribute bounded variation. Hence
\[
\operatorname{TV}_x U(t)
=\frac B4\int_0^{\sigma(t)}\frac{|\cos y|}{1+y}\,dy+O(1).
\]
The integrand numerator has mean $2/\pi$ and bounded primitive after subtraction of its mean.
Since $\sigma(t)=\log(1/(1-t))+O(1)$, this gives the asymptotic as $t\uparrow1$. The recovery
estimate (Section~\ref{sec:recovery-4}) treats $t\downarrow1$. The solution tends in $L^1$ to the
stated profile at $1$ by bounded convergence and strict inversion in \eqref{eq:system-9} away from
the wall and front. At the trace itself every tail of the oscillation has infinite variation.

\emph{Recovery.} In the restarted formula, $W(1,\cdot)$ is nondecreasing and $B$-Lipschitz. An
initial minimizer at $y=X(1)$ can be excluded for $x>X(t)$, since the right slope of $W(1,\cdot)$
there is zero. Other initial minimizers have speed in $[0,B]$. Boundary minimizers have speed
$b(\tau)=3s(\tau)$, bounded by $3\delta$. All states therefore stay in the quadratic range of $p$.
These speed bounds give finite propagation on the right. At restart the local scalar formula gives
$L^1$ continuity away from the wall, and the omitted wall interval has arbitrarily small length.
For a compact time slab after one the boundary collar is smooth and the local one-sided Burgers
estimate gives uniformly bounded variation on the rest of the bounded support.

More precisely, at $t>1$ the boundary-fed portion is an interval adjacent to the wall and its
labels are nonincreasing in $x$. For two different boundary times the later chord has larger slope
at the same $x>X(t)$ by convexity of $X$. It also has larger slope than every chord from an
initial point. Comparing the costs at two spatial points proves the ordering. Thus $z$ is
nonincreasing on this portion. Beyond it the solution equals the scalar Cauchy evolution from the
trace extended by zero on the left, since the extra initial points to the left never improve the
minimum. The variation of $z^2$ there is bounded uniformly down to time one. Indeed $z(1)^2$ has
bounded variation by \eqref{eq:system-2}, and a scalar Burgers solution from nonnegative compactly
supported data with square in $BV$ is Lipschitz in time into $L^1$. Approximate by smoothing the
square and taking regularized square roots $\sqrt{v+\nu}-\sqrt{\nu}$. These approximants converge
in $L^1$ by bounded convergence on a fixed compact interval. Their squared variations stay bounded
since $v\mapsto(\sqrt{v+\nu}-\sqrt{\nu})^2$ is $1$-Lipschitz on $[0,\infty)$. The short classical
flow has initial $L^1$ speed bounded by half that variation, and scalar contraction propagates the
bound and passes it to the limit. The equation then bounds the spatial variation of the squared
solution by testing spatially and differentiating in time, first almost everywhere and then on
every slice by lower semicontinuity. In particular $\operatorname{TV}_x F(U)$ is uniformly bounded
through the singularity. The weak equation yields time Lipschitz continuity of $U$ into $L^1$ as
well.

\subsection{Liu condition through the critical shock}\label{sec:system-5}

At each $t>0$ the main jump goes from $(v,\ell)$ to $(r,\delta r+b)$. For an intermediate first
coordinate $y$ decreasing from $v$ to $r$, set
\[
\sigma_y=(v+y)/2-1=s+(y-r)/2,\qquad
R(y)=g(v,\ell)-\sigma_y\ell-k(y)+\sigma_y q(y).
\]
The second coordinate is $q(y)+Z$ with
\[
(a(y)-\sigma_y)Z+Z^2/2=R(y).
\]
Take the larger root. For $y\ge .06$ the linear coefficient is bounded below by $.02$ for
sufficiently small $\delta,\gamma$, and $R=O(\delta)$ uniformly. The root is small and the
derivative in $Z$ is positive. For $r\le y\le .06$ we have the exact identity
\[
R(y)=Q+\tfrac12(y-r)(\delta v-\ell),
\]
by $q(y)=\delta y$ and $f(y)-\sigma_y y=f(v)-\sigma_y v$. Here $\delta v-\ell>0$. The larger root
is nonnegative, bounded by $2(\sigma_y-a(y))^++\sqrt{2R(y)}<.15$, and has positive derivative of
the quadratic in $Z$ except at the terminal point when $t=1$. These bounds justify using
$p(Z)=Z^2/2$. At $y=v$ the branch has $q(v)+Z=\ell$, and at $y=r$ it has $Z=b$. It starts on the
first characteristic family, since the second eigenvalue is separated and the tangent solves the
differentiated jump equations. The speed decreases strictly, proving Liu. More explicitly, along
any smooth parameter $\theta$ increasing from
the left state $A$ to the right state, write $V(\theta)$ for the
running state and $\lambda(\theta)$ for the shock speed. The identity
\[
\frac{d}{d\theta}\big(q_\eta(V)-q_\eta(A)-\lambda(\eta(V)-\eta(A))\big)
=\lambda'\big(\eta(A)-\eta(V)-D\eta(V)\cdot(A-V)\big)
\]
follows by differentiating the jump equation. Here $D\eta$ denotes the
gradient. Convexity gives the sign of the defect and strict convexity
gives strict dissipation for a nontrivial shock. At the exceptional terminal point the equation
has nonzero derivative in $y$ at $Z=0$, so the last piece is smooth with $Z$ as parameter. The
shock is strict Lax except at this terminal time, where $g_w(0,0)=s=0$.

Other jumps on the right are scalar compressive Burgers jumps. At formation the incoming
compression fan has nonconstant values in a sector of positive angle. At time one the right trace
is zero and the left limits are $2,\ell(1)$. They give the critical jump even in spacetime, by
\eqref{eq:system-5}, \eqref{eq:system-9} and the restarted formula. Close to $(1,X(1))$
boundary-fed states tend to zero and initial minimizers sample the small right trace. On either
open smooth wall slab the right collar is smooth, so the scalar shocks do not meet the wall there.

The weak equation follows from the pieces, the two jump equations and strong time continuity. In
particular the focus at zero contributes no time atom. The compression region collapses with width
$O(|t|)$, the flanks converge by their characteristic formulas and the newly emitted region has
width $O(t)$ for positive $t$. Every convex entropy inequality follows on the large shock by
integrating the Liu entropy identity along this decreasing branch, and on the right by scalar
entropy admissibility. More explicitly, $z$ solves Burgers there and $w=\delta u+z$ with $u$
smooth. In these conservative coordinates the system is diagonal with distinct speeds, so on the
product of the small state intervals used on the right any compatible entropy has zero mixed
derivative and is a sum of scalar entropies. Strong traces glue the inequalities at zero and one.
The viscosity proof (Section~\ref{sec:limit}) identifies this particular solution as the limit of
the exact unforced equations.

\subsection{Variant with strict Lax inequalities at every approximate jump}\label{sec:system-6}

Keep the flux and the solution on the outgoing side through time one. Modify the incoming data and
the continuation so that $(1,X(1))$ is a compression focus and no longer a two-state approximate
jump. The first loss of $BV$, the asymptotic, smooth compact data, the range bound
(Section~\ref{sec:range}) and the convergence in Section~\ref{sec:limit} all persist. The strict
inequalities approach equality on one side as $t$ increases to one.

Fix $c=\delta/4$. For $t>1$ use
\[
s(t)=c+\frac{\delta/2}{1+\log(1/(t-1))}\quad(1<t\le5/4),
\qquad b_*(t)=3s(t)
\]
and again extend smoothly to a nondecreasing constant below $\delta$ by $3/2$. Thus $X$ is still
convex, with left and right speeds zero and $c$ at time one. Keep \eqref{eq:system-4} and fill the
missing range $0\le s\le c$ by the same algebraic rule $b_*=3s$, $\ell=\mathcal L(s)$ of the
positive-speed side. The two incoming label maps \eqref{eq:system-5} include this whole range with
$\tau=1$ and $X(\tau)=X(1)$. Concretely the inserted portions for $t<1$ are
\[
x=X(1)+(1+2s)(t-1),\qquad
x=X(1)+(2+\ell-\delta)(t-1),
\]
respectively. In each formula the label is its own amplitude. They fill exactly the two gaps,
monotonically, and collapse at time one. As in Section~\ref{sec:system-2} the arrival maps in each
amplitude are flat at the lower end of the inserted interval. They are flat at the upper end as
well, now by the exponential in $1/(s-c)$. Hence the incoming initial data remain smooth. For
$t>1$ all the inserted labels have been absorbed. The $u$ solution remains the scalar entropy
solution by the jump speed formula, smooth characteristics and strong time continuity. The
right-hand construction, with \eqref{eq:system-8} restarted at one, uses $Q>0$ on each side of
one. Convergence to the trace at restart uses only bounded states, finite speed and the scalar
formula away from the wall, even though the new boundary value tends to $3c$ from above.

The left incoming $u$ fan of width $2c(1-t)$ occupies a fixed sector on rescaling around
$(1,X(1))$. Its slopes range from $1$ to $1+2c$, and its first component is nonconstant there.
This excludes a two-state approximate jump. At all remaining wall jumps the discriminant in
Section~\ref{sec:system-5} is strictly positive and the right second speed exceeds the shock
speed, so all such shocks are strict Lax on the entire positive-strength branch. This also holds
for the scalar Burgers shocks on the right. All these shocks have strictly positive dissipation
for every strictly convex entropy. The convergence argument in Section~\ref{sec:limit} uses
\eqref{eq:limit-3} across the focus. For the stronger estimates on the
viscous family we distinguish these two data in
Sections~\ref{sec:inputs} and~\ref{sec:transition}.

In both versions the system is genuinely nonlinear on every compact state box. The variant uses
the same flux with different initial data. Both constructions use large data and a family of
shocks approaching a characteristic endpoint.

\section{Uniqueness from two entropy inequalities}\label{sec:two}

\begin{proposition}[Two inequalities]\label{prop:two}
For either datum of Section~\ref{sec:system}, the solution $U$ is \emph{unique} among bounded weak
solutions with the same initial data satisfying the inequalities for
\[
\eta_1(u,w)=u^2/2,\qquad \eta_2(u,w)=\eta(u,w),
\]
where $\eta$ is any fixed smooth system entropy with positive definite Hessian, for instance the
entropy of Section~\ref{sec:system-1}. Here $\eta_1$ is convex and degenerate in $w$. The
competitors may be arbitrary bounded weak solutions in the Cauchy formulation of
Section~\ref{sec:intro}.
\end{proposition}

\subsection{Scalar potentials}\label{sec:two-1}

We use Cao and Chen~\cite[Theorem~2.3]{CC} with zero error measure. In an open spacetime set, for
a convex locally Lipschitz scalar flux $H$ and locally bounded weak solution $v$, one strictly
convex scalar entropy inequality makes its potential
\[
A_x=v,\qquad A_t=-H(v)
\]
a viscosity solution of $A_t+H(A_x)=0$. We apply this local statement on domains where the
potential is already defined. Each conserved component on the full strip gives a globally
Lipschitz potential by the distributional conservation law and boundedness. The spatial derivative
of its continuous initial restriction is the initial state by the weak formulation.

We recall a comparison argument for the two domains needed here. Two Lipschitz potentials on the
whole strip, or on $x>X(t)$, with the same initial values and the same continuous lateral values
when present, coincide if both solve the same Hamilton--Jacobi equation in the interior. In our
applications both extend as Lipschitz functions to the full strip and agree along the entire
initial line, so their difference is bounded. After shifting the initial time to zero, suppose
$A>B$ somewhere before an interior time $T$. For small fixed $\lambda>0$, then sufficiently small
$\mu>0$, maximize
\[
A(t,x)-B(s,y)-\lambda t-\frac{\lambda}{T-t}
-\mu\sqrt{1+x^2}-\frac{(t-s)^2+(x-y)^2}{2\alpha}
\]
on two copies of the closed domain through $T$, taking $t<T$. The maximum stays positive. The
maximizing points remain in a fixed compact set as $\alpha\downarrow0$ by the bounded difference
and Lipschitz bounds. They coalesce at interior points along subsequences by the boundary values
and time penalty. With $p=(x-y)/\alpha$ the viscosity tests give
\[
\lambda+\lambda/(T-t)^2
\le H(p)-H(p+\mu x/\sqrt{1+x^2}).
\]
The slope $p$ is bounded by the spatial Lipschitz constant of $B$ at an interior test. This
contradicts small $\mu$. Reverse the roles for equality.

Apply the scalar result with $H=f$ and entropy $u^2/2$ to the first component of any competitor
$\widetilde U$ and to $U$. Normalize the initial primitives identically. Comparison on the full
strip gives $\tilde u=u$ a.e.

\subsection{Before formation and on the incoming side}\label{sec:two-2}

Where $U$ is smooth use relative entropy and relative flux
\[
E=\eta(\widetilde U)-\eta(U)-D\eta(U)(\widetilde U-U),\qquad
J=q_\eta(\widetilde U)-q_\eta(U)-D\eta(U)(F(\widetilde U)-F(U)).
\]
On bounded ranges $E\asymp|\widetilde U-U|^2$, $|J|\le C E$, and
\[
E_t+J_x\le
-\partial_x D\eta(U)\big(F(\widetilde U)-F(U)-DF(U)(\widetilde U-U)\big)
\le C|U_x|E .
\]
This follows by testing the weak equations with $D\eta(U)$ and using symmetry of $D^2\eta\,DF$.
Before formation, on any closed interval starting at $-h$ and ending strictly before zero, the
gradient is bounded and the initial relative entropy vanishes. Integration with weight
$\omega(x)=\exp(-\sqrt{1+x^2})$ gives $E=0$ by Gronwall, since $|\omega'|\le\omega$.

After formation the reference solution is smooth on the left, with bounded gradient at each fixed
positive distance from the wall, including through time one by the incoming label maps
(Section~\ref{sec:system-2}). The only collapsed labels at times zero and one reach the wall
itself. In a fixed strip just left of $X(t)$ one has $u\in[1.9,2.1]$ and $g_w(u,\cdot)\ge7/4$ on
the entire line of second states. Since the first states agree,
\[
J=\int_w^{\tilde w}(\eta_w(u,r)-\eta_w(u,w)) g_w(u,r)\,dr\ \ge\ (7/4)E .
\]
Use the weight $\omega(x)\chi((X(t)-x)/d)$ for small fixed $d>0$, with $\chi$ smooth
nondecreasing, zero through one and one from two. The extra term in the integral estimate is
$\omega \chi'(X'E-J)/d\le0$ since $X'\le\delta$. Extend $X=-\delta t$ to just before zero and
start the estimate there. The reference is smooth on this truncated region through formation, and
$E=J=0$ at negative times. Gronwall with a constant depending on $d$ gives equality for
$x<X(t)-2d$. The weighted tests follow by truncation in space and smooth approximation of the
Lipschitz wall. Sending $d$ to zero gives equality on the full incoming side.

\subsection{The outgoing side}\label{sec:two-3}

Use a potential on the \emph{whole} strip for the linear combination $z=w-\delta u$ of conserved states,
\[
A_x=z,\qquad A_t=-g(u,w)+\delta f(u).
\]
Normalize both potentials alike initially. Their gradients agree before formation and on the
incoming side afterwards. Hence they agree there and by continuity along the entire moving wall,
including the focus. This fixes boundary values without taking derivatives on the wall.

On $x>X(t)$, $t>0$, we have $u\le .03$ and $g(u,w)=\delta f(u)+p(z)$ for every $w$. In the linear
coordinates $(u,z)$ the system is diagonal. Its speeds are distinct, so compatibility gives
$\eta_{uz}=0$ in these coordinates on this product region. Thus $\eta=E_0(u)+E_1(z)$ there and its
flux splits in the same way. The scalar entropy $E_1$ is strictly convex. The $u$ part contributes
equality since $u$ is smooth in the open outgoing domain. Both second states in these coordinates
therefore satisfy the scalar entropy inequality for $E_1$ with convex flux $p$. By
Section~\ref{sec:two-1} both potentials solve $A_t+p(A_x)=0$ in the viscosity sense. They agree at
time zero and on the wall, so comparison gives equality throughout. Taking spatial derivatives
proves the assertion.

\section{Variation forced by one entropy}\label{sec:one}

For the flux of Theorem~\ref{th:example}, fix any one smooth system entropy $\eta$ with positive
definite Hessian on $\mathbb R^2$, for instance the one constructed with the flux
(Section~\ref{sec:system-1}). We prove the remaining part of Theorem~\ref{th:selection} for both
data.

\begin{proposition}[Ordered traces and uniqueness]\label{prop:trace-unique}
Among bounded weak solutions of the Cauchy problem with the inequality for $\eta$, the constructed
solution is unique if the first component $u$ has the strong trace property along Lipschitz
curves. The second component $w$ is only assumed bounded. The Cauchy and uniqueness conventions
are those of the two-entropy theorem (Section~\ref{sec:two}). In particular the continuous-in-time
representative has the prescribed non-$BV$ slice. The choice of $\eta$ is independent of any bound
on a competitor.
\end{proposition}

Here the trace assumption means that for each Lipschitz $x=h(t)$ the two essential one-sided
limits of $u(t,\cdot)$ at $h(t)$ exist for a.e.\ $t$. Equivalently the essential suprema of the
one-sided trace errors over widths $r$ tend to zero in local $L^1(dt)$. The constructed first
component has this property by its spatial $BV$ bound. In fact only a countable family of curves
determined by the competitor is used, as specified in Section~\ref{sec:one-3}.

\emph{Deduction of the variation assertion of Theorem~\ref{th:selection}.} Every bounded
competitor with this one entropy inequality satisfies
\[
\operatorname*{ess\,sup}_{-h<t<1}\operatorname{TV}_x \widetilde U(t)=\infty .
\]
Indeed, Proposition~\ref{prop:trace-unique} applies on every shorter slab. If $\tilde
u(t,\cdot)\in BV_{\rm loc}$ for a.e.\ $t<1$, the trace assumption holds there and the competitor
agrees a.e.\ with $U$ through the approach to one. Its variation then grows as
$(B/(2\pi))\log\log(1/(1-t))+O(1)$ for a.e.\ $t\uparrow1$. For a time-continuous representative
the same conclusion holds at every such time and its time-one slice is fixed. Otherwise the first
component already fails local $BV$ on a positive-measure set of earlier times. In particular, any
$C_tL^1_{\rm loc}$ solution with uniformly bounded spatial variation on compact time intervals
before one has the same first singularity.

\subsection{A single entropy excludes every jump with increasing first state}\label{sec:one-1}

\begin{lemma}[Sign of a jump]\label{lem:ordered}
For every Rankine--Hugoniot pair $(l,W),(r,V)$ with $l<r$ and speed $\sigma=(l+r)/2-1$, the
entropy flux $Q$ satisfies
\begin{equation}\label{eq:one-1}
[Q]-\sigma[\eta]>0.
\end{equation}
The brackets denote right minus left.
\end{lemma}

For $l\le y\le r$ put $\sigma_y=(l+y)/2-1$ and solve
\[
g(y,V_y)-\sigma_y V_y=g(l,W)-\sigma_y W.
\]
This gives a single smooth Hugoniot graph through the two states for arbitrary jump size. Indeed
$f'(y)=y-1$, so the derivative of the left side in its second state satisfies
\[
g_w(y,\cdot)-\sigma_y\ge .55+(y-l)/2.
\]
The bound holds on the entire real line, giving existence, uniqueness and smoothness. With
$U_y=(y,V_y)$, differentiation of $F(U_y)-F(U_l)=\sigma_y(U_y-U_l)$ and entropy compatibility give
\begin{equation}\label{eq:one-2}
\begin{aligned}
&\frac{d}{dy}\left(Q(U_y)-Q(U_l)-\sigma_y(\eta(U_y)-\eta(U_l))\right)\\
&\qquad=\tfrac12\big(\eta(U_l)-\eta(U_y)-D\eta(U_y)(U_l-U_y)\big)>0
\qquad(y>l).
\end{aligned}
\end{equation}
The defect starts at zero, proving \eqref{eq:one-1}.

\subsection{Normal fluxes on a Lipschitz curve}\label{sec:one-2}

Fix a bounded competitor and a Lipschitz curve with the assumed first-component traces. For almost
every time there exist $w_-,w_+$ such that the states $(u_-,w_-)$ and $(u_+,w_+)$ with the
prescribed first traces satisfy
\begin{equation}\label{eq:one-3}
[f]-\sigma[u]=[g]-\sigma[w]=0,\qquad
[Q]-\sigma[\eta]\le0,\qquad \sigma=h'(t).
\end{equation}
This follows from the scalar blow-up argument (Section~\ref{sec:traces}). The argument uses strict
convexity of $g$ and $\eta$ in $w$ and does not impose traces on $w$. By \eqref{eq:one-1} the
first states satisfy $u_-\ge u_+$.

\subsection{Recovering the scalar solution without its entropy inequality}\label{sec:one-3}

We give a direct characteristic argument for bounded weak Burgers solutions having ordered traces.
Let $A_x=u$, $A_t=-f(u)$ on the whole strip, with the common initial primitive at $t_i=-1/32$. The
potential is Lipschitz. Along a Lipschitz curve with traces, differentiation yields
\begin{equation}\label{eq:one-4}
\frac{d}{dt}A(t,h(t))=-f(u_\pm)+h'u_\pm .
\end{equation}
Average the chain rule for almost every spatial translate of the curve over either one-sided
interval of shifts tending to zero. The trace property and uniform convergence of the translated
primitives prove \eqref{eq:one-4} in distributions and hence a.e.

Fix an endpoint $(T,x)$ and run time backwards, with $\tau=T-t$. Put $b(\tau,y)=1-u(T-\tau,y)$ and define
\[
b_n(\tau,y)=\operatorname*{ess\,sup}_{z\in\mathbb R}
\{b(\tau,z)-n|z-y|\},\qquad
H_n'=b_n(\tau,H_n),\qquad H_n(0)=x .
\]
The fields are measurable in time (test strict superlevel sets by positive measure), bounded by
$\|b\|_\infty$ and $n$-Lipschitz in space. They decrease with $n$. Scalar ODE comparison gives
$H_n\downarrow H$ uniformly, with $H$ Lipschitz. Apply Section~\ref{sec:one-2} just on
$h(t)=H(T-t)$. At a.e.\ $\tau$ the spatial traces satisfy $b_-\le b_+$. Then
\[
b_n(\tau,H_n(\tau))\longrightarrow b_+(\tau,H(\tau)).
\]
Indeed $H_n\ge H$ and points arbitrarily close on the right of $H_n$ give the lower bound up to
the right trace error. Only points within $(2\|b\|_\infty+1)/n$ of $H_n$ matter for the upper
bound, so the larger of the two traces bounds the limsup. Hence $h'=u_+-1=f'(u_+)$ by dominated
convergence. Equation \eqref{eq:one-4} gives equality along this path in the action bound, with
$f^*(v)=(v+1)^2/2$,
\[
A(T,x)=A(t_i,h(t_i))+\int_{t_i}^T f^*(h')\,dt
\ \ge\ \inf_y\left\{A(t_i,y)+(T-t_i) f^*((x-y)/(T-t_i))\right\}.
\]
The opposite inequality holds along every straight segment by $-f(u)+vu\le f^*(v)$, using almost
every spatial translate and continuity. This identifies $A$ uniquely. Endpoints in a countable
dense set suffice by continuity. The argument only requires the traces on their limiting curves.

Thus $u$ equals the constructed first component. Sections~\ref{sec:two-2}--\ref{sec:two-3} now
recover $w$ using just the chosen $\eta$. This finishes the theorem.

\section{Normal fluxes with one component trace}\label{sec:traces}

We now prove \eqref{eq:one-3}. The flux is triangular with $g_{ww}>0$ and the chosen entropy has
$\eta_{ww}>0$. Fix a Lipschitz curve $x=h(t)$ with essential one-sided traces of $u$ for
a.e.\ $t$. We only need the two states in the normal flux relations at a.e.\ time.

\begin{lemma}[Blow-up at the curve]\label{lem:normal}
At almost every point of the curve, a sequence of spacetime dilations
of the solution about that point converges in $L^1_{\rm loc}$ to two
constant states on the half-planes cut out by the tangent. The first
coordinates of these states are the prescribed traces.
\end{lemma}

The proof has three steps. After rescaling, entropy dissipation away
from the tangent disappears. On each side the second component
becomes compact by an identity for two scalar fluxes. Finally, equality
in the scalar entropy law lets us run the equation in both directions
of time.

\subsection{A typical rescaling}\label{sec:traces-1}

Let $\mu=-\partial_t\eta-\partial_x Q\ge0$ be the entropy dissipation, a locally finite measure.
Use a Lipschitz potential $B_x=w$, $B_t=-g(u,w)$ on the whole strip. At a.e.\ interior time $t_0$
the following hold.

\begin{itemize}
\item The functions $h$ and $B(t,h(t))$ are differentiable there. Denote their derivatives by
$\sigma$ and $-c$.
\item Under $(t,x)=(t_0+r\tau,h(t_0)+r(y+\sigma\tau))$, the first field converges in local $L^1$
on each half-plane $\pm y>0$ to the constant $u_\pm(t_0)$. Indeed take Lebesgue points of the
traces and of the essential suprema of their errors over every one-sided width $1/n$. On compact
subsets of each half-plane the points are on the stated side for small $r$, within $1/n$ of the
curve. First send $r$ to zero and then $n$ to infinity.
\item The rescaled dissipation $r^{-1}\mu$ in these coordinates tends locally weakly to
$\gamma\,d\tau\,\delta_0(dy)$ for some $\gamma\ge0$. For the part on the graph use differentiation
of its time projection with respect to Lebesgue measure and differentiability of $h$. For the
off-graph part restrict first to the tube $|x-h(t)|<1/n$ and differentiate its time projection.
These densities decrease a.e.\ to zero by local finiteness. Each compact rescaled set lies in
every fixed tube for sufficiently small $r$, proving the assertion.

\end{itemize}
Write $u_r,w_r$ for the rescaled fields and
\[
B_r=\frac{B(t,x)-B(t_0,h(t_0))}{r}.
\]
After taking a subsequence these potentials converge locally uniformly to a Lipschitz function
$B_*$ with $B_*(\tau,0)=-c\tau$. Their derivatives satisfy
\[
(B_r)_y=w_r,\qquad (B_r)_\tau=-g(u_r,w_r)+\sigma w_r.
\]

\subsection{Compactness on each open half-plane}\label{sec:traces-2}

On either side write $a=u_\pm(t_0)$ and use the scalar functions
\[
H(v)=g(a,v)-\sigma v,\quad E(v)=\eta(a,v),\quad
J(v)=Q(a,v)-\sigma\eta(a,v),\qquad J'=E'H'.
\]
Extract a Young measure for $w_r$ on its compact range, denoting pointwise integration by bars. In
all undifferentiated products the replacement $u_r\mapsto a$ costs $o(1)$ locally in $L^1$. The
rescaled entropy field
\[
D_r=(\eta(u_r,w_r),\, Q(u_r,w_r)-\sigma\eta(u_r,w_r))
\]
has divergence tending to zero in measure norm on each compact subset of the open half-plane. Thus
$D_r\cdot\nabla B_r$ tends distributionally to $(\bar E,\bar J)\cdot\nabla B_*$. To see this
integrate by parts with a compact test times $B_r$, using uniform convergence and the divergence
bound. Lipschitz tests are justified by mollification. Since $\nabla B_*=(-\bar H,\bar v)$, this
gives
\[
\overline{vJ-EH}=\bar v\,\bar J-\bar E\,\bar H .
\]
Twice the difference of the sides is the double average of
\[
(v-z)(J(v)-J(z))-(E(v)-E(z))(H(v)-H(z)).
\]
For $v\ne z$ this is positive. Dividing by $(v-z)^2$ gives the covariance of the two strictly
increasing functions $E',H'$ on the uniform interval between $v,z$. Thus the measure is a point
mass. The second component converges strongly in local $L^1$ to $v=(B_*)_y$ on that side, with
\begin{equation}\label{eq:traces-1}
(B_*)_\tau=-H(v),\qquad v_\tau+H(v)_y=0,\qquad E(v)_\tau+J(v)_y=0.
\end{equation}

\subsection{Half-plane rigidity}\label{sec:traces-3}

We show that \eqref{eq:traces-1} on a full time half-plane with $B_*(\tau,0)=-c\tau$ forces $v$
constant. By Cao and Chen~\cite[Theorem~2.3]{CC} $B_*$ solves the Hamilton--Jacobi equation with
Hamiltonian $H$ in the viscosity sense. The entropy equality also applies in reversed time to
$-v(-\tau,y)$ with convex flux $H(-\,\cdot\,)$ and entropy $E(-\,\cdot\,)$. Its entropy flux is
$-J(-\,\cdot\,)$ and its potential is $-B_*(-\tau,y)$.

Here are details of the interior characteristic argument. Modify $H$ outside a slightly larger
interval than the bounded state range to have $0<m\le H''\le M<\infty$ globally, extending $J$ by
$J'=E'H'$ outside the range. This preserves \eqref{eq:traces-1} and the viscosity conclusions by
the same theorem. The Legendre transform $L$ has $L''\le1/m$. In each direction of time there is a
local Hopf--Lax formula on sufficiently short intervals at positive distance from the boundary.
For instance extend the potential at the earlier time as a Lipschitz function on the line with the
same spatial Lipschitz bound $K$. At elapsed time $s$ take the infimum of the extended function at
$z$ plus $sL((y-z)/s)$. This evolution stays $K$-Lipschitz in space by translation. Minimizing
velocities are bounded since $|L'|\le K$ at a minimum. Splitting line segments by convexity gives
dynamic programming. Testing over short backward segments with arbitrary velocities at a maximum,
and minimizing velocities at a minimum, gives the viscosity inequalities.

To localize comparison with this formula take an interior interval $(a,b)$ and shrink it at each
end at speed $V>\sup_{|p|\le K}|H'(p)|$. Use the penalty
\[
\epsilon\left((y-a-Vs)^{-1}+(b-Vs-y)^{-1}+s\right).
\]
In the doubled-variable comparison of Section~\ref{sec:two-1} penalize the difference by this
function at the first point. Its time derivative exceeds $V$ times its absolute spatial
derivative, and both tested Hamiltonian slopes are bounded by $K$ by spatial Lipschitz continuity.
An additional positive penalty $\epsilon/(S-s)$ excludes the top time $S$ strictly before the
interval collapses. The same argument in reverse order gives equality on the smaller interval.
This proves localization, and applies also to reversed time.

The formula yields semiconcavity in space at every interior point, locally uniformly in time,
since the infimum has upper second difference bound $1/(ms)$ for fixed elapsed time $s$. Reversal
gives semiconvexity as well. Hence the spatial derivative is locally Lipschitz in space and
continuous jointly by uniform approximation by difference quotients. Equation \eqref{eq:traces-1}
now gives $B_*\in C^1$ in the interior.

Through any interior point with derivative $v_0$ there is a straight calibrated line of speed
$b_0=H'(v_0)$ up to the boundary in both directions. Indeed a minimizing segment in the local
formula has that speed by differentiating at the endpoint. Equality in the action bound holds
throughout the segment, forcing derivative $v_0$ by strict convexity. Reversal gives forward
extension, and iteration continues the line as long as it is interior.

If $b_0\ne0$ the line meets the boundary in finite forward or backward time. Fix its interior
endpoint and vary the time of the boundary endpoint. The potential increment in forward time is at
most the elapsed time times $L$ of the chord speed, by the chain rule and continuity to the
boundary. Equality holds at the calibrated endpoint. Differentiating there gives
\[
-c=L(b_0)-b_0L'(b_0)=-H(v_0).
\]
If $b_0=0$ the potential on the vertical line has slope $-H(v_0)$ for all time and differs from
$-c\tau$ by at most $K|y|$, with the same conclusion. Thus $H(v)=c$ throughout. Continuity,
connectedness and strict convexity give constancy.

\subsection{Passing back to the interface}\label{sec:traces-4}

The chosen subsequence therefore gives constant states $(u_-,w_-)$ and $(u_+,w_+)$ on the two
half-planes. We use only this pair of states to test the jump direction. Strong convergence on
compact sets off the line and boundedness give local $L^1$ convergence across it by discarding
arbitrarily thin strips. Passing the conservation laws and entropy inequality to the limit yields
\eqref{eq:one-3}, with entropy defect $-\gamma$. The first states were prescribed by the traces,
so one such subsequence suffices.

This proves Lemma~\ref{lem:normal} and completes Theorem~\ref{th:selection}.\hfill$\square$

\section{Convergence for the identity viscosity}\label{sec:limit}

We turn to the parabolic part of Theorem~\ref{th:example}. In this
section we prove $C_tL^1_x$ convergence of the full family. A bound on
the second component uniform in viscosity will be proved separately.
We solve
\begin{equation}\label{eq:limit-1}
u^\varepsilon_t+f(u^\varepsilon)_x=\varepsilon u^\varepsilon_{xx},
\qquad w^\varepsilon_t+g(u^\varepsilon,w^\varepsilon)_x=\varepsilon w^\varepsilon_{xx}
\end{equation}
from the same smooth compactly supported datum at $-h$.

\subsection{Contraction and reaching exceptional times}\label{sec:limit-1}

For the first equation we use the maximum principle and scalar
contraction, including the $BV$ estimate recalled in
Section~\ref{sec:system-4}. Convergence holds in $C_tL^1_x$.
For precision, the $L^1$ time modulus is uniform by translation
contraction applied to the initial derivative in time,
$\|\eps u_{0,xx}-f(u_0)_x\|_1\le C$. Local compactness then follows
from the variation bound, and the tail estimate below makes it
global. Passing to the limit in each smooth convex scalar entropy
inequality and using scalar uniqueness identifies the limit. On this bounded first-component range
$g_w$ is globally bounded, and $|g_u|\le C(1+|w|)$. For each fixed viscosity the first component
has bounded derivatives on the compact time slab. The scalar second equation thus has a global
smooth solution on that slab by scalar parabolic continuation. For example at extrema the growth
is at most $C\|u^\varepsilon_x\|_\infty(1+|w|)$. Integrability follows by comparison in $L^1$ to
zero with source $-\partial_x g(u^\varepsilon,0)$.

Fix $u^\varepsilon$ in the second equation. For any comparison $W$ put
\[
\mathcal R(W)=W_t+\partial_x g(u^\varepsilon,W)-\varepsilon W_{xx}.
\]
Scalar contraction gives
\begin{equation}\label{eq:limit-2}
\|w^\varepsilon(t)-W(t)\|_1
\le\|w^\varepsilon(t_0)-W(t_0)\|_1+
\int_{t_0}^t\|\mathcal R(W)(r)\|_1\,dr .
\end{equation}
Indeed the difference satisfies a linear equation in divergence
form whose drift is the bounded divided difference of $g(u^\eps,\cdot)$.
For a continuous, piecewise smooth comparison, a jump in its spatial
derivative contributes the measure $-\eps[W_x]\,dt$ on the joining curve.
We use its absolute mass in \eqref{eq:limit-2}. At discrete changes of
the comparison we add the $L^1$ size of the change. These conventions
follow by smoothing in space at fixed viscosity and by the triangle
inequality at a change time. Kato's inequality followed by spatial integration gives
\eqref{eq:limit-2}. In particular any fixed $\psi\in C^\infty_c(\mathbb R)$ gives
\begin{equation}\label{eq:limit-3}
\|w^\varepsilon(t)-w^\varepsilon(t_0)\|_1
\le 2\|w^\varepsilon(t_0)-\psi\|_1+C_\psi(t-t_0)
\end{equation}
uniformly for $\varepsilon\le1$, since $\operatorname{TV}(u^\varepsilon)\le\operatorname{TV}(u_0)$.

\begin{proposition}[Comparison away from formation and focusing]\label{prop:slab}
For every compact subslab $[a,b]$ strictly between the exceptional times $0,1$, or to either side,
we have
\begin{equation}\label{eq:limit-4}
\limsup_{\varepsilon\to0}\sup_{a\le t\le b}
\|w^\varepsilon(t)-w(t)\|_1
\le \limsup_{\varepsilon\to0}\|w^\varepsilon(a)-w(a)\|_1 .
\end{equation}
\end{proposition}

This includes the initial and final endpoints when applicable. It suffices by \eqref{eq:limit-2}
to approximate $w$ uniformly in time in $L^1$ by comparisons with residual tending to zero in
$L^1_{t,x}$ on each of finitely many fixed subintervals. Estimate \eqref{eq:limit-4} composes over
such intervals.

Together \eqref{eq:limit-3} and \eqref{eq:limit-4} give the $L^1$ convergence in
Theorem~\ref{th:example}. Having convergence up to each fixed time before an exceptional time,
take $\psi$ close in $L^1$ to the limiting profile at the exceptional time. Take $t_0$ just before
that time and apply \eqref{eq:limit-3} up to just after it. By continuity of $w$ the limsup of the
error on this short bridge becomes arbitrarily small. Equation \eqref{eq:limit-4} propagates the
bound with factor one, independently of the slab endpoints. This also proves convergence at the
exceptional times themselves.

\subsection{The viscous first component near a moving shock}\label{sec:limit-2}

Write $x=X(t)$ for the shock, $v,r$ for its left and right traces, and $s=X'$. On a fixed closed
positive-time slab avoiding $1$, put $d=v-r$, bounded below by a positive constant. There is a
smooth shift $\xi(t)$ with bounded derivatives on the slab such that, with
\[
P(t,y)=r+\frac{d}{1+\exp(dy/2)},\qquad
y=\frac{x-X(t)}{\varepsilon}-\xi(t),\qquad \lambda=\sqrt\varepsilon ,
\]
one has
\begin{equation}\label{eq:limit-5}
\begin{aligned}
\sup_{|x-X|\le 2\lambda}|u^\varepsilon-P(t,y)|&=O(\lambda),\\
\int_{|x-X|\le 2\lambda}
|u^\varepsilon_x-\varepsilon^{-1}P_y(t,y)|\,dx&=O(\lambda).
\end{aligned}
\end{equation}
Outside $|x-X|\le\lambda$ there is $C^1_x$ convergence to the corresponding smooth outer state on
bounded spatial intervals, uniformly on the time slab. Before time zero on closed slabs we simply
have smooth inviscid convergence, including at the initial time, by the scalar smooth flow
estimate. For instance subtract the two Burgers equations in a fixed Sobolev norm $H^m$, $m\ge3$.
Integrating the transport term by parts and using the product rule gives $Y'\le
C(Y+Y^2+\varepsilon)$ for the difference norm, since the forcing is $\varepsilon u_{xx}$ and the
diffusion is dissipative. Zero initial error gives convergence on every such slab.

Here are details of \eqref{eq:limit-5}. Use the Cole--Hopf integral for $u^\varepsilon-1$ with action
\[
A(t,x,\zeta)=\Phi(\zeta)+\frac{(x-\zeta)^2}{2(t+h)},
\qquad \Phi'=u_0-1 .
\]
The weight is $\exp(-A/(2\varepsilon))$ and
$u^\varepsilon=1-2\varepsilon\partial_x\log\int\exp(-A/(2\varepsilon))\,d\zeta$. The scalar
entropy solution described in Section~\ref{sec:system-3} has exactly two minimizing feet at $X(t)$
and one elsewhere on these slabs. Indeed a minimizing straight characteristic cannot pass through
an earlier shock or the focus in its interior. Two different minimizing prefixes there would allow
a corner, strictly improved by straightening. At regular points the derivative of the minimum
action gives a unique foot. At the shock the two limiting feet are minimizing by continuity, and
any minimizing segment must approach on one smooth side, where its speed is prescribed. The
explicit label maps \eqref{eq:system-5}--\eqref{eq:system-6} have positive spatial Jacobian
relative to the initial foot on both sides through arrival, except at the two excluded times. In
particular the flat label at $\tau=1$ has nonzero spatial derivative in its amplitude for $t<1$.
For the expanding exterior ramp the Jacobian is positive as well. This proves nondegeneracy, since
\[
(t+h)A_{\zeta\zeta}=1+(t+h)u_0'(\zeta).
\]

Near the shock continue both stationary minima and denote the corresponding actions and positive
prefactors by $A_\pm$ and $c_\pm=(A_{\zeta\zeta})^{-1/2}$, with minus on the left. On a uniform
small neighborhood the integral is the sum of
\[
\sqrt{4\pi\varepsilon}\ e^{-A_\pm/(2\varepsilon)}
(c_\pm+O(\varepsilon))
\]
up to exponentially smaller terms. Each prefactor error holds with two spatial derivatives, by
using the smooth local quadratic coordinate about its minimum and Taylor expanding the cutoff
Jacobian under the Gaussian. Compactness supplies uniform neighborhoods and a positive gap to the
rest, with quadratic tails. This also gives the single-minimum expansion away from the shock.

Consequently $u^\varepsilon$ is the weighted average of $1+\partial_x A_\pm$ with these weights,
plus $O(\varepsilon)$ with spatial derivative $O(1)$. At the shock the two values are $v,r$, and
$A_- - A_+=d(x-X)+O((x-X)^2)$. Take
\[
\xi(t)=\frac{2}{d}\log\frac{c_-(t,X(t))}{c_+(t,X(t))}.
\]
In the left weight fraction, replacing the logarithm of the right-to-left weight ratio by $dy/2$
changes the fraction by at most $C\varepsilon(1+|y|^2)e^{-c|y|}$. Its spatial derivative is
bounded by $C(1+|y|^3)e^{-c|y|}$. Indeed the exponent error is
$O(\varepsilon+|x-X|+|x-X|^2/\varepsilon)$, its derivative $O(1+|x-X|/\varepsilon)$, and the
logistic derivative decays exponentially throughout the interpolation of exponents. Replacing the
outer values by their traces costs $O(|x-X|)$ with bounded derivative after weighting. This proves
\eqref{eq:limit-5} and the outer estimate.

On the far left and right we also use that the spatial integral of $|u^\varepsilon_x|$ outside a
sufficiently large fixed interval tends uniformly to zero. Apply Kato's inequality to the
differentiated scalar equation. The absolute derivative is a subsolution of drift diffusion with
bounded drift $u^\varepsilon-1$ and compactly supported initial mass. Testing against $\exp(\pm
x/\varepsilon)$ gives the assertion by taking the interval larger than the initial support by more
than $(1+\sup |u^\varepsilon-1|)(5/4+h)$. The analogous bound holds for $|u^\varepsilon|$ by using
the divided difference of $f$. In particular on the right outside the layer $u^\varepsilon\le .03$
for small viscosity.

\subsection{Exact profiles of the second component}\label{sec:limit-3}

For each regular wall time use the traces $v,r,\ell,b$ of Section~\ref{sec:system}. Write
$c=g(v,\ell)-s\ell$. We need a profile $Y$ with
\begin{equation}\label{eq:limit-6}
Y_y=g(P,Y)-sY-c,\qquad
Y(-\infty)=\ell,\qquad Y(+\infty)=\delta r+b .
\end{equation}
The equation for $P$ is $P_y=f(P)-sP-f(r)+sr$. On $P\le .03$ put $Y=\delta P+b$. This is exact
because $q(P)=\delta P$, $k(P)=\delta f(P)$, $a(P)=0$ and $c=\delta(f(r)-sr)+p(b)-sb$. Integrate
\eqref{eq:limit-6} backwards through $.03\le P\le1.9$. The length in $y$ is bounded by an absolute
constant as $\delta$ tends to zero, since $v$ stays near two and $r$ near zero. On this segment
$|Y_y|\le C(|Y|+\delta)$ and thus $Y=O(\delta)$, with constants independent of the parameters.
Choose $\delta$ sufficiently small once and for all. For $P\ge1.9$ the scalar right side is
independent of $P$, vanishes at $\ell$, and has derivative $2+p'(Y-\delta)-s>1$. Hence there is
exponential convergence to $\ell$ in backward time. All statements hold also at the critical
traces. On a fixed regular slab the profiles depend smoothly on time, with bounded time
derivatives and uniform exponential tails, by the explicit end formulas and smooth dependence on a
bounded interval. This gives individual viscous shock profiles. The other shocks, in the outgoing
scalar region, have the ordinary Burgers profiles with the first component fixed.

\subsection{Comparison on a regular slab}\label{sec:limit-4}

Before formation use the smooth solution $w$ itself. The residual tends to zero by the smooth
convergence and tail estimates in Section~\ref{sec:limit-2}. In particular on the far exterior
where $w=0$ it is bounded by $C|u^\varepsilon_x|$. Consider a fixed positive-time slab avoiding
one. In a uniform neighborhood of the shock both outer solutions on their respective sides are
smooth up to the wall. On the left this follows from the incoming label maps, and on the right
from the minimizers of \eqref{eq:system-8}. The smoothness on the left extends to the far ramp.
The only other possible nonsmoothness is in the outgoing scalar solution $z$.

\emph{The wall layer.} Use $Y(t,y)$ from \eqref{eq:limit-6} within $|x-X|\le\lambda$, cutting its
exponentially small deviations from the limiting traces to zero between $\lambda$ and $2\lambda$.
On each side add the difference of the outer $w(t,x)$ from its own wall trace, smoothly switched
off for $|x-X|\le\varepsilon$ and fully added for $|x-X|\ge2\varepsilon$. Here the cutoff for the
outer correction is centered at the physical wall, even though the exact profile uses the shift
$\xi$. Away from this strip keep the left outer state and, provisionally, the smooth right outer
state within its collar. The comparison converges uniformly in time in $L^1$ on this region.

The profile equation cancels the leading terms of order $1/\varepsilon$ for coefficient $P$ and
speed $s$. The remaining time terms at fixed profile scale, including $-\xi'Y_y$, are bounded. For
the outer corrections the sizes are $O(|x-X|)$, first derivatives $O(1)$ and second spatial
derivatives $O(1/\varepsilon)$. Their products with $\varepsilon^{-1}(|P_y|+|Y_y|)$ are bounded by
exponential decay. Replacing $P$ by $u^\varepsilon$ in the differentiated flux costs at most
\[
C\int_{\rm strip} |u^\varepsilon_x-P_y/\varepsilon|\,dx+
C\|u^\varepsilon-P\|_\infty
\int_{\rm strip} (|P_y|/\varepsilon+|W_x|)\,dx
=O(\lambda)
\]
by \eqref{eq:limit-5}, where $W$ is the comparison. The total $L^1_x$ residual in this strip is
therefore $O(\lambda)$. On the smooth pieces outside the strip it tends to zero by
Section~\ref{sec:limit-2}, including the integral over the far left where the comparison is zero.

\emph{The outgoing scalar region.} Choose $\eta>0$ so that $0<x-X(t)<4\eta$ lies in the smooth
right collar. Subdivide time into finitely many intervals $[a,b]$ short enough that backward cones
of the bounded scalar and wall speeds from $x-X(t)\ge\eta$ stay to the right of the wall through
time $a$. At $a$ extend $z(a,\cdot)$ to the left of the wall by zero and take the ordinary
full-line viscous Burgers solution $z^\varepsilon$ of that datum. The data are of bounded
variation on each such slab. The scalar solution stays in the quadratic range, has uniformly
bounded spatial variation and converges in $C_t L^1_x$ to the scalar entropy solution. This limit
equals $z$ on $x-X(t)\ge\eta$ by finite propagation. The convergence is uniform on $2\eta\le
x-X(t)\le3\eta$ for $t\ge a+\nu$ for each $\nu>0$. Indeed the one-sided derivative bound $1/\nu$,
$L^1$ convergence and continuity of $z$ in a larger collar exclude deviations of either sign
there.

On $x-X(t)\ge 3\eta$ use $W=\delta u^\varepsilon+z^\varepsilon$. Here the residual vanishes
identically, since $g(u,w)=\delta f(u)+p(w-\delta u)$ throughout this right region. On $2\eta\le
x-X(t)\le3\eta$ join to the smooth outer $w$ by a smooth moving cutoff. The residual tends to zero
in spacetime $L^1$. To see this, the derivative of the interpolated nonlinear flux differs from
the interpolated derivatives by terms bounded by
\[
C|W_1-W_2|(1+|u^\varepsilon_x|+|\partial_x W_1|+|\partial_x W_2|)
\]
for the two comparisons being joined. On $[a+\nu,b]$ use uniform convergence of their difference
and bounded slice variations. The first $\nu$ units of time cost $O(\nu)$ by boundedness and the
same variations. Diffusive cutoff terms have the additional factor $\varepsilon$. Apply
\eqref{eq:limit-2} first from $a+\nu$ and then take $\nu$ to zero at fixed viscosity using the
strong initial traces.

This completes \eqref{eq:limit-4}, hence the proof of uniform-in-time strong $L^1$ convergence on
the full interval. The comparisons use scalar viscous evolutions and local profile insertions,
while \eqref{eq:limit-2} controls the solution of the exact system \eqref{eq:limit-1} with the
original initial data.

\section{Incoming waves at the accelerating shock}\label{sec:inputs}

The estimates in Section~\ref{sec:limit} allow constants that diverge
as the time interval approaches one. We now use a different description
of the first viscous field. The two incoming scalar solutions can be
continued across the inviscid shock as auxiliary solutions. The
potential of the first of them locates the viscous transition, and
the second can be sampled at this moving location. The resulting
relative flux $Q_L$ controls the comparison for $w^\varepsilon$.
The following notation will recur.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Inviscid quantities & Viscous quantities \\
\midrule
$X$ and $s=X'$ & center $Y$ and frozen speed $S$ \\
left states $v,\ell$ & extended fields $V,J$ and averages $\bar V,j$ \\
$Q=G(\ell)-s\ell$ & $Q_L=G(j)-Sj$ \\
$t=1$ & $\theta=(t-1)/\varepsilon$, $L=\log(1/\varepsilon)$ \\
\bottomrule
\end{tabular}
\end{center}

We treat both the basic datum and the variant of Section~\ref{sec:system-6}. All constants may
depend on the fixed datum. Write $L=\log(1/\varepsilon)$, $t_b=1/4$, $I=[t_b,5/4]$. We take
$\varepsilon$ sufficiently small.

\subsection{Two scalar signals and the actual wall}\label{sec:inputs-1}

Extend the two incoming initial profiles \eqref{eq:system-5} separately to all of $\mathbb R$, by
their constant values on each side, omitting the far cutoff. On the right these values are
$2-2\delta,\delta$. Call their viscous scalar evolutions $V,J$, with respective fluxes $f$ and
\[
G(j)=H+2(j-\delta)+(j-\delta)^2/2.
\]
They stay nonincreasing in space and within their initial ranges. Their velocities
$V-1,2+J-\delta$ each solve viscous Burgers. In the arrival parametrization by $r=s(\tau)$ write
\[
m_1(r)=1+2r,\qquad m_2(r)=2+\mathcal L(r)-\delta,\qquad
\zeta_i(r)=X(\tau)-m_i(r)(\tau+h).
\]
Use the constant-arrival segment $\tau=1$ for $0\le r\le c$ in the variant, with $c=\delta/4$. In
the basic example put $c=0$. On each side of the focus $m_i'$ is bounded above and below by
positive constants, by equation \eqref{eq:system-4}. In particular $\mathcal L(r)$ is bi-Lipschitz
in $r$ even through the focus. The incoming feet decrease with the parameter.

Let $\Phi$ be the viscous potential with $\Phi_x=V$, $\Phi_t=-f(V)+\varepsilon V_x$. Normalize its
initial value to agree on the incoming side with the primitive of $u_0$ that is zero on the
constant right plateau. Thus
\begin{equation}\label{eq:inputs-1}
e^{-\Phi(t,x)/(2\varepsilon)}
=\frac{1}{\sqrt{4\pi\varepsilon(t+h)}}\int
\exp\left[-\frac{\Phi(-h,\zeta)+(x-\zeta+t+h)^2/(2(t+h))}{2\varepsilon}\right]d\zeta.
\end{equation}
The minimum action at $X(t)$ is zero for $t\in I$. Indeed its minimizing feet are the left
arrivals. For either velocity, a foot with label $\tau$ reaches at time $t$ the position
\begin{equation}\label{eq:inputs-2}
x_i=X(\tau)+m_i(r)(t-\tau),\qquad
x_i-X(t)=(t-\tau)(m_i(r)-s_{\rm av}),
\end{equation}
where $s_{\rm av}$ is the average wall speed between $t$ and $\tau$. For $t=\tau$ take $x_i=X(t)$
directly. On the constant initial pieces one uses $\tau$ itself as label. Expressions in $r$ alone
for the foot are used only near the focus where the parametrization is single-valued. The last
factor is bounded above and below by positive constants. The same formula extends onto the
constant tails by continuing the wall at the constant speeds. As the action derivative in the foot
is $(x_i-x)/(t+h)$, this proves the assertion about minimizers. For the first component, the left
and right actions agree at the shock by the scalar entropy solution and the right action is zero,
since its foot lies on the constant plateau. This also follows by differentiating the minimum
along the shock and using $s=f(v)/v$.

In a fixed neighborhood $|x-X(t)|\le .04$ on $I$ one has, with exponentially small errors also
after one spatial derivative,
\begin{equation}\label{eq:inputs-3}
u^\varepsilon=\frac{V}{1+e^{\Phi/(2\varepsilon)}}+O(e^{-c_0/\varepsilon}).
\end{equation}
Indeed the two heat integrals in the original first-component potential are, to this accuracy,
\eqref{eq:inputs-1} and the constant right integral one. For clarity, the feet of the two
extensions lie strictly beyond the modified initial portion from \eqref{eq:system-6}. On $I$,
$|X|\le 2\delta$ and $t+h\ge9/32$. In the left extension the candidate feet are within
$O(\delta)(t+h)$ of $x-(t+h)$ and the right foot is $x+t+h$. The modified central portion lies
within $|x_{\rm initial}|\le .07$. Its endpoints and interior are separated in action from the
minimum. One way to see uniform separation is to set $\delta,\gamma$ to zero in the first
component. The initial velocity is then $+1$ and $-1$ on the plateaus, joined by the linear
compression on $[-h,h]$. On that compression the action is concave and its minimum is at an
endpoint. On either adjoining plateau it is a quadratic with the indicated distant foot. These
strict bounds persist by uniform convergence of the initial primitives on bounded sets. Far-left
changes beyond $-29$ are harmless by the quadratic cost and the uniform initial slope bound.
Gaussian tail estimates absorb the polynomial derivative factors. This argument also gives
$u^\varepsilon\in[1.9,2.1]$ to the left of this neighborhood down to $x=-5$, and $u^\varepsilon\le
.03$ everywhere to its right. For the exterior regions use the same separated minimum on the
corresponding plateau, or the derivative of the heat integral as an average of initial states.

Take a fixed smooth even probability density supported in $[-1,1]$. Write a bar for averaging at
scale $\varepsilon$ about $Y=Y(t)$ chosen by $\bar\Phi=0$. Define
\[
S=\bar V/2-1,\quad j=\bar J,\quad Q_L=G(j)-S j.
\]
The location is unique since $V$ is near two. The minimum action and its viscous counterpart
differ by $O(\varepsilon L)$ near $X$ by the elementary Laplace bounds (integrate on a foot
interval of length $\varepsilon$ for the lower bound). Thus $|Y-X|\le C\varepsilon L$.
Differentiating the average gives
\[
Y'=\frac{\overline{f(V)}-\varepsilon\overline{V_x}}{\bar V}.
\]
In particular $|Y'|\le C\delta$, since $V$ varies by $O(\delta)$ and the negative derivative has
this total mass. We have
\begin{equation}\label{eq:inputs-4}
\int_I (|Y'-S|+\varepsilon |S'|+\varepsilon |j'|)\,dt\le C\varepsilon .
\end{equation}
In fact for $D=-V_x$ or $-J_x$ and any fixed $\alpha>0$,
\begin{equation}\label{eq:inputs-5}
\int_I\int e^{-\alpha |x-Y|/\varepsilon}D(t,x)\,dx\,dt\le C_\alpha\varepsilon .
\end{equation}
Both $D$ solve drift diffusion in divergence form with drift exceeding $Y'$ by at least $1/2$.
Test with a bounded increasing function of $(x-Y)/\varepsilon$ whose derivative is
$\exp(-\beta\sqrt{1+y^2})$ with $0<\beta<\min(\alpha,1/4)$. The diffusion term costs at most
$\beta$ times the transport weight, so bounded mass proves \eqref{eq:inputs-5}. Equation
\eqref{eq:inputs-4} follows by bounding oscillations on the averaging interval by its derivative
mass and integrating the viscous terms by parts against the averaging kernel.

For fixed $K$, put $y=(x-Y)/\varepsilon$ and $P=\bar V/(1+\exp(\bar V y/2))$. By
\eqref{eq:inputs-3} and \eqref{eq:inputs-5},
\begin{equation}\label{eq:inputs-6}
\int_I\left(\sup_{|y|\le K}|u^\varepsilon-P|
+\int_{|y|\le K}|\partial_y(u^\varepsilon-P)|\,dy\right)dt=O_K(\varepsilon).
\end{equation}
Indeed $\Phi/\varepsilon-\bar V y$ is controlled by the oscillation of $V$ on the enlarged strip
times $C_K$, since the averages of the two expressions are zero. Outside the strip on
$[-5,\infty)$ the first component lies on the respective plateaus of the coefficients for all
large fixed $K$, using $\Phi_x=V$ and \eqref{eq:inputs-3}.

\subsection{Flux estimate}\label{sec:inputs-2}

For both data write $\ell_0=\mathcal L(0)$ and $\rho=1-\ell_0/2\in(0,1)$. In scaled time
$\theta=(t-1)/\varepsilon$ define for the basic example
\[
b_L(\theta)=\frac{-2\rho\theta}{L^2+\theta^2}\,\mathbf1_{\{|\theta|\le L^2\}}.
\]
In the strict-jump variant set $b_L=0$.

\begin{lemma}[One-sided flux estimate]\label{lem:flux}
The two velocities in the averages below are $M_1=\bar V-1$ and $M_2=2+j-\delta$. With these
choices we have
\begin{equation}\label{eq:inputs-7}
\int_I [b_L((t-1)/\varepsilon)-Q_L(t)]_+\,dt=O(\varepsilon),
\qquad
|S(t)|\le C/L\quad (|t-1|\le\varepsilon L^2,\ c=0).
\end{equation}
\end{lemma}

The integral assertion is one-sided. Discarding the sign of the first viscous correction would
lose a logarithm.

\subsubsection{Scalar thermal averages}\label{sec:inputs-2-1}

For either component take the normalized Cole--Hopf weight in its initial foot $\zeta$, using the
corresponding initial velocity potential and cost $(x-\zeta)^2/(2(t+h))$. The viscous velocity is
the average of the initial velocity $m_i$. This follows by integration by parts. In what follows
all estimates hold for every $|x-Y|\le\varepsilon$, so we can average the resulting velocities.
The derivative of the action in $\zeta$ is $(x_i-x)/(t+h)$.

First consider $D=|t-1|\ge A\varepsilon L^2$, for a sufficiently large fixed $A$. Put
$l=1+\log(1/D)$ near the critical time. Away from that time the ordinary nondegenerate Laplace
estimate gives convergence and the limiting $Q_*$ is strictly positive. Near the critical time the
limiting $Q_*$ is at least $c_1/l^2$ on both sides in both examples. Each velocity differs from
$m_i(s(t))$ by as little as desired times $1/l^2$ by increasing $A$. To verify this, outside a
foot interval of radius $\eta/l^2$ about the arriving foot, \eqref{eq:inputs-2} has magnitude at
least $c_\eta D$. Indeed on $|\tau-t|<D/2$ the inverse-label derivative $|d\zeta_i/d\tau|$ is at
most $C/(Dl^2)$ by the exponential arrival law, and farther away the claim is immediate. The shift
$O(\varepsilon L)$ is negligible. The weights on either exterior half-line thus decrease away from
the interval at logarithmic rate at least $c_\eta D/\varepsilon$. The conditional expected excess
distance on either half-line is at most $C_\eta\varepsilon/D$ by translation of the tail integral.
The initial velocities are Lipschitz in the foot. First taking $\eta$ small and then $A$ large
gives the stated estimate and $Q_L\ge0$ there.

\subsubsection{The central interval}\label{sec:inputs-2-2}

For $|t-1|\le K_0\varepsilon L$ with $K_0$ fixed we have, up to exponentially small tails in a
power of $1/\varepsilon$,
\begin{equation}\label{eq:inputs-8}
-C/L\le r\le c+C/L .
\end{equation}
Indeed labels outside that range have $|\tau-1|\ge\varepsilon^{1/2}$ for $C$ large. Apply the same
exterior slope bound starting at half the stated extension, using $|d\zeta_i/dr|$ bounded below.
The constant plateaus outside the parameter range have still larger action gaps. In the basic case
this gives $|S|+|j-\ell_0|\le C/L$ and \eqref{eq:inputs-7} on this interval.

For the variant the two incoming plateaus of labels arrive in a definite order at the viscous
wall. On this central interval,
\begin{equation}\label{eq:inputs-9}
.4\varepsilon L<Y-X<.6\varepsilon L
\end{equation}
for small enough viscosity. At $X$ the integral \eqref{eq:inputs-1} is at most
$C\varepsilon^{-1/2}$ since the minimum is zero. For the lower bound, an interval of length
$C^{-1}L^{-3}$ near a minimizing left foot has action $O(\varepsilon)$. To check this, if
$0<|t-1|\le K_0\varepsilon L$, move from the minimizing label towards the segment $[0,c]$ and, if
necessary, into the segment. Throughout this part $|\tau-t|\le K_0\varepsilon L$ and
\eqref{eq:inputs-2} bounds the action derivative. At $t=1$ use the segment directly. Hence
$\Phi(t,X)=-\varepsilon L+O(\varepsilon\log L)$, which proves \eqref{eq:inputs-9} since averaging
changes $\Phi$ by $O(\varepsilon)$ and $V$ is close to two.

If $t-1\le .35\varepsilon L$, on the entire extra segment the first velocity has
$x_1-x\le-c_2\varepsilon L$ by \eqref{eq:inputs-9}, since $m_1\le1+2c$. In particular the weight
decreases in the direction of increasing $r$ there, at logarithmic rate at least $c_3 L$ in foot
distance. The exponential tail bound gives expected positive excess above $r=0$ of order $O(1/L)$
on this segment. Beyond the high end the same sign persists for $\tau>1$ close to one by
\eqref{eq:inputs-2}, $m_1\le1+2\delta$ and $X(t)-X(1)\ge0$ for $t\ge1$. For $t<1$ all these labels
are in the future. Thus $S\le O(1/L)$ while $j\ge\mathcal L(0)-O(1/L)$. If $t-1\ge .35\varepsilon
L$, on the extra segment the second velocity has $x_2-x\ge c_2\varepsilon L$, since $m_2\ge 2$ and
$s\le\delta$. The same sign persists on its earlier side by \eqref{eq:inputs-2}. Hence
$j\ge\mathcal L(c)-O(1/L)$, while $S\le c+O(1/L)$. In both cases $Q_L\ge -C/L$ by monotonicity in
$j$ and \eqref{eq:system-4}. This proves the central estimate also for the variant.

\subsubsection{Intermediate time scales}\label{sec:inputs-2-3}

Let $K_0 L\le R=D/\varepsilon\le A L^2$ with $K_0$ sufficiently large. Set
$\iota=\operatorname{sign}(1-t)$, $m_i^*=m_i(0)$ before the focus and $m_i^*=m_i(c)$ after it.
Write $s^*=0$ or $c$ on those respective sides. We claim that the two averaged velocities $M_i$
obey
\begin{equation}\label{eq:inputs-10}
M_i=m_i(s(t))+\frac{\iota\,2}{(m_i^*-s^*)R}
+O\left(\frac L{R^2}+\frac{1+\log_+(L^2/R)}{L^2}\right).
\end{equation}
Both error terms integrate to $O(1)$ with respect to $R$ on these intermediate scales. Constants
in the estimates can depend on $A$. The leading correction comes from an approximately exponential
distribution in the foot toward the focus. The distribution on the other side has much smaller
effective width when $R/L^2$ is small.

Here are the details. Write $H_0=t+h$, $\zeta_*=\zeta_i(s(t))$, and use the signed coordinate
$p=\iota(\zeta_*-\zeta)/H_0$. Thus $p>0$ is toward the focus. Normalize the weight at $p=0$ to one
and denote it by $W(p)$. Then
\begin{equation}\label{eq:inputs-11}
(\log W)'(p)=\iota(x_i-x)/(2\varepsilon),\qquad
m_i(r)-m_i(s(t))=\iota p+(x_i-X(t))/H_0 .
\end{equation}
On $0\le p\le c_4/L$, for a sufficiently small fixed $c_4>0$, the parameter stays between $s(t)$
and the nearer end of the focus. Indeed $|s(t)-s^*|\asymp1/L$, and $|d\zeta_i/dr|$ is bounded
below. The exponential formula for arrival implies
\[
|\tau-1|/D\le C e^{-c_5L^2p}.
\]
To see this, the logarithmic derivative of $|\tau-1|$ has magnitude at least $c_6L^2$ in the
direction of approach. The foot distance is bounded by a constant times the parameter distance
because $|d\tau/dr|=O(DL^2)$ on this side up to the focus. By \eqref{eq:inputs-2},
\eqref{eq:inputs-11} and the shift bound, with $\lambda_i=(m_i^*-s^*)/2$,
\begin{equation}\label{eq:inputs-12}
|(\log W)' +\lambda_i R|
\le C(L+R/L+R e^{-c_5 L^2p}).
\end{equation}
In particular $W\asymp1$ on $[0,1/R]$ up to constants depending on $A$ (enlarge $K_0$ so
$1/R<c_4/L$). It is bounded above by $C e^{-c_7Rp}$ on the entire positive half-line. On the short
interval integrate \eqref{eq:inputs-12}, using $R/L^2\le A$. Beyond it, \eqref{eq:inputs-2} gives
the required negative logarithmic derivative since $|\tau-t|\ge D/2$, including across the extra
segment. On the constant tails the initial-foot action is quadratic and the same outward bound
continues.

On $p<0$ the mass and first absolute moment are bounded by $Cw$ and $Cw^2$, respectively, where
\[
w=(1+\log_+(L^2/R))/L^2.
\]
Indeed until $|p|=c_8/L$ on that side, $|\tau-1|/D\ge \exp(c_9 L^2|p|)$, as the parameter distance
from the nearer end is still comparable to $1/L$ and the foot derivative is bounded above. By
\eqref{eq:inputs-11} the weight can grow outward at rate at most $CL$ in its logarithm before the
shift is overcome. At $|p|\ge C_1w$ the outward logarithmic derivative is at most $-L^2$, taking
$C_1$ large, by \eqref{eq:inputs-2}. This persists all the way to the constant tail since
$|\tau-t|$ only increases. These bounds give the two integrals.

Let $I_j=\int_0^\infty p^j W(p)\,dp$ for $j=0,1$. They have sizes $I_0\asymp R^{-1}$ and
$I_1=O(R^{-2})$. Integrate $(pW)'$ up to $c_4/L$ using \eqref{eq:inputs-12}. The omitted mass,
moment and boundary term contribute at most $C(1+R/L)e^{-c_{10} R/L}/R$ to $|I_0-\lambda_i R
I_1|$. The $L+R/L$ terms in \eqref{eq:inputs-12} multiply $I_1$, while the last term is bounded
after integration by $CR\int_0^\infty p e^{-c_5L^2p}\,dp$. Thus the other contributions are
bounded by
\[
C(L+R/L)R^{-2}+CR/L^4 .
\]
Dividing the estimate for $|I_0-\lambda_i R I_1|$ by
$\lambda_i R I_0\asymp 1$ gives
\[
 \left|\frac{I_1}{I_0}-\frac{1}{\lambda_i R}\right|
 \le C_A\left(\frac{L}{R^2}+\frac{1}{L^2}\right).
\]
Indeed $R/L^4\le A/L^2$, $1/(LR)\le L/R^2+1/L^2$, and the exponential tail term is $O(L/R^2)$. The
right side has bounded integral on $[K_0L,AL^2]$, uniformly in $L$. Including the negative
half-line changes this by $O(w+Rw^2)=O(w)$ since $Rw$ is bounded. For the velocity average in
\eqref{eq:inputs-11} use that on the short positive interval $|x_i-X|\le CD$, and on its
complement the initial velocity is Lipschitz in the foot, so the remaining errors are
$O(e^{-c_{10}R/L}/R+w)$ with a possible reduction of $c_{10}$. This proves \eqref{eq:inputs-10}.

For the basic focus $m_1^*=1$, $m_2^*=2+\ell_0-\delta$. Expanding $G(j)-Sj$ by
\eqref{eq:inputs-10}, the linear correction is
\[
\frac{\iota}{R}\left(\frac{2G'(\ell_0)}{2+\ell_0-\delta}-\ell_0\right)
=\frac{2\iota\rho}{R}.
\]
Replacing the trace coefficients by their limits costs $O(1/(LR))$. Thus $Q_L=Q_*+2\iota\rho/R$ up
to errors integrable with bounded integral in $R$. Since $Q_*\ge0$, this proves
\eqref{eq:inputs-7} by replacing $2\iota\rho/R$ by $b_L$. The change is $O(L^2/R^3)$ up to $R=L^2$
and $O(1/R)$ from there to $AL^2$, hence has bounded integral on the intermediate scales. It also
gives the stated speed bound. In the variant, the positive post-focus flux stays bounded below
away from zero and the pre-focus correction has positive sign. This completes \eqref{eq:inputs-7}
for both initial data.

\section{A heat equation for the outgoing flux}\label{sec:heat}

Use the notation $L=\log(1/\varepsilon)$, $\theta=(t-1)/\varepsilon$, $\rho=1-\ell_0/2\in(0,1)$
from the incoming estimates (Section~\ref{sec:inputs}). The range proof (Section~\ref{sec:range})
uses this correction only in the basic example. The variation proof (Section~\ref{sec:matching-3})
uses its part through time one for both examples.

We need a bounded lower comparison on the outgoing side for $|\theta|\le L^2$. The coordinate
$y\ge0$ measures distance from the edge of the viscous layer in units of $\varepsilon$. Take a
smooth cutoff $\chi$ equal to one on $[-1/2,1/2]$ and zero off $(-1,1)$, with values in $[0,1]$.
Set
\[
h(\theta)=1+\chi(\theta/L^2)
\left[\left(\frac{L^4+L^2}{L^2+\theta^2}\right)^{\rho/2}-1\right].
\]
Write $H=L+|\theta|$. For $H\lesssim L^2$ one has $h\asymp (L^2/H)^\rho$ and $|\partial_\theta^j
h|\le C_j h/H^j$. Globally $h\ge1$. The function $q_b=2h'/h$ agrees with $b_L$ from
\eqref{eq:inputs-7} on the inner half and differs by $O(1/L^2)$ on the outer half. In particular
their difference costs $O(1)$ in scaled time.

\begin{lemma}[Heat correction]\label{lem:heat}
Let $Z$ solve the half-line heat equation with boundary $h$ and past value one. Put
$z=-2\partial_y\log Z$. Then
\[
z_\theta+(z^2/2)_y=z_{yy},\qquad
z(\theta,0)^2/2-z_y(\theta,0)=q_b(\theta).
\]
The bounds on $|\theta|\le L^2$ are
\begin{equation}\label{eq:heat-1}
\begin{aligned}
 |z(\theta,0)|&\le C H^{-1/2},&
 |\partial_\theta z(\theta,0)|&\le C H^{-3/2},\\
 \|z\|_\infty+\int_0^\infty |z_y|\,dy&\le C H^{-1/2},&
 \int_0^\infty |z|\,dy&\le C(1+\max(0,\log(L^2/H))).
\end{aligned}
\end{equation}
\end{lemma}

In particular the last integral is bounded at both ends of the time interval. A constant in these
estimates may depend on $\rho$.

Use the formula
\[
Z(\theta,y)=\int_0^\infty K_y(v) h(\theta-v)\,dv,\qquad
K_y(v)=\frac{y}{2\sqrt\pi\,v^{3/2}}\exp(-y^2/(4v)).
\]
For every $D>0$ one has
\[
\int_0^{2D} h(\theta-v)\,dv\le C D\big(1+(L^2/D)^\rho\big)
\]
by integration of $|s|^{-\rho}$ over an interval of length $2D$. This is where the strict
inequality $\rho<1$ is useful.

For $0<y\le\sqrt H$, integrating delays up to $H$ gives $Z\ge c h(\theta)$. The Poisson kernel has
integral one. For its first two spatial derivatives subtract the constant $h(\theta)$ in the
integral. On $v\le H/2$ the difference costs $C h(\theta)v/H$. For the first derivative use
$|\partial_y K_y|\le C v^{-3/2}e^{-y^2/(8v)}$ and for the second use $|\partial_y^2 K_y|\le C y
v^{-5/2}e^{-y^2/(8v)}$. On the rest sum over dyadic delays using the integral bound above. This
gives $|\partial_y^j Z|\le C h(\theta)H^{-j/2}$ for $j=1,2$. For the time derivative of the
boundary normal derivative use the same first-derivative argument with $h'$ on $v\le H/2$. On
$v\ge H/2$ integrate the $h'(\theta-v)$ term by parts in $v$, gaining one more inverse delay,
including a boundary term bounded by $C h(\theta)H^{-3/2}$. Thus $|Z_{\theta y}(\theta,0)|\le C
h(\theta)H^{-3/2}$, using the smooth boundary traces.

For $\sqrt H\le y\le 2L$, delays comparable to $y^2$ give $Z\ge c(1+(L^2/y^2)^\rho)$. The same
integral bound on delays $\ge y^2/2$ and Gaussian suppression on smaller dyadic delays give
\[
|\partial_y^j Z|\le C y^{-j}(1+(L^2/y^2)^\rho),\qquad j=1,2.
\]
Indeed on $v\sim D$ the derivative kernel costs at most $C D^{-1-j/2} e^{-c y^2/D}$ for $D\le
y^2$, and at most $C D^{-1-j/2}$ above $y^2$ for $j=1,2$. For $y\ge 2L$ use $h-1$, supported in
delays at most $2L^2$, of integral $O(L^2)$. The derivatives of orders $j=0,1,2$ of $Z-1$ are
bounded by $C L^{-j}\exp(-c y^2/L^2)$ there. Passing to the logarithmic derivatives and
integrating proves \eqref{eq:heat-1}.

Consequently, if the strip edge has speed $S_*(t)=O(1/L)$, its motion costs only
\[
\int_{-L^2}^{L^2}|S_*|\left(|z(\theta,0)|+\int_0^\infty |z_y|\,dy\right)d\theta=O(1).
\]
The same conclusion holds if the bound on $S_*$ has an added error of bounded $L^1(d\theta)$ norm.
The trace $z(\theta,0)$ and $q_b$ have uniformly bounded total time variation. These are the
estimates used to join the heat solution to the central layer in the argument in
Section~\ref{sec:range}.

\section{A common compact range}\label{sec:range}

\begin{proposition}[Uniform bound]\label{prop:range}
For both initial data in Section~\ref{sec:system}, with the small constants chosen below, the
exact unforced solutions satisfy
\[
\sup_{0<\varepsilon\le1}\sup_{-h\le t\le5/4}
\|(u^\varepsilon,w^\varepsilon)(t)\|_{L^\infty(\mathbb R)}<\infty .
\]
\end{proposition}

Thus a single compact state box contains the inviscid and viscous ranges. In particular the
entropy Hessian, speed gap and genuine nonlinearity bounds hold uniformly there. The strong
convergence of Section~\ref{sec:limit} holds also in $C_t L^p_x$ for each finite $p\ge1$ by
interpolation.

We use the notation of those proofs. Write $u=u^\varepsilon$ when it occurs in the scalar
comparison operator
\[
\mathcal R(W)=W_t+g(u,W)_x-\varepsilon W_{xx}.
\]
The argument only needs small $\varepsilon$, since for viscosity bounded away from zero the
elementary parabolic estimates are uniform. All constants can depend on the chosen datum. The
comparisons are local in space. On the left we use the two scalar incoming solutions. The central
profile interpolates between two fluxes. On the right the lower comparison transports the surplus
from just before the critical time into the period of deficit immediately afterwards. Only the
basic datum needs this last correction.

Choose the fixed layer width $K$ of Section~\ref{sec:range-3} large enough for all small $\delta$,
then fix $\delta$. The tolerance in Section~\ref{sec:range-4} can now be fixed, since the margin
there uses only $\delta$. Take the tail parameter $\gamma$ sufficiently small for this tolerance
and the initial joins in the main construction. The barrier coefficient $d_0$ in
Section~\ref{sec:range-2} can be arbitrarily small. Take $M$ large after these choices and finally
let viscosity tend to zero. The extra compression of the strict-jump variant does not affect those
tolerances.

\subsection{Target accuracy}\label{sec:range-1}

We construct bounded upper and lower comparisons $W^+,W^-$. Put $\sigma=1$ for the upper and $-1$
for the lower. It suffices to have
\begin{equation}\label{eq:range-1}
\int [-\sigma\mathcal R(W^\sigma)]_+\,dx\,dt\le C\varepsilon
\end{equation}
including the adverse parts of any measure errors, with the same bound for initial ordering errors
and adverse resets at finitely many times. For example a downward reset of an upper comparison
costs its integrated negative change. Indeed one-sided scalar contraction with the \emph{same}
$u^\varepsilon$ then bounds $\int [\sigma(w^\varepsilon-W^\sigma)]_+\,dx$ by $C\varepsilon$ at
every time. Nonintegrable constant end values of the comparisons are on the favorable side. One
can use spatial cutoffs in the sign inequality since the positive part is integrable and the drift
is bounded.

To see the gain from this accuracy, let $N=\sup |w^\varepsilon|$ on the slab, finite at fixed
viscosity. There is a constant independent of $N,\varepsilon$ with
\[
\|w^\varepsilon_x\|_\infty\le C(1+N)/\varepsilon .
\]
The first component has $|u_x|\le C/\varepsilon$ by the heat representation (the average initial
derivative minus the velocity variance divided by $2\varepsilon$). In space and time scaled by
$\varepsilon$, the second equation has unit diffusion, bounded drift and source bounded by
$C(1+N)$. The gradient estimate follows by the heat formula on length-one time windows.
Explicitly, at elapsed scaled time $s\le1$ the gradient norm is bounded by $C(1+N)s^{-1/2}$ plus
convolution of the gradient norm with $C s^{-1/2}$. Iterating twice reduces to the ordinary
integral Gronwall bound. On windows starting at the initial time use instead the bounded initial
gradient in the heat term. If $N$ exceeds four times the comparison bound plus four, a point with
magnitude above $3N/4$ gives an excess of order $N$ on an interval of length at least
$c\varepsilon$. This proves the desired bound from \eqref{eq:range-1}.

\subsection{Up to formation}\label{sec:range-2}

From now on a reset is a change in the comparison at a single time.
The actual viscous solution always evolves continuously. We work first
up to $-M\eps$, freeze the comparisons across the short interval
$[-M\eps,M\eps]$, and use a shock profile from $M\eps$ on. From
$t_b$ onwards the position of this profile depends on the two
auxiliary scalar solutions.

On the far left use the inviscid second component. The scalar first component agrees with its
smooth outer solution there to order $O(\varepsilon)$ in $C^1_x$ on bounded intervals, with
exponentially small derivative mass beyond the support enlarged by a fixed margin. The proof is
the single-minimum heat expansion and exponential tail argument of Section~\ref{sec:limit-2}. Near
initial time use the smooth-flow estimate there. This applies uniformly on $x\le-4$ throughout,
and on $x\le-.35$ through $t_b=1/4$, since the feet there remain nondegenerate and separate from
the two foci. Thus this exterior costs $O(\varepsilon)$ in absolute residual. We join on
$[-.45,-.35]$ in the early period and $[-5,-4]$ later. The inviscid second state is the constant
$\delta$ in the early overlap, and $\ell_\infty$ in the later one. The latter assertion follows
from \eqref{eq:system-5} since the labels flatten by $3/2$.

Take a large fixed $M$. Up to $-M\varepsilon$ in $x\ge-.45$ use
\[
W^\sigma=q(u)+\sigma d(t)B_0(u),\qquad
B_0(u)=(1.88-u)_+^k,\qquad d(t)=d_0 e^{C(t+h)}.
\]
Choose integer $k\ge4$ large in terms of $\|a'\|_\infty$. The input is ordered since initially
$w_0=q(u_0)$ in this region. The residual multiplied by $\sigma$ is
\begin{equation}\label{eq:range-2}
d'B_0+d\{a' B_0+(a+p'(\sigma dB_0)-f')B_0'\}u_x
-\varepsilon(\sigma q''+dB_0'')u_x^2 .
\end{equation}
The braces are at most $-B_0$ on the actual range by the spectral gap. We have $-1/|t|\le u_x\le
C_0$ for $t<0$ by the scalar derivative equation and $u_0'\ge -1/h$. The initial lower bound
follows by differentiating the compression and incoming label maps. On the increasing parts of
$A(\nu)$ in the tails the absolute compressive slope is at most $1/(h+\theta(\nu))$, and in the
incoming labels it is at most $1/(h+\tau)$.

In this region $u_x<0$ whenever $.01\le u\le1.88$ for sufficiently small viscosity. Indeed the
heat formula gives $u=E u_0$ and $u_x=E u_0'-\operatorname{Var}(u_0)/(2\varepsilon)$ under the
Cole--Hopf weight. If $u_x\ge0$ the variance is $O(\varepsilon)$. The probability outside the
initial state range $[.005,1.89]$ is then $O(\varepsilon)$, and the remote increasing ramp has
exponentially small weight. In the remaining feet $u_0'=-1/h$. This contradicts $u_x\ge0$ for
small viscosity. The positive initial derivative bound is uniform for small $\gamma$ by the tail
construction.

For $u_x\ge0$ choose $C$ to dominate the braces in \eqref{eq:range-2} where $u\le.01$, since their
absolute value divided by $B_0$ is bounded there. For $u_x<0$ the good term is at least $dB_0
|u_x|$. On the support of $q''$ in the actual range, $B_0$ is bounded below. The term $\varepsilon
|q''|u_x^2$ is therefore absorbed for large $M$ after $d_0$ is fixed. The same is true of the term
from $B_0''$ except near its cutoff. There the adverse part is at most
\[
C d |u_x|(\varepsilon |u_x|)^{k/2}
\]
since it requires $(1.88-u)^2\le C\varepsilon |u_x|$. Integrating by the uniform spatial variation
of $u$ and the derivative bound gives $O(\varepsilon)$, as $k>2$. On the left overlap $u\ge1.9$ so
the formulas agree. Choose $d_0$ so small that $d(t) B_0(u)<\delta/200$ up to zero.

Across $[-M\varepsilon,M\varepsilon]$ freeze these comparisons in time at their starting values.
Their spatial variations and $\varepsilon$ times the $L^1$ norms of their second derivatives are
bounded. For the latter assertion, $\varepsilon\|u_{xx}\|_1$ is bounded by the scaled heat
estimate of Section~\ref{sec:range-1} applied in $L^1$ to $u_x$, whose scaled counterpart has
bounded mass in scaled coordinates. The scaled derivative solves a drift equation with bounded
zeroth-order coefficient because the scaled first derivative of $u$ is bounded. The chain rule
gives the same estimate for the comparisons. The drift term costs bounded spatial mass per unit
time by the variation bounds for $u$ and the frozen profiles. Thus freezing costs
$O_M(\varepsilon)$. Also $\|u(M\varepsilon)-u(-M\varepsilon)\|_1=O_M(\varepsilon)$ by scalar time
translation contraction applied to the smooth datum.

\subsection{A layer with adjustable flux}\label{sec:range-3}

We use one family of comparison profiles from $M\varepsilon$ onwards. Put
$y=(x-Y(t))/\varepsilon$. For frozen parameters $S$ close to zero, $j$ close to $\delta$, let
\[
v=2+2S,\quad P(y)=\frac{v}{1+\exp(vy/2)},\quad
G(j)=H+2(j-\delta)+(j-\delta)^2/2,\quad Q_L=G(j)-Sj.
\]
Thus $P'=f(P)-SP$. Choose a fixed large $K$ so $P$ lies strictly inside the left plateau
$[1.9,2.1]$ for $y\le-K+3$, and inside the right plateau $u\le.03$ for $y\ge K-3$. Use a smooth
increasing cutoff $\theta$ from zero to one on $[-K,K]$, with positive derivative in its interior.
For a right flux $Q_R$ and right value $b$ integrate backwards
\begin{equation}\label{eq:range-3}
W_y=g(P,W)-SW-Q_L-(Q_R-Q_L)\theta(y),\qquad
W(K)=\delta P(K)+b .
\end{equation}
All parameters are uniformly small with $S=O(\delta)$, $j=\delta+O(\delta^2)$, $b=O(\delta)$ and
$Q_R=O(\delta^2)$ for small enough viscosity. Here $K$ may be chosen independent of small
$\delta$. On the fixed interval the solution is $O_K(\delta)$ by Gronwall, so all comparison
states near the layer use the quadratic part of $p$. On the left constant-coefficient end $W-j$
decays exponentially backwards since $G'-S>1$. Its parameter derivatives after subtracting $j$
have the same decay with possibly a smaller exponent. These properties follow by differentiating
\eqref{eq:range-3}. At $K$ the relative state $W-\delta P$ has derivative $p(b)-S b-Q_R$.

On $K-2\le y\le K-1$ smoothly add $\delta(u-P)$ with cutoff increasing from zero to one, keeping
it through $K$. The resulting state at $K$ is $\delta u+b$. In the right plateau the residual of
$\delta u+z$ is exactly $z_t+p(z)_x-\varepsilon z_{xx}$. The right join at $K$ will match the
derivative too.

In the frozen model with $Y'=S$ and $u=P$ the residual on the layer is
$(Q_R-Q_L)\theta'/\varepsilon$. The upper comparison uses
\[
b=D=20\delta,\qquad Q_R=D^2/2-SD .
\]
It has $Q_R>Q_L$ for the inputs used below, since $|S|\le\delta$ and $\delta\le
j\le\delta+4\delta^2$ by the incoming data and the scalar maximum principle. Take $\delta$ small
relative to $K$ and the fixed flux cutoffs.

\subsection{The short positive-time interval}\label{sec:range-4}

For $M\varepsilon\le t\le t_b$ take $Y=-\delta t$, $S=-\delta$, $j=\delta$. The lower choice is
$b=Q_R=0$. Both comparisons have a strict flux margin in their favor, the lower one by
$Q_L=B^2/2+\delta B$. Here $B=\delta^3$ is the initial emitted amplitude.

We justify using this fixed model on the whole interval. Given any tolerance $\eta>0$, for
sufficiently small $\gamma$, sufficiently large $M$ and sufficiently small viscosity we have
\begin{equation}\label{eq:range-4}
\|u(t,Y+\varepsilon\,\cdot)-P\|_{C^1([-K,K])}<\eta .
\end{equation}
Moreover the actual $u$ stays on the left coefficient plateau from $-.45$ to
$Y+(-K+2)\varepsilon$, and on the right plateau from $Y+(K-2)\varepsilon$ onwards.

To see this use the initial foot coordinate $\xi$ centered at $\zeta=\delta h$, that is,
$\xi=\zeta-\delta h$. In this moving frame the corrected initial velocity $u_0-1+\delta$ is
$-\xi/h$ on $|\xi|\le h(1-\delta)$. On either side it differs from
$-\operatorname{sgn}(\xi)(1-\delta)$ by at most $O(\gamma)$ up to $|\xi|=.46$, and is odd there by
\eqref{eq:system-6}. At $x=Y$ the Cole--Hopf weight is even there. Outside this interval the
relative mass, including any fixed polynomial moments, is exponentially small, by the quadratic
cost since $t+h\le9/32$ and the corrected velocities are bounded by $1+O(\delta)$. On the central
interval the density is proportional to
\[
\exp\big(t\xi^2/(4\varepsilon h(t+h))\big).
\]
Conditional on either half of this interval its distance from the respective endpoint has
expectation $O(\varepsilon/t)$, by comparison with exponential integrals. On either outer part the
action derivative is $\xi/(t+h)-\operatorname{sgn}(\xi)(1-\delta)+O(\gamma)$. Thus the conditional
distribution there lies within mean distance $O(\gamma+\sqrt\varepsilon)$ of the respective point
$\pm(1-\delta)(t+h)$ by Gaussian tail comparison. When the central interval contributes, the
discrepancy between its endpoint and that point is $(1-\delta)t$. For $t\le\sqrt\varepsilon$ this
is harmless. For larger $t$ the central mass fraction is $O(\exp(-c t^2/\varepsilon))$, since just
beyond either endpoint the outward velocity magnitude is at least $1-\delta$, giving Gaussian gain
and an interval of length comparable to $\sqrt\varepsilon$ near the indicated point. In fact the
central half integral divided by its endpoint density is $O(\varepsilon/t)$, whereas on the outer
side the ratio is at least $c\sqrt\varepsilon\exp(c t^2/\varepsilon)$, by integrating the action
derivative up to the indicated point and through a further $\sqrt\varepsilon$. Together these
bounds give a two-point approximation with equal weights and error
$O(\gamma+1/M+\sqrt\varepsilon)$ against smooth tests on the bounded interval.

At $x=Y+\varepsilon y$ the tilt is $\exp(y\xi/(2(t+h)))$. Its first two moments therefore give
\eqref{eq:range-4}, by the Cole--Hopf logarithmic derivative formula, since the two equal point
masses give exactly $P$. For the plateau assertion use that increasing $x$ shifts the foot
distribution stochastically to the right. At the left edge of the strip the mass lies almost
entirely on initial feet with $u_0\ge 2-2\delta-.01$, and at the right edge almost entirely on
feet with $u_0\le .01$, by the same tilt for large $K$. These two initial ranges extend
respectively to the far ramp and to infinity, and the far ramp weight is exponentially small in
the region considered.

On $[-K+2,K-1]$ the perturbation to the scaled residual from \eqref{eq:range-4} is $O_K(\eta)$. In
the right correction band use $u_t-\varepsilon u_{xx}=-f(u)_x$ to obtain this estimate by the
product rule, without a second derivative estimate in \eqref{eq:range-4}. Choose $\eta$ small
relative to the two strict margins times the positive minimum of $\theta'$ there. Outside this
compact subinterval the frozen residual is exact, by the constant left coefficients and the right
scalar identity. The exponentially small profile tail can be cut off to $\delta$ on the left
overlap. No adverse error of order one remains.

At $M\varepsilon$ switching from the frozen comparisons costs $O(\varepsilon)$ in
\eqref{eq:range-1}. Indeed outside the layer on the left the new value is $\delta$ up to an
exponentially decaying tail. On the right use $\delta u+D$ above and $\delta u-d_*$ below, where
$d_*=\delta/100$ and the lower transition to $-d_*$ is specified next. The pre-formation
comparisons evaluated with the current first state are ordered relative to these values by the
choice of $d_0$. Replacing the frozen first state costs $O_M(\varepsilon)$ in $L^1$ by
Section~\ref{sec:range-2}. The layer and the initial lower transition cost $O_M(\varepsilon)$ by
their lengths and exponential tails.

\subsection{Exterior on the right}\label{sec:range-5}

Use $\delta u+D$ above. For the lower comparison away from the central layer include a scalar
viscous Burgers shock from $0$ to $-d_*$ centered at $x=-d_*t/2$. Its exact profile is
$-d_*/(1+\exp(-d_*(x+d_*t/2)/(2\varepsilon)))$. At early times the distance of its center from $Y$
is $(\delta-d_*/2)t$. Cut it off from zero on $K+1\le y\le K+2$, taking $M$ large enough that the
center is farther right. The cutoff costs $O(\exp(-c t/\varepsilon))$ per unit time in integrated
absolute residual, hence $O(\varepsilon)$ overall. At later times the distance is bounded below by
a positive constant by $s=-\delta$ up to $1/2$, $s\le0$ up to one, $s\le\delta$ afterwards, and
$Y=X+O(\varepsilon L)$. The lower shock can then be cut off on a fixed band to the right of $Y$,
leaving a fixed open interval for the heat comparison. The change of cutoff costs exponentially
little.

On $I=[t_b,5/4]$ use the moving center and averaged parameters $S,j$ of Section~\ref{sec:inputs},
with $L=\log(1/\varepsilon)$. In the strict-jump variant continue the lower choice $b=Q_R=0$. In
the basic example, during $|\theta_*|\le L^2$, $\theta_*=(t-1)/\varepsilon$, use the half-line
heat comparison (Section~\ref{sec:heat}) in the coordinate $\xi=y-K\ge0$. Add its
$z(\theta_*,\xi)$ to $\delta u$ near this edge, cutting it off in the open interval before the
lower shock. Gaussian decay makes this last cutoff negligible. Use
\[
b=z(\theta_*,0),\qquad Q_R=q_b(\theta_*)-S b
\]
in \eqref{eq:range-3}. The spatial derivative matches at $K$ since $z_\xi=b^2/2-q_b$. Outside
these times take $b=Q_R=0$. At the initial end of the heat interval the solution is zero, and
removal at the final end costs $O(\varepsilon)$ in $L^1$ by the heat estimate. Both $b$ and $Q_R$
have bounded time variation by that estimate and \eqref{eq:inputs-4}. The only residual in the
uncut heat region is from motion of the coordinates, with integrated absolute cost
\[
\varepsilon\int |Y'|\int_0^\infty |z_\xi|\,d\xi\,d\theta_*=O(\varepsilon).
\]
Indeed $S=O(1/L)$ there and $\int |Y'-S|\,dt=O(\varepsilon)$. Likewise $\int
|Sb|\,dt=O(\varepsilon)$. The flux estimate \eqref{eq:inputs-7} now gives for the lower comparison
in either case
\begin{equation}\label{eq:range-5}
\int_I [Q_R-Q_L]_+\,dt=O(\varepsilon).
\end{equation}
The heat correction thereby uses the earlier excess of flux to compensate the later deficit.

\subsection{The later layer and the incoming side}\label{sec:range-6}

For $t\in I$ use \eqref{eq:range-3} with the parameters of Section~\ref{sec:range-5} and the right
correction of Section~\ref{sec:range-3}. The incoming estimates (Section~\ref{sec:inputs}) give
\eqref{eq:inputs-4}--\eqref{eq:inputs-6} there, in particular bounded total time variation of
$(S,j)$, and the first component lies on the required plateaus outside $[-K+2,K-2]$ in the scaled
coordinate. On the fixed strip $|y|\le K$ the cost of all errors from substituting the actual
coefficients into the frozen residual is bounded in integrated absolute value by a constant times
\[
\varepsilon\operatorname{TV}_t(S,j,b,Q_R)+
\int_I\left(|Y'-S|+\|u-P\|_{W^{1,1}_y(-K,K)}\right)dt=O(\varepsilon).
\]
Indeed differentiating the frozen profile produces the parameter derivatives and the translation
term. The differentiated flux is Lipschitz in the two values with bounded first derivatives on the
frozen profile. In the correction band use the equation for $u$ as in Section~\ref{sec:range-4}.
The $W^{1,1}$ norm in one dimension controls the required sup error. Thus \eqref{eq:range-5}
bounds the only adverse term left in the layer. At the switch time $t_b$ the averaged parameters
and position agree with the early ones to $O(\varepsilon)$ by the nondegenerate Laplace formula.
The two descriptions differ by $O(\varepsilon)$ in $L^1$. The profile deviations decay
exponentially, and on the bounded left matching region $J$ differs by $O(\varepsilon)$ from the
smooth incoming signal by the single-minimum expansion. At $t_b$ that inviscid signal agrees both
with the old exterior and with the constant $\delta$ from the early overlap to the shock.

Here is the left matching in detail. Denote the frozen profile by $W_f$ and put $E=W_f-j$. On
$y\le-K-1$ use
\[
J(t,x)+E(t,y),
\]
interpolating to $W_f$ by switching the addition $J-j$ off smoothly on $[-K-1,-K]$. The variable
$J$ is the true scalar incoming evolution from the incoming estimates. Its left flux is $G$,
independent of $u$ on the whole matching region down to $x=-5$. Cut $E$ off exponentially far out
in the scaled coordinate, on the fixed overlap with the exterior comparison. On that overlap $J$
is exponentially close to $\ell_\infty$ with its spatial derivative because the incoming initial
velocity is already constant to the left of $-3.2$, and propagation is to the right. This follows
also from the scalar heat formula. Thus the exterior join costs $O(\varepsilon)$.

For $y\le-K-1$ subtract the equation for $J$ and the frozen equation for $E$. Apart from parameter
and translation errors, the remaining term is the spatial derivative of
\[
G(J+E)-G(J)-G(j+E)+G(j).
\]
It is bounded by
\[
C e^{-c|y|}\big(|J_x|+\varepsilon^{-1}|J-j|\big).
\]
The parameter and translation errors have the same exponential localization with coefficients
$C(|(S,j,b,Q_R)'|+|Y'-S|/\varepsilon)$. On the switching band the product rule gives the same
bounds up to a constant, using $J_t-\varepsilon J_{xx}=-G(J)_x$ and bounded $Y'$. To integrate,
\eqref{eq:inputs-5} gives $O(\varepsilon)$ for the weighted derivative. The weighted difference
divided by $\varepsilon$ is bounded in space integral by a constant times the derivative integral
with a smaller exponential rate, by integrating $J_x$ from the averaging window and interchanging
integrals. This finishes the left match.

The formulas have matching spatial derivatives at the right edge, smooth left cutoffs and only the
specified time resets. The one-sided inequality \eqref{eq:range-1} follows, and
Section~\ref{sec:range-1} proves the uniform bound for both families.

Together with Section~\ref{sec:limit}, this proves the remaining assertions of
Theorem~\ref{th:example}.\hfill$\square$

\section{An algebraic convergence rate and a lower bound}\label{sec:rate}

\begin{proposition}[Lower bound at the singular time]\label{prop:rate}
For either datum of Section~\ref{sec:system} the unforced solutions satisfy
\begin{equation}\label{eq:rate-1}
\operatorname{TV}_x U^\varepsilon(1)\ \ge\
\frac{B}{2\pi}\log\log(1/\varepsilon)-O(1).
\end{equation}
\end{proposition}

The proof samples the singular trace at a spacing resolvable by a power rate in $L^1$ up to time
one. Any positive exponent suffices. The uniform range estimate (Section~\ref{sec:range}) also
identifies the limit of the viscous entropy dissipation measures.

\subsection{A power rate up to time one}\label{sec:rate-1}

We keep a distance $r$ from times zero and one, with $0<r\ll1$. In this proof ``polynomial'' means
bounded by $Cr^{-m}$ for some fixed finite $m$. We may require $\varepsilon\le c r^N$ for a
sufficiently large fixed $N$, increasing $N$ a finite number of times. We establish
\begin{equation}\label{eq:rate-2}
\sup_{-h\le t\le1}\|U^\varepsilon(t)-U(t)\|_1
\le C\left(r(1+|\log r|)+r^{-m}\sqrt{\varepsilon}\right).
\end{equation}

For the first component use the scalar $BV$ rate $O(\sqrt{\varepsilon})$ on a fixed time interval.
It also follows directly by doubling variables in space at equal times for the scalar sign
inequality. Test the difference $u^\varepsilon(t,x)-u(t,y)$ with a probability mollifier in $x-y$
of width $\sqrt\varepsilon$. The transport derivatives cancel and integrating the viscosity term
by parts once costs at most $\sqrt\varepsilon\,C\operatorname{TV}(u_0)$ per unit time. The initial
and final spatial translations cost the same order. Equivalently do the computation first for two
smooth viscosities, using the extra viscosity times $C\operatorname{TV}(u_0)/\sqrt\varepsilon$,
and send the second one to zero.

For the second component we use the scalar comparison \eqref{eq:limit-2}. On $[-h,-r]$ the smooth
outer fields have polynomial spatial derivatives up to any fixed order. The scalar characteristic
maps have spatial Jacobian at least $r/h$, by the initial slope bound, on the first field and on
the decoupled second compression. The remaining regions are constant, expanding or given by
$w=q(u)$. The first-component viscous error in $C^1_x$ on this slab is $O(\varepsilon)$ times a
polynomial. Indeed both scalar slopes have norm bounded by $C+1/|t|$. The difference equation
along the viscous drift has zeroth order coefficient $u_x$ and forcing $\varepsilon u_{xx}$, with
$u$ inviscid. Its differentiated equation has coefficient $u_x+u^\varepsilon_x$ and forcing
$\varepsilon u_{xxx}-(u^\varepsilon-u)u_{xx}$. The maximum principle gives the estimate because
the integrated slope bound is logarithmic. Use the smooth second component itself as comparison,
including the exponential far-tail estimate in Section~\ref{sec:limit-2}. This costs
$O(\varepsilon)$ times a polynomial.

\subsubsection{Quantitative outer estimates after formation}\label{sec:rate-1-1}

On $[r,1-r]$ all estimates needed in the two-minimum expansion of Section~\ref{sec:limit-2} hold
with polynomial constants. We give the details that matter for uniformity.

\begin{itemize}
\item On the unabsorbed initial feet the Burgers position map has derivative at least $c r^m$. On
the incoming portion with arrival label $\tau\ge t$ its derivative is at least $(\tau-t)/(\tau+h)$
if the speed is increasing. When $\tau-t<r/2$, both the speed derivative and the derivative of the
initial foot in $\tau$ are polynomial by the explicit formula \eqref{eq:system-2}, and the
magnitude of the position derivative in $\tau$ is bounded below by the speed gap to the wall. This
also treats the second input. Constant-arrival intervals have derivative $(1-t)/(1+h)$ for the
position map relative to the initial foot. On the short formation tails with arrival time
$\theta(\nu)\ge t\ge r$, the derivative $\theta'=\theta/\nu^2$ is at least $r$. For $A'\ge0$ the
position derivative in $\nu$ has magnitude at least $(1-\delta)\theta'$. On the part with $A'<0$
we have a fixed lower bound by the smallness of $\gamma$. These facts also give polynomial bounds
for the smooth traces, their time derivatives, and the smooth fields on the two sides up to any
fixed order by implicit differentiation.
\item At $x=X(t)$ the two scalar minimizing feet are separated by a fixed positive distance since
$t+h\ge h$ and $v-r_{\rm right}$ is near two, with $v,r_{\rm right}$ the two first-component
traces. The Hessian in the foot at both minima has a polynomial lower bound. In neighborhoods of
radius $c r^m$ it retains half this lower bound, by bounded higher derivatives of the action. The
action gap outside smaller such neighborhoods is at least a positive power of $r$ times a
constant. On the unabsorbed portions this follows from the position derivative just proved. On the
consumed feet the action increases from either minimum towards the initial central compression.
Indeed the difference between the position predicted by a consumed foot and $X(t)$ is positive for
a left arrival and negative for a right arrival, with magnitude comparable to $t-\tau$, by
\eqref{eq:inputs-2}, or directly by \eqref{eq:system-6} for the formation tails. On the central
compression the action is concave for $t>0$, so its minimum there is at an end. This proves the
gap.
\item Consequently the same two stationary minima persist on a spatial neighborhood of the wall of
radius a fixed power of $r$ with polynomial bounds and a polynomial action gap to the rest. Here
``two'' refers to the two local wells, with equal depths only on the wall. Farther to the left the
left minimizer lies on the unabsorbed portion and has the same lower bounds. Indeed changing $x$
tilts the action linearly in the foot towards the left, increasing the gap to the consumed feet by
at least the tilt times their foot distance from the former left minimizer. Near that former
minimum use its strictly convex neighborhood. The right side follows by the reverse tilt. Gaussian
tails control the unbounded foot range.

\end{itemize}
These estimates justify the differentiated Gaussian expansion with polynomial constants.
Explicitly, the change of coordinate from foot displacement to signed square root of twice the
action difference uses the square root of an average of the positive second derivative. Its
inverse, the cutoff Jacobian and their fixed-order derivatives are polynomially bounded on
suitably reduced polynomial radii. Gaussian integrals outside the local neighborhoods cost a
polynomial times $\varepsilon^{-m'}e^{-cr^{m''}/\varepsilon}$ for fixed exponents. The relative
prefactor errors and their two spatial derivatives are therefore bounded by $\varepsilon$ times a
polynomial. In the two-well formula the shift $\xi$ is $O(1+|\log r|)$, with polynomial
derivative. The logistic estimates retain polynomial constants, since exponentiating $C|\xi|$
costs only a power of $1/r$. On $|x-X|\ge\sqrt\varepsilon$ the secondary weight is exponentially
suppressed by the fixed trace gap until the single-well estimates take over. Thus
\eqref{eq:limit-5} costs $O(\sqrt\varepsilon)$ times a polynomial. The first-component $C^1_x$
error outside the strip costs $O(\varepsilon)$ times a polynomial on bounded intervals.

\subsubsection{Two layers}\label{sec:rate-1-2}

Before one the outgoing Burgers signal has just the leading shock and the smooth portion from the
characteristic formula \eqref{eq:system-9}. Its front $x_f$ is positive and has speed
$b(\tau_f)/2\le B/2$ for the feeding label $\tau_f$, hence $x_f\le Bt/2$. All visible labels
satisfy $\tau\ge c t$. Indeed $X(\tau)+b(\tau)(t-\tau)>Bt/2$ for $\tau<c t$ by continuity at zero
with $b(0)=B$, $X(\tau)\ge-\delta\tau$, and a sufficiently small fixed $c$. The characteristic
derivative in the label is negative with magnitude at least $2b/3\ge c/(1+|\log r|)$. All
derivatives of $b$ and $s$ on visible labels up to any fixed order are polynomial by
\eqref{eq:system-2} and \eqref{eq:system-7} and the explicit inverse of $\theta$. The front state
is bounded below by $B/2$ since $\tau_f<1/2$. Thus the two fronts are at least $c r$ apart and the
smooth pieces have polynomial derivatives, including the one-sided traces at each front.

Insert the shifted viscous wall profile on scale $\varepsilon$ as in
Sections~\ref{sec:limit-3}--\ref{sec:limit-4}. Its tail rates are uniform because on the left the
relaxation rate exceeds one and on the right the profile is exactly $\delta P+b$. Its parameter
derivatives cost only polynomial factors. At $x_f$ insert the ordinary Burgers profile from
$b(\tau_f)$ to zero for $z=w-\delta u$, adding $\delta u$ there and using the first-component
exterior error estimate since the right flux decouples. Add the outer differences from the traces
on both sides of each profile, switched off within $\varepsilon$ and fully on past $2\varepsilon$,
cutting off the profile tails at $\sqrt\varepsilon$. The wall-strip estimates apply at both fronts
with polynomial constants. At the leading shock they use only the exact scalar cancellation at its
instantaneous speed and the polynomial bounds on its strength derivative. The resulting comparison
has uniform spatial $L^1$ error and integrated absolute residual bounded by $\sqrt\varepsilon$
times a polynomial. Away from the strips the residual is $O(\varepsilon)$ times a polynomial in
integrated norm. Contraction transfers the errors from $r$ to $1-r$ without amplification.

\subsubsection{The two short bridges}\label{sec:rate-1-3}

At $-r$ and $1-r$ take a spatial mollification of the corresponding inviscid second state at width
$r$. Its $L^1$ error is $O(r(1+|\log r|))$, its variation is $O(1+|\log r|)$ and its second
derivative has $L^1$ norm $O((1+|\log r|)/r)$. Using it as a constant-in-time comparison in the
scalar sign inequality costs $O(r(1+|\log r|))$ through each remaining short interval $[-r,r]$ and
$[1-r,1]$, for $\varepsilon\le r$. Here we also use the time Lipschitz bound for the limit and the
uniform variation of the first component. This proves \eqref{eq:rate-2}, with possibly enlarged
constants. Taking $r=\varepsilon^\beta$ with $\beta>0$ sufficiently small yields an error
$O(\varepsilon^\alpha)$ for some $\alpha>0$.

\subsection{Sampling the singular trace}\label{sec:rate-2}

At $t=1$ use the right-hand labels of phase $\sigma_n=\pi/2+n\pi$ from equation
\eqref{eq:system-2}, starting at a fixed sufficiently large $n$. Keep labels with $1-\tau\ge
d=\varepsilon^{\alpha/4}$. They give alternating values $B(1+(-1)^n/4)/(1+\sigma_n)$ on the right
where $w=z$. Their number is $(\alpha/(4\pi))\log(1/\varepsilon)+O(1)$.

The spatial separations are at least $cd/(1+|\log d|)$ by the derivative bound for
\eqref{eq:system-9} and the geometric spacing in $1-\tau$. On intervals of radius $d^2$ about
these points the trace has slope bounded by $C/d$, by the same formula. In each interval choose a
point where the viscous second state differs from the inviscid central value by at most
$C(d+\varepsilon^\alpha/d^2)$, using the integrated error. Indeed the central labels lie at
distance at least $cd/(1+|\log d|)$ from the wall, and the characteristic map loses at most half
of $1-\tau$ in the parameter neighborhood corresponding to radius $d^2$. The sum of the sampling
errors tends to zero. The sum of successive absolute differences of the central values is
\[
\frac{B}{2\pi}\log\log(1/\varepsilon)+O(1),
\]
by the harmonic sum. This proves \eqref{eq:rate-1}. The sharp variation proof
(Section~\ref{sec:recovery}) gives the matching upper bound and the uniform law in time and
distance to the shock.

\subsection{Entropy production}\label{sec:rate-3}

For each smooth convex entropy $\eta$ with flux $q_\eta$, the nonnegative measures
\[
\varepsilon D^2\eta(U^\varepsilon)[U^\varepsilon_x,U^\varepsilon_x]\,dt\,dx
\]
converge locally weakly on the open slab to $-\partial_t\eta(U)-\partial_x q_\eta(U)$. Indeed the
entropy identity has the additional term $\varepsilon\partial_{xx}\eta(U^\varepsilon)$, which
vanishes distributionally by the uniform bound. The nonlinear terms converge by strong convergence
on a common compact range, and positivity upgrades distributional convergence to local measure
convergence. The limit charges no individual time slice. Test with a fixed nonnegative spatial
cutoff and time cutoffs shrinking to that time. The spatial flux integral tends to zero by
boundedness and the time derivative term tends to zero by $L^1_{\rm loc}$ continuity of $\eta(U)$.
In particular neither exceptional point carries an atom. On compact subsets the same exclusion of
concentration at either point holds for $\varepsilon |U_x^\varepsilon|^2$ by using the strictly
convex entropy and its uniform Hessian lower bound there.

\section{First corrections to the incident flux}\label{sec:laplace}

We give the input estimates for the sharp variation law (Section~\ref{sec:approach}). Use the
notation of Section~\ref{sec:inputs}. All assertions apply to \emph{both} initial data of
Theorem~\ref{th:example}, and here we only use $t_b=1/4\le t\le1$. Write
\[
L=\log(1/\varepsilon),\qquad D=1-t,\qquad l=1+\log(1/D),\qquad
D_*=A\varepsilon L^2,\qquad t_*=1-D_* .
\]
The scale $D_*$ separates two approximations. Above $D_*$ the
normalized Laplace parameter $\mu=\varepsilon l^2/D$ is uniformly
small. Below it the first-order expansion is replaced by an
integrated flux estimate. Take $A$ sufficiently large depending on
the fixed data. The actual smoothed wall center $Y$ obeys $\bar\Phi=0$ with the averaging kernel
in Section~\ref{sec:inputs-1}. Write $S=\bar V/2-1$, $j=\bar J$, $Q_L=G(j)-Sj$, $v=2+2s$, $b=b_*$
and $Q=G(\ell)-s\ell=b^2/2-sb$. Here $\ell$ is parametrized by time and $\mathcal L$ by speed.

\subsection{Before the critical interval}\label{sec:laplace-1}

Put $H_0=t+h$, $m_1=1+2s$, $m_2=2+\ell-\delta$, using time as the argument. Let $m_i^0(\zeta)$ be
the initial velocities on the extended scalar inputs. At the arriving foot $\zeta_i=X-H_0m_i$,
define
\[
k_i=1+H_0 (m_i^0)'(\zeta_i)
=\frac{m_i-s}{m_i-s+H_0 m_i'},\qquad
y_1=-\frac{\log k_1}{v}.
\]
Indeed $m_i^0(\zeta_i(t))=m_i(t)$ and $\zeta_i'=s-m_i-H_0m_i'$. Define
\begin{equation}\label{eq:laplace-1}
C_i=\frac{(m_i^0)'}{k_i}y_1+
\frac{H_0(m_i^0)''}{k_i^2},\qquad
S_1=C_1/2,\qquad j_1=C_2,\qquad
Q_1=(G'(\ell)-s)j_1-\ell S_1 .
\end{equation}
All initial derivatives here and below are evaluated at the corresponding foot unless otherwise
indicated.

\begin{lemma}[Expansion at the moving center]\label{lem:laplace}
On $[t_b,t_*]$ put $\mu=\varepsilon l^2/D$. Then
\begin{equation}\label{eq:laplace-2}
\begin{aligned}
&0\le Y-X=\varepsilon y_1+O(\varepsilon\mu),\\
&S=s+\varepsilon S_1+O(\mu^{3/2}/l^2),\qquad
j=\ell+\varepsilon j_1+O(\mu^{3/2}/l^2),\\
&Q_L=Q+\varepsilon Q_1+O(\mu^{3/2}/l^2).
\end{aligned}
\end{equation}
In particular the last three errors have time integrals $O(\varepsilon)$, since
$\varepsilon^{3/2}\int_{D_*}^1 l D^{-3/2}\,dD=O(\varepsilon)$. For $0\le n\le2$,
\begin{equation}\label{eq:laplace-3}
|\partial_t^n C_i|+|\partial_t^n Q_1|\le C D^{-1-n},
\qquad |\partial_t^n y_1|\le C l D^{-n}.
\end{equation}
\end{lemma}

\subsubsection{Estimates for the feet}\label{sec:laplace-1-1}

Near time one, $m_i'\asymp1/(Dl^2)$ and $|\partial_t^n m_i|\le C_n/(D^n l^2)$ for $n\ge1$. This
follows for $m_1$ by differentiating the speed schedule, and for $m_2$ by \eqref{eq:system-4}. In
that equation $Q$ and each fixed positive-order phase derivative are $O(l^{-2})$, and $\mathcal
L'$ has positive upper and lower bounds. Thus $k_i\asymp Dl^2$ with $|\partial_t^n k_i|\le C_n k_i
D^{-n}$. The formulas
\[
\frac{(m_i^0)'}{k_i}=-\frac{m_i'}{m_i-s},
\qquad
\frac{H_0(m_i^0)''}{k_i^2}
=\frac{(\log k_i)'-(m_i^0)'/k_i}{s-m_i}
\]
give \eqref{eq:laplace-3}. On compact earlier time intervals all bounds hold by smoothness and
nondegeneracy.

\subsubsection{Local Laplace calculation}\label{sec:laplace-1-2}

Use the initial velocity potential and cost $(x-\zeta)^2/(2H_0)$, so the action $F_i$ has
derivative $m_i^0(\zeta)+(\zeta-x)/H_0$ in the foot. In the first component it differs from the
action in \eqref{eq:inputs-1} by a foot-independent term. At $x=X$ the minimum has curvature
$k_i/H_0$. Introduce $\xi=l^2(\zeta-\zeta_i)$ and normalize the increment of the action by
$D/l^2$. On a fixed small $|\xi|\le c$ this normalized phase has curvature bounded above and below
by positive constants and bounded derivatives through order four. Indeed the labels in a
sufficiently small such interval satisfy $|\tau-t|\le D/2$, since $|\zeta_i'|\asymp1/(Dl^2)$ near
one. Its second derivative is
\[
\frac{1+H_0(m_i^0)'(\zeta_i(\tau))}{H_0 D l^2}.
\]
The numerator equals $k_i(\tau)+(t-\tau)(m_i^0)'(\zeta_i(\tau))$. The last term is $O(D)$, and
$\partial_\xi$ differentiates in $\tau$ with coefficient $O(D)$ whose $\xi$ derivative is also
$O(D)$. This gives the stated bounds, or on earlier compact slabs one takes $c$ small by ordinary
nondegeneracy.

Outside the local interval the phase increases outward with slope at least a fixed positive
constant in normalized variables. In fact the unscaled action derivative at $x=X$ has magnitude at
least $c' D$ by the arrival identity \eqref{eq:inputs-2}. A label with $|\tau-t|$ sufficiently
small compared with $D$ would be inside the local interval. This also covers the added
constant-arrival segment in the strict-jump example. Thus there are uniform Gaussian bounds
locally and exponential tail bounds on the full line in $\xi$. They persist for $|x-X|\le
C\varepsilon l$, since the normalized slope changes by $O(\mu/l)$, small for large $A$. Under the
thermal weight, centered initially at $\zeta_i(t)$, all fixed absolute moments of
$d=\zeta-\zeta_i$ are $O((\sqrt\mu/l^2)^n)$ for moment order $n$. Indeed the displacement of the
minimum in $\xi$ is $O(\mu/l)$ and the thermal width is $\sqrt\mu$.

At $X$ the first normalized integral, including its heat prefactor, is $k_1^{-1/2}(1+O(\mu))$.
This follows by scaling $\xi=\sqrt\mu\,z$ and integrating the Gaussian expansion. The order
$\sqrt\mu$ cubic term is odd. The fourth derivative bound controls the remainder by a constant
times $\mu$ times an integrable Gaussian times a polynomial, after decreasing the local radius. In
particular $\Phi(t,X)=\varepsilon\log k_1+O(\varepsilon\mu)$. In fact $\Phi(t,X)\le0$ since the
initial left potential is concave, so the action is bounded above by its tangent quadratic of
curvature $1/H_0$ at the minimum. The average potential is also nonpositive at $X$ by concavity.
Since $V$ stays near two, $0\le Y-X\le C\varepsilon l$.

For clarity we compute the velocity correction by moments. Write $\Delta=x-X$ in this last range,
including the averaging interval. If $E$ denotes normalized expectation, integration by parts
gives
\[
E\partial_\zeta F_i=0,\qquad E[d\partial_\zeta F_i]=2\varepsilon .
\]
The local Taylor expansion of the derivative is
\[
-\Delta/H_0+(k_i/H_0)d+\tfrac12(m_i^0)''d^2+O(Dl^6 |d|^3).
\]
The normalized phase tail estimates allow the same integrated remainder bounds outside the local
interval. For the derivative itself one may integrate its absolute value against each exterior
tail by parts, since it has a constant sign there. Using $(m_i^0)''=O(Dl^4)$ in the two identities
yields
\[
E d^2=2\varepsilon H_0/k_i+O(\mu^{3/2}/l^4),\qquad
E d=\Delta/k_i-\varepsilon H_0^2(m_i^0)''/k_i^2+O(\mu^{3/2}/l^2).
\]
The averaged initial velocity is exactly $m_i+(\Delta-E d)/H_0$, by the first identity. It equals
\[
m_i+\frac{(m_i^0)'}{k_i}\Delta+
\varepsilon\frac{H_0(m_i^0)''}{k_i^2}+O(\mu^{3/2}/l^2).
\]
In particular $V=v+O(\mu/l^2)$ between $X$ and the averaging window. Integrating this last
estimate, $\bar\Phi=0$ gives $Y-X=\varepsilon y_1+O(\varepsilon\mu)$ by evenness of the kernel.
Averaging the velocity formula now proves \eqref{eq:laplace-2}.

\subsection{During the final interval}\label{sec:laplace-2}

On $[t_*,1]$ both data satisfy
\begin{equation}\label{eq:laplace-4}
|S|\le C/L,\qquad
\int_{t_*}^1 \left|Q_L(t)-q_b((t-1)/\varepsilon)\right|\,dt
\le C\varepsilon ,
\end{equation}
where $q_b=2h'/h$ is from the half-line heat construction (Section~\ref{sec:heat}), continued by
zero for scaled times below $-L^2$. Here the \emph{same} heat correction with $\rho=1-\mathcal
L(0)/2$ in the speed parametrization is used for both initial data.

To verify \eqref{eq:laplace-4}, first restrict to $0\le 1-t\le K_0\varepsilon L$. The central
estimates (Section~\ref{sec:inputs-2-2}) give $S=O(1/L)$ and $j=\mathcal L(0)+O(1/L)$ in the basic
case. The same is true in the strict-jump variant \emph{up to} time one. For either velocity every
label of the added segment or beyond has $\tau\ge1\ge t$, hence $x_i-x\le-c\varepsilon L$ on the
averaging window by \eqref{eq:inputs-9} there. The thermal weight decreases in the direction of
later labels at logarithmic rate at least $c'L$ in foot distance. Its conditional mean excess
beyond the lower end of that segment is therefore $O(1/L)$, while \eqref{eq:inputs-8} there
controls the earlier side. Since $G(\mathcal L(0))=0$, both fluxes in \eqref{eq:laplace-4} are
$O(1/L)$ on this central interval.

On $K_0 L\le R=(1-t)/\varepsilon\le A L^2$, use \eqref{eq:inputs-10}. For both initial data
$S=O(1/L)$ and the expansion gives $Q_L=Q+2\rho/R$ up to an absolutely integrable error of bounded
integral in $R$. The trace flux $Q=O(1/L^2)$ there. Replacing $2\rho/R$ by $q_b(-R)$ also costs
bounded integral over this range, by the definition of the heat datum. This proves
\eqref{eq:laplace-4}.

\section{Matching the viscous and outgoing layers}\label{sec:matching}

We now need an absolute residual estimate. If the outgoing trace is
used directly in the layer, its time derivative costs
$\varepsilon\int |b'|$, which is larger than $O(\varepsilon)$ near the focus. We compensate it in
the profile equation and transport the corresponding boundary
correction out along the emitted rays. Use $t_b=1/4$, $L=\log(1/\varepsilon)$, $D=1-t$,
$l=1+\log(1/D)$, $D_*=A\varepsilon L^2$, $t_*=1-D_*$, with $A$ a sufficiently large fixed
constant. We use the input expansions (Section~\ref{sec:laplace}), and the coordinates and scalar
signals $Y,S,j,V,J$ of Section~\ref{sec:inputs}. Set
\[
y=(x-Y)/\varepsilon,\qquad
\Gamma=Y+K\varepsilon,\qquad
R(t)=X(t_b)-\delta(t-t_b)/10+N\varepsilon ,
\]
where $K$ is as in Section~\ref{sec:range-3} and $N$ is any sufficiently large fixed constant. The
comparison $W$ for the second component is needed on
\[
t_b\le t\le1,\qquad x<R(t)+\delta/32 .
\]
Here $R>\Gamma$, since $s=-\delta$ through $1/2$, $s\le0$ afterwards and $Y-X=O(\varepsilon)$ near
$t_b$. The right endpoint is negative for small viscosity and lies behind the leading shock. Write
$b=b_*$ on the labels used here, and $Q=b^2/2-sb$. Write $u=u^\varepsilon$ in the comparison
operator. We will prove
\begin{equation}\label{eq:matching-1}
\iint |\mathcal R(W)|\le C\varepsilon,\qquad
\mathcal R(W)=W_t+\partial_x g(u,W)-\varepsilon W_{xx}.
\end{equation}
We count spatial derivative mismatches as measures and include one time reset at $t_*$. More
precisely we use the following properties.
\begin{proposition}[An absolute comparison]\label{prop:absolute}
There is a uniformly bounded comparison $W$ satisfying
\eqref{eq:matching-1}. Each spatial slice is continuous and
$\varepsilon |W_x|\le C$ off the joins. The change at $t_*$ has
$L^1$ norm $O(\varepsilon)$ and bounded spatial variation.
The residual on ordinary slices is bounded in spatial measure norm as
in \eqref{eq:matching-12}. The variation through a fixed right collar
is given by \eqref{eq:matching-13}.
\end{proposition}
The proof occupies this section. Section~\ref{sec:transition} continues
the construction beyond time one.

\subsection{The layer and its mass derivative}\label{sec:matching-1}

On $y\le K$ start with the frozen profile
\begin{equation}\label{eq:matching-2}
P(y;S)=\frac{2+2S}{1+e^{(1+S)y}},\qquad
F_y=g(P,F)-SF-Q_L,\qquad F(K)=\delta P(K)+\beta,
\quad Q_L=G(j)-Sj .
\end{equation}
In this section $F=F(y;S,j,\beta)$ denotes a scalar profile, and
$G(j)=H+2(j-\delta)+(j-\delta)^2/2$. This is the constant-flux case of \eqref{eq:range-3}. The
profile and all fixed-order parameter derivatives are bounded, and $F-j$ with its derivatives
decays exponentially on the left. Define
\[
I(y;S,j,\beta)=\int_{-\infty}^y F_\beta(z;S,j,\beta)\,dz,\qquad
M(t)=I(K;s(t),\ell(t),b(t)).
\]
A varying outgoing trace changes the mass in the layer. We include its time derivative by using
the following equation for the actual comparison profile $F_c$ on $t_b\le t\le t_*$.
\begin{equation}\label{eq:matching-3}
(F_c)_y=g(P,F_c)-S F_c-Q_L+
\varepsilon b'(t) I(y;S,j,\beta),\qquad F_c(K)=\delta P(K)+\beta .
\end{equation}
The choice of $\beta$ is made in Section~\ref{sec:matching-2}. The sign of this term follows by
writing the scaled spatial
operator as $\partial_y(g(P,F_c)-SF_c-(F_c)_y)$. It contributes
$-\eps b' F_\beta$ before division by $\eps$.
The additional parameter $r=\varepsilon b'$ is small, since $|b'|\le C/(Dl)$, and its total
variation is bounded since $|b''|\le C/(D^2l)$. Dependence on all parameters is smooth on the
fixed interval. On the left the linearized coefficient exceeds one, and the additional forcing and
its derivatives decay exponentially, so the decay estimates for $F_c-j$ persist, with a smaller
exponent if necessary. In particular $(F_c)_\beta-F_\beta=O(|r|)$ with this localization. All
profiles are in the quadratic range at the right end for the stated small parameters.

For the left and right coefficient matches use exactly the spatial cutoffs in
Sections~\ref{sec:range-3} and~\ref{sec:range-6}. Add $\delta(u-P)$ on the right, switched on from
$K-2$ to $K-1$. On the left add $J-j$ from $-K$ to $-K-1$, and join the far exterior on $[-5,-4]$
as there. In particular $W(\Gamma)=\delta u(\Gamma)+\beta$.

We record why these formulas give an \emph{absolute} residual bound through $t_*$, provided
\begin{equation}\label{eq:matching-4}
\int_{t_b}^{t_*}|\beta'-b'|\,dt\le C .
\end{equation}
In the moving coordinate, the differentiated last term of \eqref{eq:matching-3} contributes $-b'
F_\beta$ to $\mathcal R$. In the profile time derivative this cancels the part $b' F_\beta$ of
$(F_c)_\beta\beta'$. The integrated error costs at most
\[
C\varepsilon\int_{t_b}^{t_*}
\big(|S'|+|j'|+|r'|+|\beta'-b'|+\varepsilon |b'|^2\big)\,dt=O(\varepsilon).
\]
On the left apply this calculation to $F_c-j$ after subtracting the equation for $J$, so all the
terms being integrated in $y$ decay there. The translation error costs
$C\int|Y'-S|\,dt=O(\varepsilon)$. On the fixed strip the error from replacing $P$ by $u$ costs
$O(\varepsilon)$ by \eqref{eq:inputs-6}, using the first equation for $u$ in the cutoff band. On
the left the remaining interaction is bounded by $Ce^{-c|y|}(|J_x|+|J-j|/\varepsilon)$, integrable
at cost $O(\varepsilon)$ by \eqref{eq:inputs-5} there. Thus the estimates of
Section~\ref{sec:range} apply to either sign of the error. The flux mismatch at $\Gamma$ is
treated separately below.

\subsection{The outgoing correction}\label{sec:matching-2}

Use the inviscid scalar field $z(t,x)=b(\tau)$ on the characteristics
\[
x=x(\tau,t)=X(\tau)+b(\tau)(t-\tau),\qquad
m(\tau,t)=-x_\tau=b(\tau)-s(\tau)-(t-\tau)b'(\tau).
\]
The labels needed have $\tau\ge 1/8$. At $t_b$ the right boundary is strictly to the left of the
ray from $1/8$ for small viscosity, and it moves left while the ray moves right. Write
$D_\tau=1-\tau$ and $l_\tau=1+\log(1/D_\tau)$. For $\tau\le t\le1$ we have
\begin{equation}\label{eq:matching-5}
m\asymp l_\tau^{-1},\qquad
|\partial_\tau^k m|\le C_k/(D_\tau^k l_\tau),\qquad
|\partial_x^k z|\le C_k l_\tau^{k-1}/D_\tau^k\quad(k\ge1).
\end{equation}
These follow from the emission formula (Section~\ref{sec:system-4}), $0\le t-\tau\le D_\tau$ and
$\partial_x=-m^{-1}\partial_\tau$ along a slice.

Seek the scalar comparison $Z=z+\varepsilon z_1$, where
\begin{equation}\label{eq:matching-6}
(\partial_t+z\partial_x) z_1+z_x z_1=z_{xx}.
\end{equation}
For $t\le t_*$ prescribe the data on $x=X(t)$ by
\begin{equation}\label{eq:matching-7}
z_1(t,X(t))=
\frac{Q_1+S_1 b+z_x(t,X(t))-b'M}{b-s}
-(K+y_1)z_x(t,X(t)).
\end{equation}
Here $Q_1,S_1,y_1$ are from \eqref{eq:laplace-1}. The same formula supplies the earlier labels
$\tau\ge1/8$ by the smooth expressions there, which on $[1/8,t_b]$ have constant incoming states.
All derivatives of order $n\le2$ of \eqref{eq:matching-7} are bounded by $C l/D^{1+n}$, by
\eqref{eq:laplace-3} and $z_x(t,X)=-b'/(b-s)$.

Integrate \eqref{eq:matching-6} along a ray from emission. The integrating factor is $m$, since
$m_t=-b'(\tau)=m z_x$ at fixed label. Hence
\[
m(\tau,t) z_1(t,x(\tau,t))=
m(\tau,\tau)z_1(\tau,X(\tau))
+\int_\tau^t m(\tau,v) z_{xx}(v,x(\tau,v))\,dv .
\]
By \eqref{eq:matching-5}, for $0\le k\le2$,
\begin{equation}\label{eq:matching-8}
|\partial_x^k z_1|\le C l_\tau^{k+1}/D_\tau^{k+1}.
\end{equation}
Indeed the right side before division has label derivatives bounded by $C/D_\tau^{1+k}$, including
differentiation of the lower endpoint. These bounds extend to $t>t_*$ on rays emitted through
$t_*$. On $D_\tau\ge D_*$ the small parameter $\varepsilon l_\tau^2/D_\tau$ is at most $C/A$. In
particular $\varepsilon |z_1|\le b(\tau)/2$ for large $A$ by $b(\tau)\ge c/l_\tau$. Thus $Z$ is
positive and stays in the quadratic regime.

On $\Gamma\le x<R(t)+\delta/32$ set $W=\delta u+Z$ up to $t_*$. The right side is decoupled since
$u\le.03$. The absolute residual from \eqref{eq:matching-6} is at most $C\varepsilon^2
l_\tau^3/D_\tau^3$. Integrate first in $x$ with $dx=-m\,d\tau$, then use the remaining lifetime at
most $D_\tau$ on each ray. The cost is at most
\begin{equation}\label{eq:matching-9}
C\varepsilon^2\int_{D_*}^1 (1+\log(1/D))^2D^{-2}\,dD=O(\varepsilon).
\end{equation}

\subsubsection{Matching the outgoing trace}\label{sec:matching-2-1}

The boundary condition \eqref{eq:matching-7} is chosen by matching
the diffusive flux across the junction. There are three contributions.
The incident states shift the relative flux by $\eps Q_1$ and the
speed by $\eps S_1$. Sampling on $\Gamma$ instead of $X$ changes
the zeroth-order outgoing state by $\eps(K+y_1)z_x$ to first order.
Finally the layer stores a varying amount of the second conserved
quantity, giving the term $\eps b'M$. We check the balance below.

Use $\beta(t)=Z(t,\Gamma(t))$. By \eqref{eq:laplace-2}, $0\le\Gamma-X\le C\varepsilon l$. The
feeding label differs from $t$ by $O(\varepsilon l^2)$, so its $D_\tau$ is comparable to $D$ by
taking $A$ large. Taylor expansion gives
\begin{equation}\label{eq:matching-10}
\begin{aligned}
\beta &= b+\varepsilon[(K+y_1)z_x(t,X)+z_1(t,X)]
+O(\varepsilon^2 l^3/D^2),\\
Z_x(t,\Gamma)&=z_x(t,X)+O(\varepsilon l^2/D^2).
\end{aligned}
\end{equation}
To prove \eqref{eq:matching-4}, differentiate along the wall. At $X$, $b'=(s-b)z_x$. At $\Gamma$,
\eqref{eq:matching-6} gives
\[
\beta'=(Y'-Z)Z_x+\varepsilon z_{xx}
+\varepsilon^2 z_1(z_1)_x.
\]
Thus $|\beta'-b'|\le C(\varepsilon l/D^2+|Y'-s|/D)$. The integral is bounded by
\eqref{eq:laplace-2} and $\int |Y'-S|\,dt\le C\varepsilon$. In particular $\beta$ is bounded by
$C/l$, and by choosing $A$ large the correction is smaller than $b/2$.

At $\Gamma$ the only measure error is the difference of the scaled spatial derivatives. By
\eqref{eq:matching-3} its absolute size is
\begin{equation}\label{eq:matching-11}
\left|p(\beta)-S\beta-Q_L+
\varepsilon b'I(K;S,j,\beta)-\varepsilon Z_x(t,\Gamma)\right| .
\end{equation}
The term of order zero vanishes by $p(b)-sb=Q$. Equation \eqref{eq:matching-7} cancels the
first-order term by \eqref{eq:matching-10}, including the layer mass derivative. In detail the
coefficient is
\[
(b-s)[(K+y_1)z_x+z_1]-S_1b-Q_1+b'M-z_x=0
\]
at $X$. The remainder is bounded by $C(\varepsilon^2 l^2/D^2+\mu^{3/2}/l^2)$, where
$\mu=\varepsilon l^2/D$. For example the first remainder in \eqref{eq:matching-10} is multiplied
by $O(1/l)$ and the change of $I$ is $O(\varepsilon l/D)$. Both terms have integrals
$O(\varepsilon)$ through $t_*$. This proves \eqref{eq:matching-1} to this time.

\subsection{The final interval}\label{sec:matching-3}

We change the comparison at $t_*$. For $t_*\le t\le1$ use the scalar heat correction
$z_H(\theta,\xi)$ of the heat estimate (Section~\ref{sec:heat}) with
\[
\theta=(t-1)/\varepsilon,\qquad \xi=(x-\Gamma(t))/\varepsilon,\qquad
\rho=1-\mathcal L(0)/2
\]
in the speed parametrization. Use it in \emph{both} versions and take it zero for $\theta<-L^2$.
Its relative flux on the edge is $q_b-S z_H(\theta,0)$. In the layer now use the adjustable-flux
equation \eqref{eq:range-3}, with boundary value $\delta P(K)+z_H(\theta,0)$ and $Q_R=q_b-S
z_H(\theta,0)$. Keep the same coefficient cutoffs. The proof in
Sections~\ref{sec:range-5}--\ref{sec:range-6} gives an \emph{absolute} residual cost
$O(\varepsilon)$ here. Indeed \eqref{eq:laplace-4} controls $\int|Q_L-q_b|\,dt$ for both cases.
Moreover
\[
\int_{t_*}^1 |S|\,|z_H(\theta,0)|\,dt
+\int_{t_*}^1 |Y'|\int |(z_H)_\xi|\,d\xi\,dt=O(\varepsilon)
\]
since $|S|\le C/L$, $\int|Y'-S|\,dt\le C\varepsilon$ and the heat bounds are
$C/\sqrt{L+|\theta|}$. This also includes the cost of translating the heat correction in the
exterior. There is no derivative mismatch at $\Gamma$.

Retain the earlier outgoing comparison only on the earlier rays. More precisely take a smooth
cutoff $\chi$ equal to zero on $(-\infty,2]$ and one on $[3,\infty)$ with values in $[0,1]$, and
put
\[
Z_o(t,x)=\chi(D_\tau/D_*) Z(t,x),\qquad
W=\delta u+Z_o+z_H(\theta,\xi)
\quad(x\ge\Gamma).
\]
Set $Z_o=0$ wherever the retained rays do not reach. This expression uses only labels with
$D_\tau\ge2D_*$. Thus $Z_o$ vanishes near the join. In fact the ray with $D_\tau=2D_*$ is to the
right of $X(t)$ by at least $c D_*/L$ by \eqref{eq:matching-5}, whereas $|\Gamma-X|\le
C\varepsilon L$ by the wall estimate. Choose $A$ large. Only the outgoing part up to
$R(t)+\delta/32$ is used, so no far cutoff of the heat solution is needed.

The reset has $L^1$ cost $O(\varepsilon)$. In the layer the profiles are bounded on scaled width
$O(1)$ and have exponentially decaying differences on the left. The removed rays at $t_*$ occupy
length $O(D_*/L)$ and have size $O(1/L)$, by \eqref{eq:matching-5} and \eqref{eq:matching-8}. The
spatial variation of the reset itself is bounded, since these rays have derivative $O(1/D_*)$ and
the layer profiles have bounded variation.

In the cutoff band $2D_*\le D_\tau\le3D_*$ the size, spatial derivative and second derivative of
$Z_o$ are respectively $O(1/L),O(1/D_*),O(L/D_*^2)$. Its time derivative is $O(1/(L D_*))$, using
$\tau_t=b(\tau)/m$ at fixed $x$. Thus the band costs $O(D_*/L^2)=O(\varepsilon)$ in residual over
this interval. The uncut region still satisfies \eqref{eq:matching-9}. The remaining interaction
is the derivative of the product $Z_o z_H$, since the sum stays in the quadratic range. In
$0\le\xi\le L^2$ one has $|Z_o|\le C/L$ by \eqref{eq:matching-5}. Each retained ray there has
$D_\tau\le C\varepsilon L^3$ by integrating the lower bound for $m$. Outside, the heat derivatives
and values are exponentially small in $L^2$. Since $\sup|\partial_x Z_o|\le C/D_*$, the two
integrated interaction costs are bounded by
\[
C\varepsilon\int_{-L^2}^0
\left[\frac{1}{L\sqrt{L+|\theta|}}+
\frac{\varepsilon}{D_*}\left(1+\log_+\frac{L^2}{L+|\theta|}\right)\right]d\theta
=O(\varepsilon).
\]
This finishes \eqref{eq:matching-1}.

\subsection{Auxiliary bounds at a fixed time}\label{sec:matching-4}

The comparison is uniformly bounded, continuous in space, with $|W_x|\le C/\varepsilon$ off the
joins. The scaled gradient bound for $u$ and the two incoming solutions follows from their scalar
heat formulas. The estimates \eqref{eq:matching-5}, \eqref{eq:matching-8} and the heat bounds give
the claim in the outgoing region. On $x\ge\Gamma$ the relative comparison $W-\delta u$ is bounded
below by $-o(1)$ uniformly, since the regular part is nonnegative and the heat term is $O(1/\sqrt
L)$.

For later use the residual, including the spatial derivative jump but excluding the single time
reset, satisfies
\begin{equation}\label{eq:matching-12}
\sup_{t_b\le t\le1}\int |\mathcal R(W)(t,dx)|\le C.
\end{equation}
On the layer, $\varepsilon (|S'|+|j'|)\le C$ by the averaging formulas, $Y'$ is bounded, and the
scaled $W^{1,1}$ error for $u-P$ is bounded by the scalar variation. In \eqref{eq:matching-3} the
remaining parameter derivatives multiplied by $\varepsilon$ are bounded by \eqref{eq:matching-5},
\eqref{eq:matching-8}, \eqref{eq:matching-10} and the formula for $\beta'$. The scaled derivatives
at the join are bounded. In the final interval the scaled derivatives of the heat trace and flux
are bounded as well. On the left the derivative and weighted difference integrals of $J$ used in
Section~\ref{sec:matching-1} are bounded by its total variation. For the regular scalar correction
the slice cost is bounded by
\[
C\varepsilon^2\int_{D_*}^1 (1+\log(1/D))^2D^{-3}\,dD\le C .
\]
The final cutoff band has slice cost $O(L^{-2})$ and the heat terms above have bounded slice
costs, including motion at bounded speed. These bounds prove \eqref{eq:matching-12}.

\subsection{Variation of the comparison}\label{sec:matching-5}

Take $3/4\le t\le1$. Let $R_0$ be any point a fixed small distance to the left of $R(t)$ such that
$R_0-X(t)$ and $-R_0$ are both bounded below by fixed positive constants. Then
\begin{equation}\label{eq:matching-13}
\operatorname{TV}(W(t);x\le R_0)=
\frac{B}{2\pi}\log\big(1+\min\{\log(1/(1-t)),L\}\big)+O(1),
\end{equation}
interpreting the first logarithm inside the minimum as infinite at $t=1$.

Indeed the entire part up to $\Gamma$ has bounded variation by the incoming monotonicity, bounded
scaled layer profiles and the fixed exterior. On the right $\delta u$ has bounded variation, and
so does the heat term. The total variation contribution of $\varepsilon z_1$ is at most
\[
C\varepsilon\int_{D_*}^1 (1+\log(1/D))D^{-2}\,dD\le C,
\]
by \eqref{eq:matching-8} and $dx=-m\,d\tau$. The final cutoff band has bounded variation. On the
remaining rays the variation of $z$ equals that of $b$ in its label. The endpoint at $R_0$ stays
away from label one by the fixed distance assumption. For $t\le t_*$ the other endpoint has
$D_\tau\asymp D$ by the estimate before \eqref{eq:matching-10}. For $t\ge t_*$ the uncut part ends
at $D_\tau=3D_*$. The integral of $|db|$ up to either endpoint is $(B/(2\pi))\log l_\tau+O(1)$ by
the inviscid calculation (Section~\ref{sec:system-4}). Since $\log(1/D_*)=L-2\log L-\log A$, this
proves \eqref{eq:matching-13} uniformly.

\section{Variation up to the singular time}\label{sec:approach}

\begin{proposition}[Approach to the singular time]\label{prop:approach}
For either smooth datum of Section~\ref{sec:system}, the unforced solutions satisfy,
\emph{uniformly for $3/4\le t\le1$},
\begin{equation}\label{eq:approach-1}
\operatorname{TV}_x U^\varepsilon(t)
=\frac{B}{2\pi}
\log\left(1+\min\left\{\log\frac1{1-t},\log\frac1\varepsilon\right\}\right)+O(1),
\qquad \varepsilon\downarrow0 .
\end{equation}
\end{proposition}

The spatial version (Section~\ref{sec:approach-5}) also resolves the variation outside a shrinking
interval at the shock. At the first singular time itself \eqref{eq:approach-1} gives
\[
\boxed{\displaystyle
\operatorname{TV}_x U^\varepsilon(1)
=\frac{B}{2\pi}\log\log(1/\varepsilon)+O(1).}
\]

We prove a local comparison in the spatial variation seminorm. The input expansions
(Section~\ref{sec:laplace}) determine the first correction to the flux entering the layer. The
matched comparison (Section~\ref{sec:matching}) includes the derivative of mass stored in the
layer and the first diffusion correction along the outgoing characteristics. Its integrated
absolute residual is $O(\varepsilon)$. Near the final time the half-line heat term accounts for a
signed flux of order $\varepsilon/(1-t)$ on intermediate scales. An uncorrected residual of this
size could itself cost unbounded variation after differentiation at the viscous scale.

\subsection{Geometry and the outgoing field}\label{sec:approach-1}

Write $u=u^\varepsilon$, $w=w^\varepsilon$ and $z=w-\delta u$ for the \emph{actual} viscous
solution in this section. We use the uniform range bound (Section~\ref{sec:range}) and the moving
center estimates (Section~\ref{sec:inputs}). Put
\[
t_b=1/4,\qquad \Gamma=Y+K\varepsilon,\qquad
R(t)=X(t_b)-\delta(t-t_b)/10+N\varepsilon .
\]
We choose the fixed $N$ below. On $x\ge\Gamma(t)$ the coefficient is on its right plateau, so
\begin{equation}\label{eq:approach-2}
z_t+p(z)_x=\varepsilon z_{xx}.
\end{equation}
We have $|p'|\le1/4$ and $p''\ge c>0$ on the bounded range used here. Throughout $[1/8,t_b]$ the
same equation holds on $x\ge X(t)+C\eps$ by Section~\ref{sec:range-4}. The early center $X$ and
the later $Y$ differ by $O(\varepsilon)$ at $t_b$, and both have uniformly bounded speeds.

Two consequences suffice. First there is a constant $C_0$ such that
\begin{equation}\label{eq:approach-3}
z_x(t,x)\le \frac{C_0}{\min\{x-\Gamma(t),1\}}
\quad (t_b\le t\le1,\ x-\Gamma(t)\ge C_0\varepsilon).
\end{equation}
For details put $d=\min\{x-\Gamma(t),1\}$. A backward rectangle of spatial radius $a d$ and time
length $a d$, with small fixed $a$, lies on the right plateau by the speed bounds. In it $v=z_x$
solves
\[
v_t+p'(z)v_x+p''(z)v^2=\varepsilon v_{xx}.
\]
With $s$ elapsed time from the bottom, and $d_\pm$ the distances to its vertical sides, use the
positive supersolution
\[
C\left(s^{-1}+\sum_\pm (d_\pm^{-1}+\varepsilon d_\pm^{-2})\right).
\]
Its quadratic term dominates its negative time derivative, drift and second derivative for $C$
large depending only on the coefficient bounds. Comparison and $d\gtrsim\varepsilon$ give
\eqref{eq:approach-3}.

Second, for some fixed $C_1$,
\begin{equation}\label{eq:approach-4}
z(t,x)\ge -2d_*,\qquad d_*=\delta/100,\qquad
x\ge\Gamma(t)+C_1\varepsilon,\quad t_b\le t\le1.
\end{equation}
Indeed, on $x\ge\Gamma$ the lower comparison in Section~\ref{sec:range-5}, minus $\delta u$, is
bounded below by $-d_*-o(1)$, since the heat term tends to zero in sup norm. Its integrated excess
over $z$ is $O(\varepsilon)$ on each slice. If \eqref{eq:approach-4} failed, \eqref{eq:approach-3}
would keep $z$ below $-3d_*/2$ on an interval to its right of length at least $c
d_*\min(x-\Gamma,1)$. This contradicts the integrated estimate for large $C_1$.

Choose $N$ so that $R(t)\ge\Gamma(t)+C_1\varepsilon$ on $[t_b,1]$. Up to $1/2$ use
$Y-X=O(\varepsilon)$ and $X'=-\delta$. After $1/2$ use $X\le-\delta/2$. For $3/4\le t\le1$ we have
$R-X\ge\delta/7$ for small viscosity.

\subsection{A localized $L^1$ estimate}\label{sec:approach-2}

Let $W$ be the matched comparison (Section~\ref{sec:matching}) on $x<R(t)+\delta/32$. We claim
\begin{equation}\label{eq:approach-5}
\sup_{t_b\le t\le1}\int_{x<R(t)}|w-W|\,dx\le C\varepsilon .
\end{equation}
At $t_b$ both comparisons of the uniform range proof agree in $L^1$ up to $O(\varepsilon)$ on
$x<R(t_b)$. Indeed, on the left they have the same exterior and input, the deviations inside the
shock layer decay exponentially on the scaled left, and the remaining interval to $R(t_b)$ has
length $O(\varepsilon)$. The new $W$ has the same properties. One-sided contraction for those
original comparisons gives \eqref{eq:approach-5} at $t_b$. This step avoids estimating the
trailing errors of the initial formation in the entire outgoing half-line.

Set $e=w-W$, and let $a(t,x)$ be the divided difference of $g(u,\cdot)$ between $w$ and $W$. The
scalar sign inequality gives
\[
\partial_t |e|+\partial_x(a|e|)\le\varepsilon\partial_{xx}|e|+|\mathcal R(W)|.
\]
The residual includes the time reset. In the band $R(t)\le x<R(t)+\delta/32$ both states are on
the scalar outgoing side. Here \eqref{eq:approach-4} and the lower bound for $W-\delta u$ in
Section~\ref{sec:matching-4} show that $a\ge-2d_*$, by convexity of $p$ and $p'(z)=z$ near zero.

Test the inequality with $\phi=\exp(-\lambda(x-R(t))_+/\varepsilon)$, cut off smoothly to zero
between distances $\delta/64$ and $\delta/32$ on the right. Take $0<\lambda<\delta/10-2d_*$. In
the decreasing exponential region the adjoint operator has value
\[
\phi_t+a\phi_x+\varepsilon\phi_{xx}
=\frac{\lambda}{\varepsilon}(R'-a+\lambda)\phi\le0 .
\]
The corner at $R$ adds a nonpositive measure and the cutoff costs exponentially little, since the
states are bounded. The initial extra weight has mass $O(\varepsilon)$. By \eqref{eq:matching-1}
this proves \eqref{eq:approach-5}.

\subsection{From integrated error to variation}\label{sec:approach-3}

The key to estimating derivatives is that the accuracy $\eps$ in \eqref{eq:approach-5} equals
the length scale on which the parabolic operator has bounded
coefficients after rescaling. We use the residual bound on each
slice in addition to its time integral.

For $3/4\le t\le1$ put $R_0(t)=R(t)-\delta/32$. Then
\begin{equation}\label{eq:approach-6}
\int_{x\le R_0(t)} |\partial_x(w-W)(t,x)|\,dx\le C .
\end{equation}
Use the time interval $[t-\varepsilon,t]$ and a fixed spatial cutoff $\chi$ equal to one through
$R_0(t)$ and zero from $R(t)-\delta/64$ on. Its support stays inside the controlled half-line
since $R$ decreases. The product $E=\chi e$ solves
\[
E_t+(a E)_x=\varepsilon E_{xx}+f.
\]
Here $\|E\|_1=O(\varepsilon)$, $|a|\le C$ and $|a_x|\le C/\varepsilon$ a.e.\ by the scaled
gradient bounds for the true fields and $W$. The spatial measure norm of $f$ is bounded uniformly
on each ordinary slice. Indeed \eqref{eq:matching-12} handles the residual. The cutoff commutator
is $a\chi'e-\varepsilon \chi''e-2\varepsilon\chi'e_x$ on a fixed width, with bounded size. Any
reset contributes in addition an instantaneous function with bounded spatial variation, by
Section~\ref{sec:matching-3}.

Scale space and time by $\varepsilon$ so the time interval has length one. The scaled $L^1$ norm
of $E$ is bounded, and the scaled drift and its spatial derivative are bounded. The forcing has
bounded scaled spatial measure norm per unit scaled time. The spatial variation of the reset is
invariant under scaling. With $G(s)$ the scaled spatial $L^1$ derivative norm at elapsed time $s$,
differentiating the heat formula in nondivergence form gives
\[
G(s)\le C(1+s^{-1/2})+
C\int_0^s (s-r)^{-1/2}G(r)\,dr .
\]
Here the derivative of the heat kernel handles the measure forcing, and for a reset use
contraction of its derivative measure under heat evolution. Iteration twice and the ordinary
integral Gronwall inequality give $G(1)\le C$, proving \eqref{eq:approach-6}.

\subsection{The remaining half-line}\label{sec:approach-4}

We have $\operatorname{TV}(w(t);x\ge R_0(t))=O(1)$ uniformly on $[3/4,1]$. The part from $R_0$ to
any fixed large constant follows from \eqref{eq:approach-3} by integrating the positive
derivative, using the sup bound for the negative part and adding the variation of $\delta u$. For
completeness the following argument controls the whole tail.

The scalar drift-diffusion equation for $w$ has bounded drift $(g(u,w)-g(u,0))/w$ with the
quotient continued at zero, and its source is bounded by $C|u_x|$. Exponential testing of the
absolute-value inequalities for $u_x$ and then $w$ gives
\[
\int_{x>M}(|w|+|u_x|)\,dx\le C e^{-c/\varepsilon}
\]
for $M$ fixed sufficiently large throughout the slab. Indeed the weight $e^{x/\varepsilon}$ grows
in the estimate at most by the factor $\exp(C(t+h)/\varepsilon)$, and both initial supports are
fixed. Cut $w$ off to the right of $M$, keeping it unchanged beyond $M+1$. In the last time window
of length $\varepsilon$ apply the scaled heat estimate of Section~\ref{sec:approach-3} to this
cutoff. The drift has scaled derivative bounded by the true gradient bounds, and the cutoff costs
bounded spatial $L^1$ forcing since $\varepsilon |w_x|\le C$. This bounds its variation. All
exponential tests can first be done with bounded increasing approximations to the weight.

Finally $\operatorname{TV}(u^\varepsilon(t))\le\operatorname{TV}(u_0)$. By the triangle inequality
for total variation, \eqref{eq:approach-6} and the exterior bound change the variation of the
comparison on $x\le R_0$ by at most a bounded amount in passing to the true vector solution.
Formula \eqref{eq:matching-13} yields \eqref{eq:approach-1}.

\subsection{Spatial distribution of the variation}\label{sec:approach-5}

There is a uniform spatial version of \eqref{eq:approach-1}. For $3/4\le t\le1$, $0\le r\le1$ put
$d=\max\{1-t,\varepsilon,r\}$. Then
\begin{equation}\label{eq:approach-7}
\boxed{\displaystyle
|D_x U^\varepsilon(t)|\big([X(t)+r,\infty)\big)
=\frac B{2\pi}\log\big(1+\log(1/d)\big)+O(1).}
\end{equation}
At $t=1$ and $r=\exp(-L^\alpha)$, $L=\log(1/\varepsilon)$, $0<\alpha<1$, this is
$\alpha(B/(2\pi))\log L+O(1)$. The part between $X(1)$ and $X(1)+r$ carries the complementary
fraction. In particular the variation measures divided by $\log L$ converge weakly to
$(B/(2\pi))\delta_{X(1)}$.

To prove \eqref{eq:approach-7}, retain the uncut regular rays in $[\Gamma,R_0]$ of
Section~\ref{sec:matching-5}. Let $\nu_t$ be the pushforward of $|b'(\tau)|\,d\tau$ on these
labels under $\tau\mapsto x(\tau,t)$. Then
\[
\big\| |D_x U^\varepsilon(t)|-\nu_t\big\|_{\mathcal M(\mathbb R)}\le C .
\]
Indeed \eqref{eq:approach-6} and the bounded variation costs in
Sections~\ref{sec:approach-3}--\ref{sec:approach-4} and~\ref{sec:matching-5} bound the integral of
the absolute difference of densities. In particular the error is uniform over all Borel sets.

For sufficiently small fixed $r_0>0$ and $0\le r\le r_0$, the rightmost retained ray lies beyond
$X(t)+r$. Write $D_0$ for the value of $D_\tau=1-\tau$ at the leftmost retained ray before
restricting by $r$. By the endpoint estimates for \eqref{eq:matching-13} in
Section~\ref{sec:matching-5},
\[
D_0\asymp\max\{1-t,A\varepsilon L^2\}.
\]
For any retained ray,
\[
x(\tau,t)-X(t)=\int_\tau^t m(v,t)\,dv
\asymp \frac{t-\tau}{1+\log(1/D_\tau)}.
\]
The lower bound follows by integrating over the first half, where $1-v\ge D_\tau/2$. Write $D_r$
for the new endpoint after restriction. Then
\[
c\max\{D_0,r\}\le D_r\le C\max\{D_0,r(1+\log(1/r))\},
\]
with the last product taken as zero at $r=0$. Indeed either the endpoint stays fixed or its
distance equals $r$, in which case $D_r=1-t+O(r(1+\log(1/D_r)))$. Hence
$1+\log(1/D_r)\asymp1+\log(1/d)$. Integrating $|b'|$ as in \eqref{eq:matching-13} gives
\eqref{eq:approach-7}. For $r\ge r_0$ monotonicity gives the uniform bound. The weak limit follows
from \eqref{eq:approach-1} and \eqref{eq:approach-7} at zero and fixed positive radii.

\section{Continuation across the focus}\label{sec:transition}

For the two-sided variation law (Section~\ref{sec:recovery}) we continue the matched comparison
(Section~\ref{sec:matching}) beyond time one. Use the same notation, including $D_*=A\varepsilon
L^2$, $t_*=1-D_*$ and $\Gamma=Y+K\varepsilon$. In the basic example put $t_0=1+D_*$. In the
strict-jump variant put $t_0=1+.35\varepsilon L$. We treat $[t_*,t_0]$ here. The outgoing
Dirichlet problem (Section~\ref{sec:boundary}) takes over at $t_0$.

\begin{proposition}[Passage through the critical interval]\label{prop:transition}
In both cases the estimates \eqref{eq:matching-1}, \eqref{eq:matching-12} and the spatial
regularity bounds of the matched comparison hold up to $t_0$, with resets of $L^1$ size
$O(\varepsilon)$ and bounded spatial variation. Write $Z_o$ for the cut-off regular part on the
right from Section~\ref{sec:matching-3}. The full relative comparison on $x\ge\Gamma$ has the form
$Z_o+z_H$ and satisfies
\begin{equation}\label{eq:transition-1}
\operatorname{TV}_x(Z_o+z_H)\le (B/(2\pi))\log L+O(1).
\end{equation}
For later initial data extend $Z_o$ by $B$ beyond the ray from $1/8$, where the regular formula is
already constant. At $t_0$ the relative comparison is nonnegative in both cases.
\end{proposition}

\subsection{Retained rays}\label{sec:transition-1}

The rays with $D_\tau\ge2D_*$ still have $m\asymp1/l_\tau$ and satisfy
\eqref{eq:matching-5}--\eqref{eq:matching-9} of the matched comparison with the same orders
through $t_0$. Indeed $t-\tau\le3D_\tau/2$, and $D_\tau b'(\tau)\le b(\tau)/3$. The cutoff stays
to the right of $\Gamma$ by at least $c_1 D_*/L$ for large $A$. In the basic case the ray from
$1-2D_*$ starts at distance $(2\delta+o(1))D_*/L$ to the right of $X(1)$, whereas
$X(t_0)-X(1)\le(\delta+o(1))D_*/L$. These estimates follow by integrating
\eqref{eq:system-2}--\eqref{eq:system-3}, or scaling the time increments by $D_*$. In the variant
the latter displacement is $O(\varepsilon L)$. The wall correction $|\Gamma-X|$ is at most
$C\varepsilon L$ in either case.

The residual and variation estimates of the cutoff band therefore persist on the longer interval.
For $0\le\xi=(x-\Gamma)/\varepsilon\le L^2$ one still has $|Z_o|\le C/L$, since $D_\tau\le
C\varepsilon L^3$ for every retained ray there by the lower bound for $m$ on the retained labels.
Globally $|\partial_x Z_o|\le C/D_*$. The regular part gives \eqref{eq:transition-1} by the label
integral through $D_\tau=3D_*$.

\subsection{Basic example}\label{sec:transition-2}

Take exactly the same heat correction (Section~\ref{sec:heat}) as before, now through scaled time
$\theta=(t-1)/\varepsilon=L^2$. Then remove it. This reset costs $O(\varepsilon)$ by
\eqref{eq:heat-1}. Switch the adjustable layer at the same time to right trace and flux zero.

Over $[t_*,t_0]$ we have $|S|\le C/L$ and
\begin{equation}\label{eq:transition-2}
\int_{t_*}^{t_0}|Q_L-q_b(\theta)|\,dt\le C\varepsilon,
\end{equation}
with $q_b$ continued by zero outside the heat interval. The proof of \eqref{eq:laplace-4} works on
both sides here. In the central interval $j=\mathcal L(0)+O(1/L)$ in speed notation. On
intermediate scales $Q=O(1/L^2)$ and the signed term after one is $-2\rho/\theta$ by the
intermediate estimate (Section~\ref{sec:inputs-2-3}). Thus the same absolute estimates for layer,
product and translation in the matched comparison apply. The heat term has bounded variation and
vanishes from the comparison before $t_0$.

\subsection{Strict-jump variant}\label{sec:transition-3}

Here we use a monotone prescribed flux throughout $[t_*,t_0]$. Before one this is an alternative
choice of the heat correction in Section~\ref{sec:matching-3}, with the same estimates. By the
central estimates (Section~\ref{sec:inputs-2-2}) and the pre-focus estimates,
\[
|S|\le C/L\quad(t_*\le t\le t_0).
\]
At and after $t_0$ the second input has crossed its extra segment at the wall. In particular for
some fixed $\kappa>0$,
\begin{equation}\label{eq:transition-3}
Q_L\ge\kappa\qquad(t_0\le t\le5/4).
\end{equation}
Indeed in the central interval $j\ge\mathcal L(c)-O(1/L)$ and $S\le c+O(1/L)$ with $c=\delta/4$,
so $Q_L\ge3c^2/2-O(1/L)$. On intermediate and larger scales use the corresponding input estimates
and $Q=3s^2/2\ge3c^2/2$.

We need $j'\ge-C\varepsilon$. For $M=2+J-\delta$ and its extended initial velocity $M_0$, the
thermal averages give
\[
M_x=E M_0'-\operatorname{Var}(M_0)/(2\varepsilon),\qquad
\varepsilon M_{xx}=\varepsilon E M_0''-\tfrac32\operatorname{Cov}(M_0',M_0)
+\frac{E[(M_0-M)^3]}{4\varepsilon}.
\]
These follow by translating the integration variable with $x$. Since $M_0'\le0$ and the range has
length $O(\delta^2)$, the last two terms together have magnitude at most $C\delta^2 |M_x|$. Now
average $(Y'-M)M_x+\varepsilon M_{xx}$ and use $M-Y'\ge1/2$.

Choose a nonnegative nondecreasing Lipschitz function $q$ of scaled time as follows.

\begin{itemize}
\item For $\theta\le0$ take $2\rho/(L-\theta)$ multiplied by a smooth increasing cutoff from zero
to one on $[-L^2,-L^2+1]$.
\item For $1\le\theta\le .35L$ take the maximum of $q(0)$ and $G(j(t))+C\varepsilon(t-1)$, with
$C$ large by the derivative bound. Join linearly on $[0,1]$.

\end{itemize}
Then $q=O(\delta^2)$ for small viscosity and $|q'|\le C$ by the averaging formulas. We have
\begin{equation}\label{eq:transition-4}
\int_{t_*}^{t_0}|Q_L-q(\theta)|\,dt\le C\varepsilon .
\end{equation}
Before one the difference between $q_b$ and this new flux has bounded integral in scaled time.
Indeed on $L\le|\theta|\le L^2/2$ the difference is $O(L/|\theta|^2)$, and on the other two parts
the integrals are bounded separately. Use the pre-focus estimate (Section~\ref{sec:laplace-2}) for
$Q_L$. Afterwards $G(j(1))=O(1/L)$ and $G(j(t))\ge-C/L$ by the derivative bound. The maximum and
the $Sj$ term therefore cost $O(1/L)$ pointwise outside the unit join.

\subsubsection{Heat solution for the new flux}\label{sec:transition-3-1}

Take $h(\theta)=\exp(\tfrac12\int_{-\infty}^\theta q)$ as heat boundary value. As in the heat
formula (Section~\ref{sec:heat}), use $z_H=-2\partial_\xi\log Z$ where $Z$ has past value one.
Write $z=z_H$. Then
\[
z_\theta+(z^2/2)_\xi=z_{\xi\xi},\qquad
(z^2/2-z_\xi)(\theta,0)=q(\theta).
\]
One has
\begin{equation}\label{eq:transition-5}
0\le z\le\sqrt{2q(\theta)},\quad z_\theta\ge0,\quad
-q\le z_\xi\le0,\qquad \int_0^\infty z\,d\xi=\int_{-\infty}^\theta q(v)\,dv.
\end{equation}
Indeed scalar contraction for the positive part on the half-line orders solutions with ordered
input fluxes. The only boundary term is the signed difference of those fluxes on the positive set.
Compare with zero, with a constant of flux $q(\theta)$ up to that time, and with a forward time
translate. Thus $z_\xi(\theta,0)\le0$, and the derivative equation and maximum principle give
$z_\xi\le0$. Integrating the equation from $\xi$ to infinity and using $z_\theta\ge0$ gives the
lower derivative bound. Integrability and decay for fixed $L$ follow from the heat formula with
boundary data constant in the distant past. The trace has bounded variation. It is uniformly
Lipschitz in scaled time as well. In the Poisson integral for $Z_\xi$ and $Z_{\theta\xi}$ subtract
respectively $h(\theta)$ and $h'(\theta)$. The differences at delay $v$ are bounded by $C
h(\theta)\min(v,1)$ by monotonicity of $h$ and the bounds on $q,q'$. Integration against $C
v^{-3/2}$ gives the result after division by $h(\theta)$.

Use the adjustable layer with boundary trace $z(\theta,0)$ and flux $q-Sz(\theta,0)$. This matches
scaled derivatives exactly at the junction. Its absolute error costs $O(\varepsilon)$ by
\eqref{eq:transition-4}, bounded parameter variation and
\[
\int_{-L^2}^{.35L} \sqrt{q(\theta)}\,d\theta=O(L).
\]
The same estimate controls translation of the heat solution since $|S|\le C/L$ and $\int
|Y'-S|\,dt=O(\varepsilon)$. For the interaction with $Z_o$ write $m_H(\theta)=\int z\,d\xi$. By
\eqref{eq:transition-5},
\[
\int_{-L^2}^{.35L} m_H(\theta)\,d\theta=O(L^2).
\]
In fact the mass up to zero is bounded by $C(1+\log_+(L^2/(L+|\theta|)))$, and later by $CL$. The
scaled spatial integral of $|\partial_\xi(Z_o z)|$ is bounded by
\[
C\left(\frac{\sqrt q}{L}+\frac{m_H}{L^2}
+\frac{\varepsilon}{D_*}m_H\right).
\]
For the middle term use $\int_{L^2}^\infty |z_\xi|=z(\theta,L^2)\le m_H/L^2$. The displayed bound
is uniformly bounded with bounded integral in scaled time. This proves the required residual and
slice bounds. At $t_0$ keep the full nonnegative exterior, including the heat term.

\section{The outgoing boundary after the focus}\label{sec:boundary}

We complete the comparison for the variation law after time one (Section~\ref{sec:recovery}).
Start from the two exteriors at $t_0$ in the transition proof (Section~\ref{sec:transition}). On
$t_0\le t\le5/4$, $x\ge\Gamma(t)=Y(t)+K\varepsilon$, use
\[
W=\delta u^\varepsilon+Z,\qquad Z_t+ZZ_x=\varepsilon Z_{xx},\qquad
Z(t,\Gamma(t))=\beta(t).
\]
Here $Z$ denotes the scalar viscous solution. It starts from the previous nonnegative relative
comparison, extended by $B$ at the far right as specified there. Switch the initial value smoothly
to the new constant trace $\beta(t_0)$ within $\varepsilon$ of the boundary. This costs
$O(\varepsilon)$ in $L^1$ and bounded variation. Below we choose $\beta$ and a slope $-a$ so that
\begin{equation}\label{eq:boundary-1}
\begin{aligned}
&0\le \beta\le C\delta,\qquad
\int |\beta'|\,dt+\varepsilon\|\beta'\|_\infty\le C,\\
&\int |\beta^2/2-S\beta+\varepsilon a-Q_L|\,dt
+\varepsilon\int |Z_x(t,\Gamma)+a|\,dt\le C\varepsilon.
\end{aligned}
\end{equation}
Both integrands in the second line, with their displayed prefactors, are bounded. We also have
\begin{equation}\label{eq:boundary-2}
\int (Y'-\beta)_+\,dt\le C\varepsilon.
\end{equation}

In the layer use the constant-flux profile \eqref{eq:matching-2} with trace $\beta$, without a
mass correction. Its parameter variation is now bounded. The derivative mismatch has size
$|\beta^2/2-S\beta-Q_L-\varepsilon Z_x(t,\Gamma)|$. Thus \eqref{eq:boundary-1} proves the absolute
residual and slice bounds \eqref{eq:matching-1}, \eqref{eq:matching-12} for the continuation. The
layer reset at $t_0$ has $L^1$ size $O(\varepsilon)$ and bounded variation by the exponential left
tails.

For the scalar Dirichlet problem the maximum principle gives $0\le Z\le C\delta$ so the flux is
quadratic. In scaled coordinates $(t/\varepsilon,(x-\Gamma)/\varepsilon)$ its drift is bounded and
the boundary data are uniformly Lipschitz. In particular $\varepsilon|Z_x|\le C$. To see this,
subtract the boundary value. The Dirichlet heat operator on the half-line is given by odd
reflection, so its spatial derivative has sup norm operator bound $C/\sqrt{t}$ in scaled time and
preserves a Lipschitz bound for zero boundary values. The drift term is bounded by a constant
times the scaled gradient, and the subtracted time derivative is bounded. The heat integral
equation gives local existence by contraction in the norm of the function and its first derivative
on short intervals. The length-one gradient estimate in Section~\ref{sec:range-1} then applies up
to the boundary, starting with the scaled Lipschitz bound at $t_0$. These bounds allow
continuation. All differentiated boundary formulas below can be used at positive elapsed times,
with the initial endpoint reached by continuity or smooth approximation.

\subsection{Strict-jump variant}\label{sec:boundary-1}

Set
\[
a=0,\qquad \beta=S+\sqrt{S^2+2Q_L}.
\]
By \eqref{eq:transition-3}, $\beta/2-S\ge \kappa_1>0$ and $\beta=O(\delta)$. The input variation
and scaled derivative bounds give the first line of \eqref{eq:boundary-1}. The estimate $\int
|Y'-S|\,dt\le C\varepsilon$ gives \eqref{eq:boundary-2}.

Compare $Z$ with the constant-in-space function $\beta(t)$. In $r=x-\Gamma(t)\ge0$ the drift of
the difference is $(Z+\beta)/2-Y'$. Test the scalar absolute-value inequality with $e^{-\lambda
r/\varepsilon}$ for fixed $0<\lambda<\kappa_1$. The zero boundary difference gives the favorable
term $\varepsilon |Z_x(t,\Gamma)|$ on the left. Indeed the inward derivative of the absolute
difference at zero is the absolute derivative. Equivalently integrate first from a positive lower
endpoint and send it to zero. The adjoint operator on the weight is at most $\lambda
|Y'-S|/\varepsilon$ times the weight by nonnegativity of $Z$. Its space-time cost is
$O(\varepsilon)$ by the weight mass and the integrated speed estimate. The initial term and the
forcing $\beta'$ cost $O(\varepsilon)$ by the same mass bound. This proves \eqref{eq:boundary-1}.

\subsection{Basic example}\label{sec:boundary-2}

Use $D=t-1$, $l=1+\log(1/D)$, $s=\delta/l$, $b=3s$, $Q=3s^2/2$. The estimates
\eqref{eq:laplace-1}--\eqref{eq:laplace-3} hold here with these time functions. Indeed
$m_i'\asymp1/(Dl^2)$, $|\partial_t^n m_i|\le C_n/(D^n l^2)$ for $n\ge1$ by
\eqref{eq:system-3}--\eqref{eq:system-4}. The arriving feet still decrease and the slope
separation outside the local foot interval follows from the same arrival identity. All the local
moment estimates use $|\tau-t|\le D/2$ and apply unchanged.

Write $\widehat S=s+\varepsilon S_1$, $\widehat Q=Q+\varepsilon Q_1$. In particular
\begin{equation}\label{eq:boundary-3}
\int (|Y'-\widehat S|+|S-\widehat S|+|Q_L-\widehat Q|)\,dt\le C\varepsilon.
\end{equation}
Take
\begin{equation}\label{eq:boundary-4}
a=\frac{b'}{b-s},\qquad
\beta=\widehat S+\sqrt{\widehat S^2+2(\widehat Q-\varepsilon a)}.
\end{equation}
Here $-a$ is the inviscid outgoing slope at the boundary. Since $\varepsilon l^2/D\le C/A$, the
square root is comparable to $s$ and
\begin{equation}\label{eq:boundary-5}
|a|+D|a'|\le C/(Dl),\qquad
|\beta-b|+D|\beta'-b'|\le C\varepsilon l/D .
\end{equation}
For the second bound factor $s^2$ out of the radicand and use \eqref{eq:laplace-3}. Thus
$\beta/2-\widehat S\ge c_1 s$ for large $A$, giving \eqref{eq:boundary-2} by
\eqref{eq:boundary-3}. Equation \eqref{eq:boundary-5} proves the trace bounds in
\eqref{eq:boundary-1}. The first integral in the second line of \eqref{eq:boundary-1} is bounded
by \eqref{eq:boundary-3}--\eqref{eq:boundary-4}. It remains to prove
\begin{equation}\label{eq:boundary-6}
\varepsilon\int |Z_x(t,\Gamma)+a|\,dt=O(\varepsilon).
\end{equation}

\subsubsection{Size near the boundary}\label{sec:boundary-2-1}

For $0\le r=x-\Gamma(t)\le sD$ one has $Z(t,x)\le Cs$. Indeed the initial exterior at $t_0$ is bounded by
\[
C/L+C\omega((x-X(1))_+),\qquad
\omega(v)=(1+\log_+(1/v))^{-1},\quad\omega(0)=0.
\]
On retained labels $x-X(1)\ge c D_\tau/l_\tau$ from the emission formula, and $|Z_o|\le C/l_\tau$
there. The initial adjustment is $O(1/L)$. Evolve this increasing majorant by the whole-line heat
equation and add $\sup_{t_0\le v\le t}\beta(v)$, fixing the final time $t$ in the comparison. The
result is a supersolution by nonnegativity and spatial monotonicity. In the stated region
$x-X(1)\le CsD$ by the shift bound $|\Gamma-X|\le C\varepsilon L$, and the heat width is at most
$C\sqrt{\varepsilon D}\le CsD$. The Gaussian average of $\omega$ is $O(1/l)$, for instance by
splitting at $C\sqrt D$ for small $D$. Also the trace supremum is $O(s)$ by \eqref{eq:boundary-5}.

\subsubsection{Weighted derivative estimate}\label{sec:boundary-2-2}

On $0\le r\le w=\eta sD$ take $H(t,r)=\beta(t)-a(t)r$ for a sufficiently small fixed $\eta>0$.
Then $H/2-\widehat S\ge c_2s$ by \eqref{eq:boundary-5}. Its residual in the moving coordinate
satisfies
\[
\begin{aligned}
H_t+(H-Y')H_r-\varepsilon H_{rr}
&=\beta'-a'r-a(\beta-s)+a^2r+a(Y'-s),\\
|\mathcal R(H)|&\le C\left(\varepsilon l/D^2+r/(D^2 l)+|Y'-s|/(Dl)\right).
\end{aligned}
\]
Test the absolute difference with $Z$ by
\[
\phi=e^{-\lambda s r/\varepsilon}\chi(r/w)
\]
where $0<\lambda<c_2/2$ and $\chi$ is a smooth decreasing cutoff equal to one through $1/2$ and
zero from one. The boundary term is the left side of \eqref{eq:boundary-6}. The initial term costs
$Cs\varepsilon/s=O(\varepsilon)$. The weighted residual costs at most
\[
C\int_{D_*}^{1/4}
\left(\frac{\varepsilon^2 l^2}{D^2}+
\frac{\varepsilon |Y'-s|}{D}\right)dD=O(\varepsilon)
\]
by \eqref{eq:boundary-3} and $|\widehat S-s|\le C\varepsilon/D$.

For the adjoint drift $(Z+H)/2-Y'$ the replacement of $Y'$ by $\widehat S$ costs $O(\varepsilon)$
by \eqref{eq:boundary-3}, bounded states and $\int|\phi_r|\,dr=1$. After replacement the drift is
at least $c_2s$ and at most $Cs$. Thus the uncut exponential gives a nonpositive term, using
$s'\ge0$. On the cutoff band $w'/w=O(1/D)$ and $\varepsilon/w^2\le C/D$. The spatial integral of
all cutoff errors against $|Z-H|$ is bounded by
\[
C s^2 e^{-c_3s^2D/\varepsilon}
\]
since $|Z-H|\le Cs$ and $w\asymp sD$. This integrates to $O(\varepsilon)$ by $(s^2D)'\ge s^2$.
This proves \eqref{eq:boundary-6} and finishes \eqref{eq:boundary-1}.

\subsection{Variation inequalities}\label{sec:boundary-3}

Let $v=Z_x$. We have
\begin{equation}\label{eq:boundary-7}
\begin{aligned}
\int_\Gamma^\infty |v(t,x)|\,dx &\le (B/(2\pi))\log L+C,\\
\int_\Gamma^\infty (v(t,x)-k(t))_+\,dx&\le C,\qquad
k(t)=\frac1{t-t_0+c_0\varepsilon}.
\end{aligned}
\end{equation}
Take $c_0>0$ small enough that $v(t_0)\le k(t_0)$. The equation $v_t+(Zv)_x=\varepsilon v_{xx}$
and the boundary identity
\[
(\beta-Y')v-\varepsilon v_x=-\beta'
\]
give the first estimate by absolute-value contraction and \eqref{eq:transition-1}. For the second use
\[
(v-k)_t+(Z(v-k))_x=\varepsilon(v-k)_{xx}-k(v-k).
\]
The incoming flux in the positive-part estimate is at most $|\beta'|+k(Y'-\beta)_+$. Its integral
is bounded by \eqref{eq:boundary-1}--\eqref{eq:boundary-2} and $\sup k\le C/\varepsilon$. For both
inequalities the boundary contribution when the tested quantity vanishes is nonpositive by the
sign of the inward derivative of its absolute or positive part. At infinity one may use weights
$\exp(-\lambda(x-\Gamma))$ and send $\lambda\downarrow0$, since their interior cost is bounded by
$C(\lambda+\varepsilon\lambda^2)$ times the weighted integral. This proves \eqref{eq:boundary-7}.

\section{Variation during recovery}\label{sec:recovery}

For both initial data of Theorem~\ref{th:example}, let $U^\varepsilon$ denote the exact unforced
solution. With $L=\log(1/\varepsilon)$ and $d=\max\{|1-t|,\varepsilon,r\}$ we have
\begin{equation}\label{eq:recovery-1}
\boxed{\displaystyle
|D_x U^\varepsilon(t)|([X(t)+r,\infty))
=\frac B{2\pi}\log(1+\log(1/d))+O(1)}
\qquad (3/4\le t\le5/4,\quad 0\le r\le1).
\end{equation}
For total variation on the full line use the same formula with $r=0$. The bounded error is uniform
in all three variables. In particular the leading peak is $(B/(2\pi))\log L$ and the viscous
family recovers a uniform spatial $BV$ bound on every fixed closed time interval in $(1,5/4]$.

Along every path $t_\varepsilon\to1$ put $M=\log(1/\max\{|t_\varepsilon-1|,\varepsilon\})$. At
$r=\exp(-M^\alpha)$, $0<\alpha<1$, the outer region carries $\alpha(B/(2\pi))\log M+O(1)$. The
variation between $X(t_\varepsilon)$ and $X(t_\varepsilon)+r$ carries the complementary fraction.
The spatial variation measures divided by $\log M$ converge weakly to $(B/(2\pi))\delta_{X(1)}$ by
\eqref{eq:recovery-1} at zero and at fixed positive radii.

Section~\ref{sec:approach} proves the result through time one. We prove it here for $t>1$. The
lower bound only needs the conserved averages of the second component. For the upper bound we
separate signals already present outside the wall at time one from variation near the new outgoing
boundary.

\subsection{Lower bound by conserved averages}\label{sec:recovery-1}

For $1\le t\le5/4$ and any bounded interval $I$,
\begin{equation}\label{eq:recovery-2}
\left|\int_I(w^\varepsilon(t)-w(1))\,dx\right|\le C(t-1+\varepsilon^\alpha)
\end{equation}
for some $0<\alpha\le1$. Indeed the viscous flux $g(u^\varepsilon,w^\varepsilon)-\varepsilon
w^\varepsilon_x$ is bounded by the argument in Section~\ref{sec:range-1}, and the error at one has
a power bound (Section~\ref{sec:rate-1}).

Take $d$ small, put $h_d=d^{\alpha/4}$ and keep the alternating samples (Section~\ref{sec:rate-2})
of the time-one trace through $1-\tau\ge h_d$. The intervals of radius $h_d^2$ about these samples
are disjoint and contained in $[X(t)+r,\infty)$ since their distance to $X(1)$ is at least $c
h_d/(1+|\log h_d|)$ and $|X(t)-X(1)|+r=O(d)$. By \eqref{eq:recovery-2} the average of
$w^\varepsilon(t)$ on each differs from the central time-one value by $O(h_d+d^\alpha/h_d^2)$.
There are $O(\log(1/d))$ samples. Their errors sum to $o(1)$. The variation dominates the sum of
successive absolute differences of ordered interval averages, by integration or the mean value
theorem. The alternating harmonic sum gives the lower bound in \eqref{eq:recovery-1}. For $d$
bounded below the claim follows from positivity.

\subsection{Upper bound away from the wall}\label{sec:recovery-2}

Retain $\Gamma,R,R_0$ from Sections~\ref{sec:approach-1} and~\ref{sec:approach-3}, extended by the
same formulas. We have $R_0-X\ge c_*\delta>0$ on $[1,5/4]$ in both cases. Indeed $s\le .47\delta$
after one, $X(1)\le-\delta/2$, $R\ge-.35\delta$ and $R_0=R-\delta/32$. The estimates
\eqref{eq:approach-2}--\eqref{eq:approach-4} there for $z=w^\varepsilon-\delta u^\varepsilon$
persist by the same proof, using the range comparisons (Section~\ref{sec:range-5}) through $5/4$.
Thus the exterior $x\ge R_0$ still has bounded variation by Section~\ref{sec:approach-4}.

Write $\Delta=t-1$ and $D_*=A\varepsilon L^2$. For a fixed sufficiently large $C_0$ and
\[
C_0(\Delta+D_*)\le r\le1,
\]
the upper bound follows directly from the time-one estimate. On the right plateau $v=z_x$
satisfies $v_t+(p'(z)v)_x=\varepsilon v_{xx}$. Use the sign inequality for $|v|$ on $1\le s\le t$
with
\[
P(s)=X(t)+r-2(t-s),\qquad
\phi(s,x)=\exp(-(P(s)-x)_+/\varepsilon).
\]
Since $|p'|\le1/4$, the adjoint operator is nonpositive, including the corner at $P$. We have
$P(s)\ge X(1)+3r/4$ and $\Gamma(s)\le X(1)+r/8$ by the wall estimate and the lower bound on $r$.
Cut the test off smoothly from zero to its full value between $X(1)+r/4$ and $X(1)+r/2$. The
cutoff costs at most $C(1+\varepsilon/r)e^{-r/(4\varepsilon)} \Delta/\varepsilon$ by $|v|\le
C/\varepsilon$. The test at infinity follows by bounded cutoffs and spatial integrability, also
given by the exterior bound. We conclude
\[
\int_{X(t)+r}^\infty |v(t)|\,dx\le
\int_{X(1)+r/4}^\infty |v(1)|\,dx+C.
\]
Adding or removing the first component and its constant multiple costs bounded variation. This
proves the claim by the spatial estimate at time one (Section~\ref{sec:approach-5}).

\subsection{Upper bound near the wall}\label{sec:recovery-3}

Use the transition comparison (Section~\ref{sec:transition}) followed by the Dirichlet comparison
(Section~\ref{sec:boundary}). Together with the matched comparison (Section~\ref{sec:matching})
before $t_*$ these give $W$ on the whole moving half-line $x<R+\delta/32$ through time $5/4$. On
the right of $\Gamma$ its relative value is at least $-o(1)$ throughout. We have the same
integrated absolute residual $O(\varepsilon)$, bounded spatial measure norm of the residual on
ordinary slices, uniform scaled gradient bound and finitely many resets with bounded spatial
variation and $L^1$ size $O(\varepsilon)$. Therefore the contraction and smoothing estimates of
Sections~\ref{sec:approach-2}--\ref{sec:approach-3} give
\begin{equation}\label{eq:recovery-3}
\int_{x\le R_0(t)}|\partial_x(w^\varepsilon-W)(t,x)|\,dx\le C
\qquad(1\le t\le5/4).
\end{equation}
The comparison has bounded variation up to $\Gamma$ by the input monotonicity and the layer
bounds. In particular all variation left of $X(t)$ is bounded, since $Y\ge X$ by the concavity
argument in the input expansions (Section~\ref{sec:laplace-1-2}), valid also at and after the
focus.

If $\Delta\le2D_*$, \eqref{eq:transition-1} or \eqref{eq:boundary-7} bounds the entire variation
by $(B/(2\pi))\log L+C$, using \eqref{eq:recovery-3} and the exterior bound. This suffices when
$r<C_0(\Delta+D_*)$ since $\log(1/(3 C_0 D_*))=L-2\log L-O(1)$.

Suppose $\Delta>2D_*$. The elapsed time in the Dirichlet comparison is at least $\Delta/2$. By its
second estimate \eqref{eq:boundary-7}, on the interval from $\Gamma$ to
$\min\{R_0,X(t)+C_0(\Delta+D_*)\}$ the positive variation of $Z$ is bounded by
\[
C+\frac{2C_0(\Delta+D_*)}{\Delta}\le C+3C_0.
\]
This bounds the negative variation too by boundedness of $Z$. With \eqref{eq:recovery-3} the
entire part through that endpoint has bounded variation. If the endpoint is $R_0$ we are done by
the exterior estimate. Otherwise apply Section~\ref{sec:recovery-2} at radius $C_0(\Delta+D_*)$
for the part beyond. For all smaller $r$, $d$ is comparable to $\Delta$ in this case. This proves
\eqref{eq:recovery-1} and the full-line assertion.

\subsection{Inviscid recovery}\label{sec:recovery-4}

For $1<t\le5/4$ the same law holds for $U$ with $d=\max\{t-1,r\}$. The upper bound follows from
strong convergence and lower semicontinuity on open half-lines, approaching any positive radius
from below to include a possible atom. Use the full-line bound at $r=0$. For the lower bound the
proof in Section~\ref{sec:recovery-1} applies with error $C(t-1)$ in \eqref{eq:recovery-2} by time
Lipschitz continuity (Section~\ref{sec:system-4}). In particular
\[
\operatorname{TV}_x U(t)=\frac B{2\pi}\log\log\frac1{|t-1|}+O(1)\qquad (t\to1,\ t\ne1).
\]

This completes the proof of Theorem~\ref{th:variation}.\hfill$\square$

\phantomsection

\end{document}